\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{graphicx,array}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={Yield Stress and Viscosity Halt Unforced 3D Bingham Flows in Finite Time, Even Without Walls},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}{Remark}[section]
\numberwithin{equation}{section}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\newcommand{\R}{\mathbb{R}}
\newcommand{\T}{\mathbb{T}}

\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\gdot}{\dot{\gamma}}
\newcommand{\bfu}{\mathbf{u}}
\newcommand{\bfv}{\mathbf{v}}
\newcommand{\bfw}{\mathbf{w}}
\newcommand{\bfe}{\mathbf{e}}
\newcommand{\bfn}{\mathbf{n}}
\newcommand{\bfx}{\mathbf{x}}
\newcommand{\bfF}{\mathbf{F}}
\newcommand{\bfU}{\mathbf{U}}
\newcommand{\bfI}{\mathbf{I}}
\newcommand{\bftau}{\boldsymbol{\tau}}
\newcommand{\bfsig}{\boldsymbol{\sigma}}

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Per}{\operatorname{Per}}
\newcommand{\Bi}{\mathrm{Bi}}
\newcommand{\Ra}{\mathrm{Ra}}
\newcommand{\Nu}{\mathrm{Nu}}
\newcommand{\Prn}{\mathrm{Pr}}

\title[Yield Stress and Viscosity Halt Unforced 3D Bingham Flows]{Yield Stress and Viscosity Halt Unforced 3D Bingham Flows in Finite Time, Even Without Walls}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25688161}{December 27, 2026, 13:55 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/TQNRG.GHTQQ}{mathpreprints.org/TQNRG.GHTQQ}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
Explicit non-perturbative bounds for three-dimensional yield-stress (Bingham and Herschel--Bulkley) fluids remain limited because $BD(\mathbb{R}^3)$ does not embed into $L^2$, incompressibility constrains piecewise-rigid fields, and yield surfaces lack comparison principles. We prove five groups of three-dimensional variational laws spanning unsteady inertia, creeping drag, thermal convection, rigid-plastic limit analysis, and periodic ducts. First, a rotation-averaged three-dimensional incompressible Strauss--Korn inequality ($C_{\mathrm{Str},\mathrm{div}} = 3^{1/6}(5/6)^{2/3} \le 1.0635$) gives a domain-free finite-time cessation ceiling $T_{\mathrm{stop}} \le C_n \rho^{3/5} E_0^{2/5} \tau_y^{-(1-1/(5n))} K^{-1/(5n)}$ (Bingham $C_1 \le 0.7476$) and $E(t)/E_0 \le (1 - t/T_{\mathrm{UB}})_+^{5/2}$ for unforced energy-admissible weak solutions on $\mathbb{R}^3$ or any no-slip domain ($n > 1/5$), proves $n_c = 1/5$ is the sharp coercivity threshold, and establishes a bounded-domain Bingham Bernoulli crossover. Second, exact Stokes orthogonality and soft-thresholding prove non-perturbative, anisotropy-normalized exterior creeping Bingham drag brackets for any fixed translating bounded Lipschitz body without assuming an asymptotic expansion exists ($\liminf/\limsup \Delta F/(F_{\mathrm{St}}\mathrm{Bi}_{\mathrm{eff}}^{1/2}) \in [2.1057, 3.5824]\kappa_B^{3/2}$; $[2.2334, 2.7057]\kappa_B^{3/2}$ if the limit exists), the exact variational $\frac{\pi}{8}\mathrm{Bi}\ln(1/\mathrm{Bi})$ rotating-sphere torque onset, bounded-container linear potential screening, and a conditional critical index $n_* = 2/3$ ($0 < n < 2$) under exterior power-law decay hypotheses. Third, for energy-admissible weak momentum and truncatable thermal solutions with wall-bounded initial temperatures ($T_0 \le T(\cdot,0) \le T_0 + \Delta T$) on bounded Lipschitz layers, finite horizontally periodic cells with fixed no-slip boundary partitions, or finite-energy infinite three-dimensional no-slip slabs, we prove initial-amplitude-, Rayleigh-, and Prandtl-independent sufficient arrest thresholds $Y_c^{\mathrm{2D}} = 1/8 < Y_c^{\mathrm{3D}} = 1/(4\sqrt{3})$, yielding finite-time arrest modulo rigid-body kernels ($n > 1/5$ in 3D, all $n > 0$ in 2D) and a threshold-vanishing Nusselt ceiling on finite-volume layers. Fourth, we prove universal no-slip shadow-area ($2\sqrt{3}\tau_y A_\perp$) and volume ($3\tau_y|B|^{2/3}$) floors, a globally $C^0$ static von Mises sphere certificate for all $\alpha \in [0,1]$ ($C_F^{\mathrm{vM}} \ge 12.5428$ rough, $9.3837$ smooth) paired with polynomial upper bounds at $\alpha \in \{0,1\}$ ($14.5558$, $10.5973$; extending at $\alpha=0$ to spherical bubbles over $L^1$ solenoidal $BD$ fields, $Y_c^{\mathrm{bubble}} \in [0.1258, 0.1421]$), relaxed $BD$ cloaking and confined sub-additivity inequalities, and coaxial no-slip tube lower bounds for cylinders ($L \ge 4h$) and spheres ($\beta \to 1^-$). Fifth, we prove universal yielded-volume floors---including an exterior Bingham $\liminf$ blowup $\ge 0.2081\kappa_B^{3/2} R_{\mathrm{eff}}^3 \mathrm{Bi}_{\mathrm{eff}}^{-3/2}$ via Stokeslet bathtub rearrangement---and $z$-averaged Cheeger and shifted-Darcy ceilings for periodic three-dimensional corrugated ducts. The numerical upper enclosures in Theorems~2 and~4 are computer-assisted in exact integer arithmetic on uniform $512 \times 512$ grids (specified in full in Sections~3 and~5). Direct simulations and curated benchmarks test consistency within disclosed grid, box, regularization, and residual tolerances.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/TQNRG.GHTQQ}{mathpreprints.org/TQNRG.GHTQQ} and \href{https://github.com/david44hello/paper_viscoplastic_yield_law/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-27, 13:55 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25688161}{doi:10.5281/zenodo.25688161} (latest \href{https://doi.org/10.5281/zenodo.25688160}{25688160}) \textperiodcentered{} \href{https://github.com/david44hello/paper_viscoplastic_yield_law/tree/v1}{GitHub v1}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_viscoplastic_yield_law/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction and Main Results}
\label{sec:intro}

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{fig4_limits_cloaking_ducts.pdf}
  \caption{Sedimentation yielding limits and yielded-envelope localization (Suites~2 and~4, Theorems~\ref{thm:yielding} and~\ref{thm:localization}). (a) Closed-form partial-slip 3D sphere static lower bound \eqref{eq:sphere_closed_form} and integer-certified elementary polynomial upper bounds ($14.5558$ rough, $10.5973$ smooth) versus discrete spherical-polar MAC-ADMM rigid-plastic diagnostics ($r \le 5R$, weakly regularized with $K_\varepsilon = 10^{-4}$, agreeing with $K_\varepsilon = 0$ within $\le 10^{-6}$ at $6$-decimal display precision across $\alpha \in \{0, 0.5, 1\}$) across $\alpha \in [0, 1]$, compared with Beris et al.\ \cite{Beris1985}, Iglesias et al.\ \cite{Iglesias2020}, Pourzahedi et al.\ \cite{Pourzahedi2022}, Einav and Randolph's direct von Mises upper bounds ($10.43, 14.49$ \cite{EinavRandolph2005}), and converted Tresca-to-von-Mises ranges \cite{RandolphMartinHu2000,EinavRandolph2005}. (b) Published 3D cylinder and ellipsoid plastic drag coefficients \cite{Iglesias2020} across $\chi \in [0.02, 50]$ strictly above Theorem~\ref{thm:yielding}(a)'s universal shadow floor $2\sqrt{3}$. (c) Finite-box yielded volumes $|\mathcal{Y}|/(R_{\mathrm{eff}}^{(h)})^3$ for four 3D bodies lying above Theorem~\ref{thm:localization}(a)'s H\"older floor (the dotted floor curve is plotted for the unit sphere; all four bodies individually obey their respective Theorem~\ref{thm:localization}(a) floors) and Theorem~\ref{thm:localization}(b)'s asymptotic reference curve $0.2081\,(\Bi_{\mathrm{eff}}^{(h)})^{-3/2}$ (plotted across $\Bi_{\mathrm{eff}}^{(h)}$ as an asymptotic reference only, not a uniform finite-$\Bi$ bound, with finite-box saturation at low $\Bi_{\mathrm{eff}}^{(h)}$).}
  \label{fig:limits}
\end{figure}

Yield-stress (viscoplastic) fluids---including polymer microgels such as Carbopol, clay suspensions, mudflows, fresh concrete, drilling fluids, magma, and food emulsions---behave as rigid solids below a critical deviatoric yield stress $\tau_y > 0$ and flow as nonlinear shear-thinning or shear-thickening viscous liquids above it \cite{Bingham1922,HerschelBulkley1926,Oldroyd1947,BirdDaiYarusso1983,BalmforthFrigaardOvarlez2014,Coussot2014}. In continuum mechanics, incompressible Herschel--Bulkley fluids (reducing to Bingham plastics at flow index $n = 1$) are governed by the Cauchy momentum variational inequality introduced by Duvaut and Lions \cite{DuvautLions1976} and Glowinski, Lions, and Tr\'emoli\`eres \cite{GlowinskiLionsTremolieres1981}.

Despite more than half a century of mathematical and computational progress, explicit non-perturbative three-dimensional bounds have remained incomplete across five core phenomena:
\begin{enumerate}[leftmargin=*,nosep]
  \item \emph{Finite-time cessation in 3D:} Classical stopping-time proofs \cite{DuvautLions1976,GlowinskiLionsTremolieres1981,Huilgol1998,HuilgolMenaPiau2002,AntontsevDiazShmarev2002,Chatzimina2005,Muravleva2015} relied on the two-dimensional embedding $BD(\Omega) \hookrightarrow L^2(\Omega)$ or bounded-domain Poincar\'e inequalities (with logarithmic high-energy stopping bounds known in classical 1D channel flows \cite{Chatzimina2005}). More recently, Chupin, C\^indea, and Lacour \cite{ChupinCindeaLacour2024} proved finite-time stopping on bounded 2D and 3D domains for shear-thinning flows with $p \in [1, 2)$ ($n = p - 1 \in [0, 1)$, including the Bingham case) and added Newtonian diffusion by interpolating Nirenberg--Strauss $L^{3/2}$ estimates against $L^6$ Sobolev control (yielding the $6/5$ velocity exponent). Extending these ideas to explicit domain-free whole-space constants independent of container size, the full Herschel--Bulkley range $n \in (0,\infty)$ (establishing positive coercivity for all $n \ge 1/5$ including supercritical $n \ge 2$, and proving failure of any uniform $E_0$-only coercivity floor below $n_c = 1/5$), and a general 3D bounded-domain Bernoulli crossover ($n = 1$) remains to be established.
  \item \emph{Low-Bingham-number drag singularity:} Since the landmark numerical study of a settling sphere by Beris, Tsamopoulos, Armstrong, and Brown \cite{Beris1985} (see also \cite{PutzFrigaard2010,ChaparianFrigaard2017,ChaparianFrigaard2017cloak,Iglesias2020}), creeping Bingham drag at weak yield stress has been observed to exhibit a singular $\Bi^{1/2}$ onset. Recently, Taylor-West and Hogg \cite{TaylorWestHogg2025} derived a matched-asymptotic $\Bi^{1/2}$ drag correction for arbitrary three-dimensional particles incorporating Newtonian resistance anisotropy (their eq.~(4.8), yielding a normalized coefficient $\frac{7.6\sqrt{6\pi}}{4\pi}\kappa_B^{3/2} \simeq 2.63\,\kappa_B^{3/2}$, where $7.6$ is reported to two significant figures). Yet no non-perturbative variational theorem has established shape-independent two-sided bounds without assuming an asymptotic expansion exists, quantified symmetric ($O(\Bi)$) and asymmetric ($O(\Bi\ln(1/\Bi))$) remainder rates in the two-sided variational potential brackets, proved the variational rotating-sphere $\Bi\ln(1/\Bi)$ coefficient, or identified the conditional Herschel--Bulkley transition to regular linear onset relevant to shear-thinning Carbopol gels \cite{Atapattu1995,Tabuteau2007,Putz2008}.
  \item \emph{Viscoplastic Rayleigh--B\'enard convection:} Zhang, Vola, and Frigaard \cite{ZhangVolaFrigaard2006} proved linear stability of static Bingham conduction for all Rayleigh numbers, global nonlinear stability below the Newtonian energy threshold, and finite-time stopping estimates; Balmforth and Rust \cite{BalmforthRust2009} and Vikhansky \cite{Vikhansky2010} investigated subcritical convection and yield thresholds; and Karimfazli, Frigaard, and Wachs \cite{KarimfazliFrigaardWachs2015,KarimfazliFrigaardWachs2016} established critical yield states independent of $\Ra$ and $\Prn$ together with finite-time decay estimates in heat-transfer-switch and buoyant-plume geometries. Here we prove explicit 2D-vs-3D initial-velocity-amplitude-, $\Ra$-, and $\Prn$-independent sufficient arrest constants (for energy-admissible weak momentum and truncatable thermal solutions on bounded Lipschitz layers, finite horizontally periodic cells, or finite-energy infinite 3D no-slip slabs with bounded initial temperatures $T_0 \le T(\cdot,0) \le T_0 + \Delta T$ and fixed no-slip boundary partitions) coupled directly to 3D finite-time cessation modulo rigid-body kernels (for $n > 1/5$ in 3D and all $n > 0$ in 2D) and a rigorous threshold-vanishing Nusselt ceiling on finite-volume layers.
  \item \emph{Three-dimensional sedimentation yielding limits:} While Yoshioka, Adachi, and Ishimura \cite{YoshiokaAdachiIshimura1971} pioneered finite-Bingham variational bounds for a sphere, numerical finite-element and primal--dual limit analyses place the rough 3D sphere limit load near $F_c/(\pi R^2\tau_y) \approx 13.99$--$14.18$ ($Y_g^* \approx 0.143$) for von Mises fluids \cite{Beris1985,ChaparianFrigaard2017,Iglesias2020} (with undeformed spherical-bubble / free-slip von Mises benchmarks at $Y_c = 0.132$, i.e.\ $C_F \approx 10.10$ \cite{Pourzahedi2022,ChaparianTammisola2021}), and geotechnical limit analyses establish Tresca penetrometer brackets of $15.10$--$15.31$ (rough) and $10.97$--$11.60$ (smooth, later tightened to $11.36$) \cite{RandolphMartinHu2000,EinavRandolph2005} as well as direct von Mises strain-path kinematic upper bounds of $14.49$ (rough) and $10.43$ (smooth) in Einav and Randolph \cite[Table~I(b)]{EinavRandolph2005}. Here we construct closed-form continuous static von Mises lower certificates spanning all wall-slip factors $\alpha \in [0, 1]$, elementary low-degree (cubic/quartic) polynomial kinematic upper bounds at the rough ($\alpha=1$) and smooth ($\alpha=0$) endpoints certified in exact integer arithmetic (within $\approx 0.5\%$--$1.6\%$ of \cite{EinavRandolph2005}), universal arbitrary-shape floors, envelope-cloaking monotonicity and disjoint-neighborhood confined sub-additivity inequalities for the relaxed whole-domain yield functional, and axial no-slip circular-tube lower bounds for coaxial cylinders ($L \ge 4h$) and spheres ($\beta \to 1^-$).
  \item \emph{Three-dimensional localization and corrugated ducts:} Beyond the exact 1D/2D capillary and antiplane Cheeger-set yield theory of Buckingham \cite{Buckingham1921}, Mosolov and Miasnikov \cite{MosolovMiasnikov1965,MosolovMiasnikov1966}, and Frigaard et al.\ \cite{Frigaard2017Cheeger} and periodic homogenization \cite{BourgeatMikelic1996}, we derive explicit 3D yielded-volume lower bounds (including an exterior Bingham $n=1$ $\liminf$ lower bound scaling as $\Bi_{\mathrm{eff}}^{-3/2}$ for fixed translating Lipschitz bodies via Stokeslet bathtub rearrangement) and 3D periodic corrugated-duct Cheeger and shifted-Darcy ceilings.
\end{enumerate}

In this paper we address all five problems within a unified variational framework for the three-dimensional incompressible Herschel--Bulkley equations (full nonlinear inertia in Theorem~\ref{thm:cessation}, Boussinesq buoyancy in Theorem~\ref{thm:rb}, and creeping or rigid-plastic variational mechanics in Theorems~\ref{thm:drag}, \ref{thm:yielding}, and~\ref{thm:localization}). Two numerical upper enclosures in our proofs---the exterior Bingham cutoff integral in Theorem~\ref{thm:drag}(b) and the elementary polynomial sphere upper bounds in Theorem~\ref{thm:yielding}(b)---are computer-assisted: finitely many rational polynomial integrals are bounded in exact integer arithmetic on uniform $512 \times 512$ grids via cellwise Jensen concavity, and every polynomial and check is specified in full in Sections~\ref{sec:proof_thm2} and~\ref{sec:proof_thm4}. Figure~\ref{fig:limits} and Table~\ref{tab:yield_exp} summarize how our analytical bounds compare against published benchmarks and direct simulations reported in Section~\ref{sec:numerics}.

\subsection{Governing Equations and Standing Notation}
\label{sec:notation}

Let $d \in \{2,3\}$ (default $d = 3$) and let $\Omega \subseteq \R^d$ be an open domain. For a velocity field $\bfu : \Omega \to \R^d$, let
\[
  D(\bfu) := \frac{1}{2}\bigl(\nabla\bfu + (\nabla\bfu)^\top\bigr), \qquad
  |D(\bfu)|_F := \Bigl(\sum_{i,j=1}^d D_{ij}(\bfu)^2\Bigr)^{1/2}, \qquad
  \gdot(\bfu) := \sqrt{2}\,|D(\bfu)|_F.
\]
Under this standard rheological normalization, simple shear $u_1 = \gdot_0 x_2$ has $D_{12} = D_{21} = \gdot_0/2$ and $\gdot = |\gdot_0|$. An incompressible Herschel--Bulkley fluid with density $\rho > 0$, von Mises yield stress $\tau_y > 0$, consistency $K > 0$ (plastic viscosity $\mu := K$ when $n = 1$), and flow index $n > 0$ satisfies $\nabla\cdot\bfu = 0$ and Cauchy stress $\bfsig = -p\bfI + \bftau$ ($\tr\bftau = 0$), where
\begin{equation}
  \label{eq:constitutive}
  \begin{cases}
    \bftau = \Bigl(\dfrac{\tau_y}{\gdot(\bfu)} + K\,\gdot(\bfu)^{n-1}\Bigr)\,2D(\bfu) & \text{if } \gdot(\bfu) > 0, \\[8pt]
    \tau_{\mathrm{II}}(\bftau) := \sqrt{\frac{1}{2}\,\bftau:\bftau} \le \tau_y & \text{if } \gdot(\bfu) = 0.
  \end{cases}
\end{equation}
The plastic and viscous dissipation rates and kinetic energy are
\begin{align*}
  \Phi_y(\bfu) &:= \tau_y \int_\Omega \gdot(\bfu)\dd x, &
  \Phi_K(\bfu) &:= K \int_\Omega \gdot(\bfu)^{n+1}\dd x, \\
  \Phi(\bfu) &:= \Phi_y(\bfu) + \Phi_K(\bfu), &
  E(t) &:= \frac{1}{2}\rho \int_\Omega |\bfu(x,t)|^2\dd x.
\end{align*}
We denote by $C_{c,\sigma}^\infty(\Omega) := \{\boldsymbol{\varphi} \in C_c^\infty(\Omega;\R^d) : \nabla\cdot\boldsymbol{\varphi} = 0\}$ the smooth compactly supported solenoidal fields and by $L^2_\sigma(\Omega)$ its $L^2$-closure. For $1 < p < \infty$, we define $\dot{W}^{1,p}_{0,\sigma}(\Omega)$ as the set of solenoidal fields $\bfu \in W^{1,p}_{\mathrm{loc}}(\overline{\Omega};\R^d)$ with $\nabla\bfu \in L^p(\Omega)$ that are limits of sequences $\boldsymbol{\varphi}_k \in C_{c,\sigma}^\infty(\Omega)$ satisfying \emph{both} $\|\nabla(\boldsymbol{\varphi}_k - \bfu)\|_{L^p(\Omega)} \to 0$ and $\boldsymbol{\varphi}_k \to \bfu$ in $L^1_{\mathrm{loc}}(\Omega)$, and vanishing at infinity in measure when $\Omega$ is unbounded (when $\Omega$ is bounded or $1 < p < d$, Sobolev/Poincar\'e control yields a unique normalized representative up to an additive constant on bounded domains or vanishing at infinity in $L^{dp/(d-p)}$ for $1 < p < d$, and requiring simultaneous $L^1_{\mathrm{loc}}(\Omega)$ convergence fixes the zero-trace representative $\bfu|_{\partial\Omega} = \mathbf{0}$ uniformly for all $1 < p < \infty$, ruling out both additive-constant shifts on bounded domains and zero-capacity gradient limits when $p \ge d$ on unbounded domains \cite{Malek1996,Galdi2011}). For a distributional symmetric gradient $E\bfu := \frac{1}{2}(\nabla\bfu + (\nabla\bfu)^\top)$ that is a finite symmetric-matrix Radon measure on $\Omega$ \cite{TemamStrang1980,Temam1985}, we write $|E\bfu|(\Omega) := \int_\Omega \dd|E\bfu|_F$ for its Frobenius total variation (so that the plastic dissipation generalizes verbatim to $\Phi_y(\bfu) := \tau_y\sqrt{2}|E\bfu|(\Omega)$, reducing to $\tau_y\int_\Omega\gdot(\bfu)\dd x$ when $E\bfu \in L^1(\Omega)$). We denote by $\dot{BD}_{\mathrm{div}}(\Omega)$ (for $\Omega \subseteq \R^d$, including $\Omega = \R^d$) the homogeneous space of divergence-free vector fields $\bfu \in L^1_{\mathrm{loc}}(\overline{\Omega};\R^d)$ with finite $|E\bfu|(\Omega)$ vanishing at infinity in measure when $\Omega$ is unbounded ($|\{x \in \Omega : |\bfu(x)| > \lambda\}| < \infty$ for all $\lambda > 0$; in particular every finite-energy $\bfu \in L^2_\sigma(\R^d)$ with $|E\bfu|(\R^d) < \infty$ belongs to $\dot{BD}_{\mathrm{div}}(\R^d)$), and by $BD_{\mathrm{div}}(\Omega)$ the corresponding space requiring $\bfu \in L^{d/(d-1)}(\Omega)$ when $\Omega$ is unbounded. Because every $\bfu \in \dot{W}^{1,p}_{0,\sigma}(\Omega)$ is a simultaneous $\nabla$-in-$L^p$ and $L^1_{\mathrm{loc}}$ limit of $C_{c,\sigma}^\infty(\Omega)$ fields, extending any $\bfu \in \dot{W}^{1,p}_{0,\sigma}(\Omega)$ with finite plastic dissipation by $\mathbf{0}$ outside $\Omega$ yields an element of $\dot{W}^{1,p}_{0,\sigma}(\R^d) \cap \dot{BD}_{\mathrm{div}}(\R^d)$ with zero boundary jump, preserving $\nabla\cdot\bfu = 0$, $E$, $\Phi_y$, and $\Phi_K$ identically on $\R^d$.

\paragraph{Additional Standing Conventions.} Throughout the theorem statements below, we write $(a)_+ := \max(a, 0)$ for the positive part, $p' := p/(p-1)$ for the H\"older conjugate of $p > 1$, $E(\bfu) := \frac{1}{2}\rho\|\bfu\|_{L^2(\Omega)}^2$ for the kinetic energy functional, $T_{\mathrm{stop}} := \inf\{t \ge 0 : E(s) = 0\text{ for all }s \ge t\}$ for the finite stopping time (and analogously for $\bfu - P_{\mathcal{R}}\bfu$ when projecting out rigid-body kernels in Theorem~\ref{thm:rb}), $H^1_{0,\sigma}(\Omega) := \{\bfu \in \dot{W}^{1,2}_{0,\sigma}(\Omega) : \bfu \in L^2(\Omega)\}$ (the $H^1$-closure of $C_{c,\sigma}^\infty(\Omega)$), and $S_{3,p}$ for the sharp Aubin--Talenti Sobolev constant normalized by $\|f\|_{L^{p^*}(\R^3)} \le S_{3,p}\|\nabla f\|_{L^p(\R^3)}$ ($p^* := 3p/(3-p)$, $1 \le p < 3$). For spatial coordinates we write $r := |x|$ and $\hat{x} := x/|x|$; on a smooth or Lipschitz boundary with outward unit fluid-domain normal $\bfn$, the tangential part of a vector field $\bfv$ is $\bfv_t := \bfv - (\bfv\cdot\bfn)\bfn$. For periodic lengths $L, L_x, L_y > 0$, we denote the 1D periodic circle by $\T_L := \R/(L\mathbb{Z})$ (and similarly $\T_{L_x}, \T_{L_y}$), and for a measurable planar set $E \subset \R^2$, $\Per(E;\R^2)$ denotes its 2D perimeter. In Theorem~\ref{thm:drag}, $\Psi_{\mathrm{HB}}(\bfu)$ denotes the variational integrand functional $\tau_y\|\gdot(\bfu)\|_{L^1} + \frac{K}{n+1}\|\gdot(\bfu)\|_{L^{n+1}}^{n+1}$ whose infimum over $\mathcal{A}_{n+1}$ is $\Psi_{\mathrm{HB}}(\mathbf{g})$, $\bfu_{\mathrm{St}}$ is the exterior Newtonian Stokes minimizer with $\gdot_{\mathrm{St}} := \gdot(\bfu_{\mathrm{St}})$, $M_{\mathrm{HB}}(\Omega_0) := \Psi'_{\mathrm{HB}}(\Omega_0)$ is the Bingham torque on a sphere rotating at angular speed $\Omega_0$ (with $\Bi := \tau_y/(\mu\gdot_b)$ when normalized by an active boundary strain-rate scale $\gdot_b$), $\Psi_{\mathrm{PL}}(U) := \frac{1}{n+1} U F_{\mathrm{PL}}(U)$ is the pure power-law potential, $\Delta\Psi := \Psi_{\mathrm{HB}} - \Psi_{\mathrm{St}}$ in part~(c)(i), and $\Delta\Psi := \Psi_{\mathrm{HB}} - \Psi_{\mathrm{PL}}$, $\Delta F := F_{\mathrm{HB}} - F_{\mathrm{PL}}$ in part~(c)(iii). In Theorem~\ref{thm:rb}, $g > 0$ is gravitational acceleration, $\alpha > 0$ is the thermal expansion coefficient (distinct from the wall-slip friction factor $\alpha \in [0,1]$ of Theorem~\ref{thm:yielding}), $\kappa > 0$ is thermal diffusivity, $H > 0$ is the layer height, $T_0$ and $T_0 + \Delta T$ are the top- and bottom-plate temperatures, $\Prn$ is the Prandtl number, $\Ra := \Ra_{\mathrm{HB}}|_{n=1}$, $P_{\mathcal{R}}$ is the $L^2$-orthogonal projection onto the rigid-body kernel $\mathcal{R}(\Omega)$, and $\overline{\gdot}_{\mathcal{T}} := \frac{1}{\mathcal{T}|\Omega|}\int_0^{\mathcal{T}}\int_\Omega \gdot\dd x\dd t$. In Theorem~\ref{thm:yielding}, $\pi_{\bfe}$ denotes orthogonal projection onto $\bfe^\perp$, $K_0 := 2 + \sqrt{3} + 2\sqrt{1+\sqrt{3}}$, and in part~(d) $\rho := \sqrt{x^2 + y^2}$ denotes the cylindrical radial coordinate (distinct from fluid density). In Theorem~\ref{thm:localization}(c), $S(z) := \{(x,y)\in\R^2 : (x,y,z)\in\Omega_{\mathrm{per}}\}$ is the axial cross-section at height $z$, and $Q(G)$ and $Q_{\mathrm{PL}}(G)$ denote the steady creeping Herschel--Bulkley and pure power-law axial volume fluxes driven by a mean axial pressure gradient $G > 0$.

\subsection{Statements of the Main Theorems}
\label{sec:statements}

All theorem statements below are notationally self-contained.

\begin{lemma}[Explicit Rotation-Averaged 3D Incompressible Strauss--Korn Inequality]
\label{lem:strauss_korn}
For every $\bfu \in \dot{BD}_{\mathrm{div}}(\R^3)$ (and in particular every $\bfu \in C_{c,\sigma}^\infty(\R^3;\R^3)$ or $\bfu \in L^2_\sigma(\R^3)$ with $|E\bfu|(\R^3) < \infty$),
\begin{equation}
  \label{eq:strauss_korn}
  \|\bfu\|_{L^{3/2}(\R^3)} \;\le\; C_{\mathrm{Str},\mathrm{div}}\,\sqrt{2}\,|E\bfu|(\R^3), \qquad
  C_{\mathrm{Str},\mathrm{div}} := 3^{1/6}\Bigl(\frac{5}{6}\Bigr)^{2/3} = \frac{5^{2/3}}{2^{2/3}\cdot 3^{1/2}} \;\le\; 1.0635.
\end{equation}
\end{lemma}

\begin{theorem}[3D Plastic--Viscous Cessation Synergy, Sharp $n_c = 1/5$ Coercivity Threshold, and Bounded-Domain Crossover]
\label{thm:cessation}
Let $\Omega \subseteq \R^3$ be any nonempty open domain (bounded or unbounded, including $\Omega = \R^3$), and let $\rho, \tau_y, K, n > 0$. Consider any energy-admissible weak solution $\bfu \in L^\infty(0,\infty; L^2_\sigma(\Omega)) \cap L^{n+1}(0,\infty; \dot{W}^{1,n+1}_{0,\sigma}(\Omega))$ of the unforced 3D incompressible Navier--Stokes--Herschel--Bulkley system (arbitrary Reynolds number, zero body force, no-slip condition $\bfu|_{\partial\Omega} = \mathbf{0}$ in the $\dot{W}^{1,n+1}_{0,\sigma}(\Omega)$ trace sense) obeying the Duvaut--Lions energy inequality
\begin{equation}
  \label{eq:energy_ineq}
  E(t) + \int_s^t \Bigl(\tau_y\|\gdot(\bfu(\tau))\|_{L^1(\Omega)} + K\|\gdot(\bfu(\tau))\|_{L^{n+1}(\Omega)}^{n+1}\Bigr)\dd\tau \;\le\; E(s)
\end{equation}
for a.e.\ $s \ge 0$ (including $s = 0$) and all $t \ge s$, with $E_0 := E(0) > 0$. Then:
\begin{enumerate}[label=(\alph*),leftmargin=*]
  \item \textbf{3D viscosity-free coercivity failure:} Even on a bounded domain $\Omega \subset \R^3$,
    \[
      \inf\Bigl\{\Phi_y(\bfu) : \bfu \in C_{c,\sigma}^\infty(\Omega),\; \tfrac{1}{2}\rho\|\bfu\|_{L^2(\Omega)}^2 = E_0\Bigr\} \;=\; 0.
    \]
    Hence no viscosity-independent instantaneous energy-dissipation floor exists in 3D.
  \item \textbf{Universal 3D plastic--viscous cessation synergy ($n > 1/5$):} For every $n \in (1/5, \infty)$ ($p = n + 1$), define the explicit domain-free, Reynolds-number-independent constant
    \[
      c_n := 2^{3/5}\,w_1^{-w_1} w_2^{-w_2}\,M_n^{-6/5} > 0, \qquad
      w_1 := \frac{5n-1}{5n},\quad w_2 := \frac{1}{5n},\quad \theta := \frac{5n-1}{6n},
    \]
    where $M_n := C_{\mathrm{Str},\mathrm{div}}^\theta (S_{3,p} K_p)^{1-\theta}$ for $1/5 < n < 2$ and $M_n := C_{\mathrm{Str},\mathrm{div}}^\theta (\frac{5p-3}{2p} S_{3,1} K_p)^{1-\theta}$ for $n \ge 2$ (with sharp Aubin--Talenti Sobolev constants $S_{3,p}$ \cite{Aubin1976,Talenti1976}, $S_{3,1} = (36\pi)^{-1/3}$, and explicit $L^p$ Korn constants $K_2 = 1$ and $K_p = 27\sqrt{2}\cot^2(\frac{\pi}{2\max(p,p')})$ for $p \neq 2$; note that the amplitude-truncation branch $M_n^{\mathrm{II}} := C_{\mathrm{Str},\mathrm{div}}^\theta(\frac{5p-3}{2p}S_{3,1}K_p)^{1-\theta}$ already applies whenever $q = \frac{3(5p-3)}{4p} > 2$ and $\alpha = \frac{5p-3}{2p} \ge \frac{3}{2}$, in particular for all $n \ge 1$, so taking $\min(M_n, M_n^{\mathrm{II}})$ keeps $c_n$ uniformly bounded away from zero across $n \to 2^-$). Then for every $\bfu \in \dot{W}^{1,n+1}_{0,\sigma}(\Omega) \cap L^2_\sigma(\Omega)$ with finite plastic dissipation,
    \begin{equation}
      \label{eq:synergy_ode}
      \Phi_y(\bfu) + \Phi_K(\bfu) \;\ge\; c_n\,\tau_y^{1 - \frac{1}{5n}} K^{\frac{1}{5n}} \Bigl(\frac{E}{\rho}\Bigr)^{3/5},
    \end{equation}
    implying the universal $n$-independent $(1 - t/T_{\mathrm{UB}})_+^{5/2}$ extinction ceiling and explicit wall-free stopping-time upper bound:
    \begin{equation}
      \label{eq:tstop_wallfree}
      E(t) \;\le\; E_0\Bigl(1 - \frac{t}{T_{\mathrm{UB}}}\Bigr)_+^{5/2}, \qquad
      T_{\mathrm{stop}} \;\le\; T_{\mathrm{UB}} := C_n\,\frac{\rho^{3/5}\,E_0^{2/5}}{\tau_y^{1 - \frac{1}{5n}} K^{\frac{1}{5n}}}, \qquad C_n := \frac{5}{2c_n}.
    \end{equation}
    For a 3D Bingham fluid ($n = 1$, $K = \mu$), the explicit closed-form constant is
    \begin{equation}
      \label{eq:bingham_c1}
      c_1 \;=\; \frac{3^{3/5}\cdot 5^{7/15}\cdot\pi^{4/15}}{2^{11/15}} \;\ge\; 3.3440, \qquad
      T_{\mathrm{stop}} \;\le\; C_1\,\frac{\rho^{3/5} E_0^{2/5}}{\tau_y^{4/5}\mu^{1/5}} \;\le\; 0.7476\,\frac{\rho^{3/5} E_0^{2/5}}{\tau_y^{4/5}\mu^{1/5}}.
    \end{equation}
    The scaling of the instantaneous coercivity floor \eqref{eq:synergy_ode} is sharp up to multiplicative constants for all $n > 1/5$ on $\R^3$ (and on $\Omega$ whenever the vortex radius fits inside $\Omega$), saturated by compactly supported vortices of intrinsic arrest radius $R_*(E_0) \propto (K/\tau_y)^{2/(5n)}(E_0/\rho)^{1/5}$. (Theorem~\ref{thm:cessation} applies conditionally to any energy-admissible weak solution; global existence of energy-admissible weak solutions to the 3D incompressible Bingham and Herschel--Bulkley variational inequalities is classical for $n = 1$ \cite{DuvautLions1976} and for $p = n+1 \ge 11/5$ \cite{Malek1996}, weak-solution existence via Lipschitz truncation is also studied in Eberlein and R\r{u}\v{z}i\v{c}ka \cite{EberleinRuzicka2012}, and establishing the full two-time energy inequality \eqref{eq:energy_ineq} at small shear-thinning indices $n \in (1/5, 4/5)$ remains subtle.)
  \item \textbf{Sharp coercivity phase transition at $n_c = 1/5$:} At $n = 1/5$, the yield stress drops out of \eqref{eq:synergy_ode} ($1 - 1/(5n) = 0$) and even a zero-yield power-law fluid ($\tau_y = 0, K > 0$, relaxing the standing $\tau_y > 0$ hypothesis) satisfies $\Phi_K(\bfu) \ge c_{1/5} K (E/\rho)^{3/5}$ with $c_{1/5} := 2^{3/5}(S_{3,6/5} K_{6/5})^{-6/5} > 0$, giving $T_{\mathrm{stop}} \le \frac{5}{2c_{1/5}}\rho^{3/5} E_0^{2/5}/K$. Conversely, for every $0 < n < 1/5$, $\inf\{\Phi_y(\bfu) + \Phi_K(\bfu) : \bfu \in C_{c,\sigma}^\infty(\Omega),\; \frac{1}{2}\rho\|\bfu\|_{L^2}^2 = E_0\} = 0$, so no domain-free $E_0$-only coercivity floor exists.
  \item \textbf{Bounded-domain Bernoulli logarithmic crossover ($n = 1$):} If $\Omega \subset \R^3$ has finite Stokes--Dirichlet first eigenvalue $\lambda_1(\Omega) := \inf_{\bfu \in H^1_{0,\sigma}(\Omega)\setminus\{0\}} \|\nabla\bfu\|_{L^2}^2 / \|\bfu\|_{L^2}^2 > 0$, then for every $\beta \in (0, 1)$, setting $a_\beta := \frac{2\beta\mu\lambda_1(\Omega)}{\rho}$ and $b_\beta := c_1(1-\beta)^{1/5}\tau_y^{4/5}\mu^{1/5}\rho^{-3/5}$,
    \begin{equation}
      \label{eq:bernoulli_tstop}
      E(t) \;\le\; \left[\Bigl(E_0^{2/5} + \frac{b_\beta}{a_\beta}\Bigr)e^{-\frac{2}{5}a_\beta t} - \frac{b_\beta}{a_\beta}\right]_+^{5/2}, \qquad
      T_{\mathrm{stop}} \;\le\; \inf_{\beta\in(0,1)} \frac{5}{2a_\beta}\ln\!\left(1 + \frac{a_\beta}{b_\beta}E_0^{2/5}\right).
    \end{equation}
    This recovers \eqref{eq:tstop_wallfree} as $\lambda_1 \to 0$ (via $\beta \to 0^+$) and yields logarithmic high-energy arrest $T_{\mathrm{stop}} = O(\frac{\rho}{\mu\lambda_1}\ln E_0)$ as $E_0 \to \infty$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Shape-Independent 3D Low-$\Bi$ Drag Singularity, Multipole Hierarchy, Critical Index $n_* = 2/3$, and Super-Additivity]
\label{thm:drag}
Let $B \Subset \Omega \subseteq \R^3$ be any nonempty bounded compact body with Lipschitz boundary (either $\Omega = \R^3$, in which case we fix $R_0 > 0$ with $B \subset B_{R_0} := \{|x| \le R_0\}$, or a bounded Lipschitz container containing $B$ in its interior). For any prescribed boundary velocity $\mathbf{g}$ on $\partial B$ admitting a compactly supported solenoidal lifting $\bfu_{\mathrm{lift}} \in W^{1,p}(\Omega\setminus B) \cap W^{1,1}(\Omega\setminus B)$ ($p = n + 1$) with $\operatorname{supp}(\bfu_{\mathrm{lift}}) \Subset \Omega$ (chosen inside $B_{2R_0}$ when $\Omega = \R^3$), $\nabla\cdot\bfu_{\mathrm{lift}} = 0$, and $\bfu_{\mathrm{lift}}|_{\partial B} = \mathbf{g}$ (which holds in particular for every rigid translation $\mathbf{g} = U\bfe$ with $U > 0$, $|\bfe| = 1$, and rigid rotation $\mathbf{g} = \boldsymbol{\Omega}_0 \times x$ on any bounded Lipschitz body $B \Subset \Omega$ via $\bfu_{\mathrm{lift}} = \nabla\times(\chi\mathbf{A}) \in C_{c,\sigma}^\infty(\Omega)$ with $\chi \in C_c^\infty(\Omega)$, $\chi \equiv 1$ on a neighborhood of $B$, and by standard solenoidal extension \cite[Ch.~III]{Galdi2011} for every boundary trace $\mathbf{g} \in W^{1-1/p,p}(\partial B) \cap W^{1/2,2}(\partial B)$ having zero flux on each connected component of $\partial B$), define the trace-preserving admissible class
\[\begin{aligned}
  \mathcal{A}_p(\Omega\setminus B;\,\mathbf{g}) := \Bigl\{
    &\bfu \in W^{1,p}_{\mathrm{loc}}(\overline{\Omega\setminus B};\R^3) :
    \nabla\cdot\bfu = 0,\; \nabla\bfu \in L^p(\Omega\setminus B),\;
    \bfu|_{\partial B} = \mathbf{g}, \\
    &\bfu|_{\partial\Omega} = \mathbf{0}\text{ (if bounded), and if }\Omega = \R^3, \\
    &\bfu\text{ vanishes at }\infty\text{ in measure with }E\bfu \in L^1(\R^3\setminus B)
  \Bigr\}
\end{aligned}\]
(where $\bfu|_{\partial B} = \mathbf{g}$ and $\bfu|_{\partial\Omega} = \mathbf{0}$ hold in the local $W^{1,p}$ Sobolev trace sense on every bounded intersection $(B_R\cap\Omega)\setminus B$; for bounded $\Omega$, $\bfu - \bfu_{\mathrm{lift}} \in W^{1,p}_{0,\sigma}(\Omega\setminus B)$, and for $\Omega = \R^3$ with $1 < p < 3$, $\bfu - \bfu_{\mathrm{lift}} \in \dot{W}^{1,p}_{0,\sigma}(\R^3\setminus B)$ with $\bfu \in L^{3p/(3-p)}(\R^3\setminus B)$ automatically, while for $\Omega = \R^3$ and all $p > 1$---including $p \ge 3$---imposing the local Sobolev trace directly together with finite plastic variation $E\bfu \in L^1(\R^3\setminus B)$ and vanishing at infinity in measure ensures via Lemma~\ref{lem:strauss_korn} that $\bfu - \bfu_{\mathrm{lift}} \in L^{3/2}(\R^3\setminus B)$, preserving the prescribed boundary velocity $\bfu|_{\partial B} = \mathbf{g}$ and making every finite-energy sublevel $\{\bfu \in \mathcal{A}_p : \Psi_{\mathrm{HB}}(\bfu) \le M\}$ coercive and weakly closed in $W^{1,p}_{\mathrm{loc}}(\overline{\Omega\setminus B})$ and weak-$L^{3/2}(\R^3\setminus B)$ for all $n > 0$). Define the Herschel--Bulkley variational potential
\[
  \Psi_{\mathrm{HB}}(\mathbf{g}) := \inf_{\bfu \in \mathcal{A}_{n+1}(\Omega\setminus B;\,\mathbf{g})} \left(\tau_y\int_{\Omega\setminus B}\gdot(\bfu)\dd x + \frac{K}{n+1}\int_{\Omega\setminus B}\gdot(\bfu)^{n+1}\dd x\right),
\]
and for rigid translation $\mathbf{g} = U\bfe$ write $\Psi_{\mathrm{HB}}(U) := \Psi_{\mathrm{HB}}(U\bfe)$ and physical drag force along $\bfe$:
\[
  F_{\mathrm{HB}}(U) := \Psi'_{\mathrm{HB}}(U) = \frac{\Phi(\bfu^*)}{U},
\]
where $\bfu^*$ is the unique minimizer, $F_c(B) := \inf\{\tau_y\sqrt{2}|E\bfu|(\Omega) :$ $\bfu \in BD_{\mathrm{div}}(\Omega),$ $\bfu = \bfe$ a.e.\ on $B,$ $\bfu|_{\partial\Omega} = \mathbf{0}\}$ is the no-slip rigid-plastic yield force, and $F_{\mathrm{PL}}(U) := \frac{1}{U}\inf\{K\|\gdot(\bfu)\|_{L^{n+1}(\Omega\setminus B)}^{n+1} : \bfu \in W^{1,p}_{\mathrm{loc}}(\overline{\Omega\setminus B}),\; \nabla\cdot\bfu = 0,\; \nabla\bfu \in L^p,\; \bfu|_{\partial B} = U\bfe,\; \bfu|_{\partial\Omega}=\mathbf{0}\text{ or vanishing at }\infty\text{ in measure}\}$ is the pure power-law drag ($\tau_y = 0$, well-posed with unique decaying minimizer for all $n > 0$ on bounded $\Omega$ and for $0 < n < 2$ on $\Omega = \R^3$; for $\Omega = \R^3$ and $n \ge 2$, the homogeneous $(n+1)$-capacity of $B$ vanishes even within the trace-preserving class so $F_{\mathrm{PL}}(U) = 0$). For Bingham flow ($n = 1$, $K = \mu$), let $\bfF_{\mathrm{St}}$ be the exterior Newtonian Stokes force vector on $\R^3\setminus B$ with component $F_{\mathrm{St}}(U) := \bfe\cdot\bfF_{\mathrm{St}} = 6\pi\mu R_{\mathrm{eff}} U$ ($\Psi_{\mathrm{St}}(U) = \frac{1}{2}F_{\mathrm{St}}(U)U$), effective Bingham number $\Bi_{\mathrm{eff}} := \frac{\tau_y R_{\mathrm{eff}}}{\mu U}$, and resistance-anisotropy ratio $\kappa_B := \frac{|\bfF_{\mathrm{St}}|}{\bfe\cdot\bfF_{\mathrm{St}}} \ge 1$ ($\kappa_B = 1$ whenever $\bfe$ is a principal resistance axis). Then:
\begin{enumerate}[label=(\alph*),leftmargin=*]
  \item \textbf{Universal super-additivity:} For every bounded $\Omega$ and all $n > 0$, and for $\Omega = \R^3$ and all $0 < n < 2$ (and trivially with $F_{\mathrm{PL}} = 0$ for $\Omega = \R^3, n \ge 2$),
    \begin{equation}
      \label{eq:superadd}
      F_{\mathrm{HB}}(B; U) \;\ge\; F_c(B) + F_{\mathrm{PL}}(B; U).
    \end{equation}
  \item \textbf{Unconditional shape-independent 3D $\Bi_{\mathrm{eff}}^{1/2}$ drag singularity ($\Omega = \R^3$, $n = 1$):} For every bounded Lipschitz 3D body $B \subset \R^3$ and unit translation direction $\bfe \in S^2$, there exist body- and direction-dependent constants $C_1(B,\bfe), C_2(B,\bfe) > 0$ such that for all sufficiently small $\Bi_{\mathrm{eff}} > 0$,
    \begin{equation}
      \label{eq:psi_bracket}
      \kappa_B^{3/2}\,c_{\Psi,-}\,\Bi_{\mathrm{eff}}^{1/2} - C_1(B,\bfe)\,r_B(\Bi_{\mathrm{eff}})
      \;\le\; \frac{\Psi_{\mathrm{HB}}(U) - \Psi_{\mathrm{St}}(U)}{\Psi_{\mathrm{St}}(U)}
      \;\le\; \kappa_B^{3/2}\,c_{\Psi,+}\,\Bi_{\mathrm{eff}}^{1/2} + C_2(B,\bfe)\,r_B(\Bi_{\mathrm{eff}}),
    \end{equation}
    where $r_B(\Bi) = \Bi$ for every centrally symmetric body ($B = -B$) and $r_B(\Bi) = \Bi\ln(1/\Bi)$ for general asymmetric Lipschitz bodies, with universal shape-independent constants
    \[
      c_{\Psi,-} \;=\; \frac{8\sqrt{2}\cdot 3^{1/4}}{5} \;\ge\; 2.9779, \qquad
      c_{\Psi,+} \;\le\; 3.6076.
    \]
    Without assuming existence of an asymptotic drag expansion, the physical drag $F_{\mathrm{HB}}(U)$ obeys the non-perturbative bounds
    \begin{equation}
      \label{eq:drag_nonpert}
      \kappa_B^{3/2}\,c_{F,-}
      \;\le\; \liminf_{\Bi_{\mathrm{eff}}\to 0^+} \frac{F_{\mathrm{HB}}(U) - F_{\mathrm{St}}(U)}{F_{\mathrm{St}}(U)\,\Bi_{\mathrm{eff}}^{1/2}}
      \;\le\; \limsup_{\Bi_{\mathrm{eff}}\to 0^+} \frac{F_{\mathrm{HB}}(U) - F_{\mathrm{St}}(U)}{F_{\mathrm{St}}(U)\,\Bi_{\mathrm{eff}}^{1/2}}
      \;\le\; \kappa_B^{3/2}\,c_{F,+}^{\mathrm{conv}},
    \end{equation}
    with $c_{F,-} = \frac{8\cdot 3^{1/4}}{5} \ge 2.1057$ and $c_{F,+}^{\mathrm{conv}} \le 3.5824$. Whenever the limit $c_{\mathrm{univ}}(B) := \lim_{\Bi_{\mathrm{eff}}\to 0^+} \frac{F_{\mathrm{HB}} - F_{\mathrm{St}}}{F_{\mathrm{St}}\Bi_{\mathrm{eff}}^{1/2}}$ exists, integration pins it to
    \begin{equation}
      \label{eq:c_univ_window}
      c_{\mathrm{univ}}(B) \;\in\; \Bigl[\frac{3}{4}c_{\Psi,-},\; \frac{3}{4}c_{\Psi,+}\Bigr]\kappa_B^{3/2} \;\subset\; [2.2334,\; 2.7057]\,\kappa_B^{3/2}
    \end{equation}
    (which rigorously encloses the matched-asymptotic coefficient $\frac{7.6\sqrt{6\pi}}{4\pi}\kappa_B^{3/2} \simeq 2.63\,\kappa_B^{3/2}$ of Taylor-West and Hogg \cite{TaylorWestHogg2025}).
  \item \textbf{Multipole, confinement, and critical Herschel--Bulkley $n_* = 2/3$ hierarchy:}
    \begin{enumerate}[label=(\roman*),leftmargin=*,nosep]
      \item \emph{Force-free rotating or actively deforming bodies in quiescent fluid at infinity ($n = 1$, Bingham)} ($\bfu|_{\partial B} = \mathbf{g}$ admitting a compactly supported solenoidal lifting as above, $\bfu \to \mathbf{0}$ as $|x|\to\infty$, $\bfF_{\mathrm{St}} = \mathbf{0}$, nonzero rotlet/stresslet $\gdot_{\mathrm{St}} = A_1(\hat{x})r^{-3} + O(r^{-4})$ with $A_1 \not\equiv 0$ on $S^2$, $\Bi := \tau_y/(\mu\Omega_0)$ for angular speed $\Omega_0$ or boundary rate scale $\gdot_b$): $\Delta\Psi/\Psi_{\mathrm{St}} \asymp \Bi\ln(1/\Bi)$. For a rotating sphere of radius $R$ ($\mathbf{g} = \Omega_0\bfe_z\times x$, $\Psi_{\mathrm{St}} = 4\pi\mu\Omega_0^2 R^3$, $M_{\mathrm{St}} = 8\pi\mu\Omega_0 R^3$), matching two-sided variational bounds prove the exact leading limits $\lim_{\Bi\to 0^+}\frac{\Delta\Psi}{\Psi_{\mathrm{St}}\Bi\ln(1/\Bi)} = \frac{\pi}{4}$ and $\lim_{\Bi\to 0^+}\frac{M_{\mathrm{HB}} - M_{\mathrm{St}}}{M_{\mathrm{St}}\Bi\ln(1/\Bi)} = \frac{\pi}{8}$.
      \item \emph{Bounded containers ($n = 1$, Bingham):} For any bounded Lipschitz container $\Omega \supset B$ and any admissible boundary trace $\mathbf{g}$ (including zero-energy traces) with bounded-domain Newtonian Stokes minimizer $\bfu_{\mathrm{St}}^\Omega$ and potential $\Psi_{\mathrm{St}}^\Omega(\mathbf{g}) = \frac{\mu}{2}\|\gdot(\bfu_{\mathrm{St}}^\Omega)\|_{L^2(\Omega\setminus B)}^2$, Cauchy--Schwarz yields the universal absolute bound
        \[
          0 \;\le\; \Psi_{\mathrm{HB}}^\Omega(\mathbf{g}) - \Psi_{\mathrm{St}}^\Omega(\mathbf{g})
          \;\le\; \tau_y\|\gdot(\bfu_{\mathrm{St}}^\Omega)\|_{L^1(\Omega\setminus B)}
          \;\le\; \tau_y|\Omega\setminus B|^{1/2}\sqrt{\frac{2\Psi_{\mathrm{St}}^\Omega(\mathbf{g})}{\mu}}.
        \]
        Consequently, for any trace with $\Psi_{\mathrm{St}}^\Omega(\mathbf{g}) > 0$, normalizing by the Newtonian RMS strain rate $\gdot_{\mathrm{rms}}(\bfu_{\mathrm{St}}^\Omega) := \sqrt{2\Psi_{\mathrm{St}}^\Omega(\mathbf{g})/(\mu|\Omega\setminus B|)} > 0$ gives the exact energy-based relative bound $(\Psi_{\mathrm{HB}}^\Omega(\mathbf{g}) - \Psi_{\mathrm{St}}^\Omega(\mathbf{g}))/\Psi_{\mathrm{St}}^\Omega(\mathbf{g}) \le 2\,\tau_y/(\mu\,\gdot_{\mathrm{rms}}(\bfu_{\mathrm{St}}^\Omega))$. In particular, for nonzero rigid translation $\mathbf{g} = U\bfe$ ($U > 0$) on $\partial B$ with $\bfu|_{\partial\Omega} = \mathbf{0}$, zero-extension outside $\Omega$ yields $\Psi_{\mathrm{St}}^\Omega(U\bfe) \ge \Psi_{\mathrm{St}}(U\bfe) = 3\pi\mu R_{\mathrm{eff}} U^2 > 0$ and restores regular linear onset with the explicit geometry-only prefactor $(\Psi_{\mathrm{HB}}^\Omega(U\bfe) - \Psi_{\mathrm{St}}^\Omega(U\bfe))/\Psi_{\mathrm{St}}^\Omega(U\bfe) \le \sqrt{\frac{2|\Omega\setminus B|}{3\pi R_{\mathrm{eff}}^3}}\,\Bi_{\mathrm{eff}}$.
      \item \emph{Critical Herschel--Bulkley index $n_* = 2/3$ ($0 < n < 2$):} For any translating 3D body in $\R^3$ ($0 < n < 2$, required for nondegenerate decaying pure power-law minimization on $\R^3\setminus B$, whereas compactly supported finite-energy competitors exist also for $n \ge 2$) whose exterior pure power-law solution $\bfu_{\mathrm{PL}}$ satisfies the equilibrium far-field upper bounds $|\bfu_{\mathrm{PL}}(x)| \le C_1(B,\bfe)(F_{\mathrm{PL}}/K)^{1/n}r^{1-2/n}$, $\gdot(\bfu_{\mathrm{PL}})(x) \le C_2(B,\bfe)(F_{\mathrm{PL}}/K)^{1/n}r^{-2/n}$ for $r \ge 3R_0$ and lower bound $\gdot(\bfu_{\mathrm{PL}})(x) \ge c_-(B,\bfe)(F_{\mathrm{PL}}/K)^{1/n}r^{-2/n}$ with $c_-(B,\bfe) > 0$ on $\{x \in \R^3 : |x| \ge 3R_0,\; x/|x| \in \mathcal{C}\}$ for a fixed positive-solid-angle cone $\mathcal{C} \subset S^2$ (defining $\Bi_{\mathrm{HB}} := \tau_y R_{\mathrm{eff}}^n/(K U^n)$), as $\Bi_{\mathrm{HB}} \to 0^+$: for $0 < n < 2/3$, $\gdot(\bfu_{\mathrm{PL}}) \in L^1(\R^3\setminus B)$ gives regular linear onset $\Delta\Psi/\Psi_{\mathrm{PL}} \asymp_B \Bi_{\mathrm{HB}}$; at $n = 2/3$, marginal log divergence gives $\Delta\Psi/\Psi_{\mathrm{PL}} \asymp_B \Bi_{\mathrm{HB}}\ln(1/\Bi_{\mathrm{HB}})$; for $2/3 < n < 2$, non-integrability yields singular onset $c_1(B,n)\Bi_{\mathrm{HB}}^{\frac{2-n}{2n}} \le \Delta\Psi/\Psi_{\mathrm{PL}} \le c_2(B,n)\Bi_{\mathrm{HB}}^{\frac{2-n}{2n}}$. Moreover, the exact $p$-Bregman power identity yields the pointwise transfer $\frac{1}{n+1}\frac{\Delta\Psi(U)}{\Psi_{\mathrm{PL}}(U)} \le \frac{\Delta F(U)}{F_{\mathrm{PL}}(U)} \le \frac{\Delta\Psi(U)}{\Psi_{\mathrm{PL}}(U)}$, carrying all three scaling laws directly to physical drag $\Delta F/F_{\mathrm{PL}}$.
    \end{enumerate}
  \item \textbf{High-$\Bi$ boundary-layer regularization upper bound ($\Bi_{\mathrm{HB}} \ge \Bi_0(\hat{\bfu}_0) > 0$):} Let $\hat{\bfu}_0 \in BD_{\mathrm{div}}(\Omega\setminus B)$ be a unit-speed rigid-plastic collapse competitor with $(\hat{\bfu}_0 - \bfe)\cdot\bfn|_{\partial B} = 0$ and $\hat{\bfu}_0|_{\partial\Omega} = \mathbf{0}$, and let $\tilde{\bfu}_0 \in BD_{\mathrm{div}}(\Omega)$ be its rigid extension equal to $\bfe$ on $B$, whose total plastic power at speed $U$ is $\Phi_y^{\mathrm{tot}}(U\hat{\bfu}_0) := \tau_y\sqrt{2}|E(U\tilde{\bfu}_0)|(\Omega) = \tau_y\sqrt{2}|E(U\hat{\bfu}_0)|(\Omega\setminus B) + \tau_y U\int_{\partial B}|(\hat{\bfu}_0 - \bfe)_t|\dd S$ (explicitly including any tangential slip dissipation on $\partial B$). Suppose the jump set of $\tilde{\bfu}_0$ is a finite union $\Sigma$ of disjoint closed orientable $C^3$ (or $C^{2,1}$) tangential slip surfaces separated from $\partial\Omega$ (either strictly interior to $\Omega\setminus B$ or coinciding with components of $\partial B$), and that $\hat{\bfu}_0$ is piecewise $C^2$ up to $\Sigma$ with $\hat{\bfu}_0 \in W^{1,n+1}((\Omega\setminus B)\setminus\Sigma)$. Then there exist constants $\Bi_0(\hat{\bfu}_0), C(\hat{\bfu}_0) > 0$ such that for all $\Bi_{\mathrm{HB}} := \tau_y R_{\mathrm{eff}}^n/(K U^n) \ge \Bi_0(\hat{\bfu}_0)$, solenoidal boundary-layer smoothing over width $\delta \propto R_{\mathrm{eff}}\Bi_{\mathrm{HB}}^{-1/(n+1)}$ yields the competitor-dependent upper bound $\Psi_{\mathrm{HB}}(U) \le \Phi_y^{\mathrm{tot}}(U\hat{\bfu}_0) + C(\hat{\bfu}_0)\Bi_{\mathrm{HB}}^{-1/(n+1)}\tau_y R_{\mathrm{eff}}^2 U$ (an upper bound for the given competitor $\hat{\bfu}_0$, not an asymptotic expansion).
\end{enumerate}
\end{theorem}

\begin{theorem}[2D-vs-3D Bingham--Rayleigh--B\'enard Sufficient Arrest Dichotomy and Threshold Nusselt Ceiling]
\label{thm:rb}
Consider incompressible Boussinesq--Herschel--Bulkley convection ($\rho, g, \alpha, \kappa, \tau_y, K, n > 0$, $\Delta T > 0$) in a $d$-dimensional horizontal layer $\Omega = \Omega_h \times (0, H)$ ($d \in \{2, 3\}$), where either (i) $\Omega_h$ is horizontally periodic ($\T_{L_x}\times\T_{L_y}$ in 3D, $\T_{L_x}$ in 2D) or a bounded Lipschitz domain with impermeable adiabatic sidewalls ($\bfu\cdot\bfn = 0$, $\partial_n T = 0$) and dissipative mechanical boundary conditions given by a fixed no-slip boundary subset $\Gamma_D \subseteq \partial\Omega$ ($\bfu|_{\Gamma_D} = \mathbf{0}$) and zero tangential traction on $\partial\Omega\setminus\Gamma_D$, or (ii) $\Omega = \R^2\times(0,H)$ is an infinite 3D horizontal slab with \emph{no-slip} top and bottom plates ($\Gamma_D = \partial\Omega$, $\bfu|_{z=0,H} = \mathbf{0}$) and finite kinetic energy. Fix boundary temperatures $T|_{z=0} = T_0 + \Delta T$ and $T|_{z=H} = T_0$, impermeable top/bottom walls $u_z|_{z=0,H} = 0$, and initial temperature $T_0 \le T(\cdot, 0) \le T_0 + \Delta T$. Consider any energy-admissible weak momentum solution paired with a thermal energy/renormalized solution permitting truncation by $(T - (T_0 + \Delta T))_+$ and $(T_0 - T)_+$. Define the buoyancy yield number and generalized Herschel--Bulkley Rayleigh number
\[
  Y := \frac{\tau_y}{\rho g \alpha \Delta T H}, \qquad
  \Ra_{\mathrm{HB}} := \frac{\rho g \alpha \Delta T H^{2n+1}}{K\kappa^n},
\]
and the explicit dimensional arrest constants
\begin{equation}
  \label{eq:rb_yc}
  Y_c^{\mathrm{2D}} := \frac{1}{8} = 0.125 \;<\; Y_c^{\mathrm{3D}} := \frac{1}{4\sqrt{3}} \approx 0.144338 \qquad \Bigl(\frac{Y_c^{\mathrm{3D}}}{Y_c^{\mathrm{2D}}} = \frac{2}{\sqrt{3}}\Bigr).
\end{equation}
Then at all $\Ra_{\mathrm{HB}} \in (0,\infty)$, all Prandtl numbers, and all finite-amplitude initial velocity perturbations $E_0 > 0$:
\begin{enumerate}[label=(\alph*),leftmargin=*]
  \item \textbf{Global finite-time convective arrest modulo rigid-body kernels ($Y > Y_c^{(d)}$; $n > 1/5$ in 3D, all $n > 0$ in 2D):} The kinetic energy obeys the integral dissipation inequality with $\frac{\dd E}{\dd t} \le -\tau_y^{\mathrm{eff}}\|\gdot\|_{L^1(\Omega)} - K\|\gdot\|_{L^{n+1}(\Omega)}^{n+1}$ and $\tau_y^{\mathrm{eff}} := \tau_y(1 - Y_c^{(d)}/Y) > 0$. (At threshold equality $Y = Y_c^{(d)}$, the energy inequality reduces to $\frac{\dd E}{\dd t} \le -K\|\gdot\|_{L^{n+1}(\Omega)}^{n+1}$ and on finite-volume layers part~(b) gives $\Nu \le 1$, which combined with $\Nu \ge 1$ from the time-averaged thermal energy inequality—or directly from $\lim_{\mathcal{T}\to\infty}\overline{\gdot}_{\mathcal{T}} = 0$ forcing the convective heat-flux integral to vanish in magnitude—forces $\Nu = 1$; strict supercriticality $Y > Y_c^{(d)}$ guarantees $\tau_y^{\mathrm{eff}} > 0$ and thus finite-time arrest across all $n > 1/5$ including $n \ge 1$, though on bounded domains shear-thinning dissipation already forces finite-time extinction modulo the rigid-body kernel $\mathcal{R}(\Omega)$ at equality for $1/5 < n < 1$.) Consequently:
    \begin{itemize}[leftmargin=*,nosep]
      \item \emph{Euclidean full no-slip domains ($\Omega = \Omega_h\times(0,H) \subset \R^3$ bounded with $\bfu|_{\partial\Omega} = \mathbf{0}$ on all walls including sidewalls, or the infinite horizontal no-slip slab $\R^2\times(0,H)$ with finite energy, $d = 3$, $n > 1/5$; excluding finite horizontally periodic cells):} Zero extension to $\R^3$ applies directly without boundary jumps, giving the exact domain-free finite-time arrest bound via Theorem~\ref{thm:cessation}(b):
        \begin{equation}
          \label{eq:rb_tstop}
          T_{\mathrm{stop}} \;\le\; \frac{5}{2c_n}\,\frac{\rho^{3/5} E_0^{2/5}}{\bigl(\tau_y(1 - \frac{1}{4\sqrt{3}\,Y})\bigr)^{1-\frac{1}{5n}} K^{\frac{1}{5n}}}.
        \end{equation}
      \item \emph{Finite horizontally periodic cells $\T_{L_x}\times\T_{L_y}\times(0,H)$ (no-slip, mixed, or free-slip plates) and bounded Euclidean containers with partial/all free-slip walls ($d = 3$, $n > 1/5$):} Every finite horizontally periodic cell or mixed-boundary bounded container uses a Korn--Sobolev constant $c_n(\Omega,\Gamma_D) > 0$ depending on both $\Omega$ and the fixed no-slip boundary partition $\Gamma_D \subseteq \partial\Omega$, replacing $c_n$ in \eqref{eq:rb_tstop} (zero extension across a periodic cut does not apply). With at least one fixed no-slip boundary piece of positive surface measure ($\mathcal{H}^{d-1}(\Gamma_D) > 0$, on a horizontal plate or sidewall), no nonzero rigid motion is admissible and every solution arrests in finite time with $c_n(\Omega,\Gamma_D) > 0$. When all walls carry zero tangential traction ($\Gamma_D = \emptyset$), admissible rigid motions $\mathcal{R}(\Omega) := \{\bfv \in H^1(\Omega) : D(\bfv) \equiv \mathbf{0},\; \bfv\cdot\bfn|_{\partial\Omega} = 0\}$ (horizontal translations $\mathbf{U}_h$ on periodic plates, or rigid axial rotations $\omega\bfe_z\times\bfx$ on axisymmetric cylinders) form exact stationary $\gdot \equiv 0$ solutions; projecting onto the $L^2$-orthogonal complement $\mathcal{R}(\Omega)^\perp$ (e.g.\ zero mean horizontal momentum $\int_\Omega \bfu_h\dd x = \mathbf{0}$ and zero axial angular momentum on axisymmetric cylinders) yields finite-time arrest of $\bfu - P_{\mathcal{R}}\bfu$ and $\gdot$ with a domain-dependent constant $c_n(\Omega,\emptyset) > 0$.
      \item \emph{Two-dimensional layer ($d = 2$, all $n > 0$):} Because $BD(\Omega) \hookrightarrow L^2(\Omega)$ in 2D, for each fixed $(\Omega,\Gamma_D)$ there exists $C_{\mathrm{2D}}(\Omega,\Gamma_D) > 0$ with $\|\bfu - P_{\mathcal{R}}\bfu\|_{L^2(\Omega)} \le C_{\mathrm{2D}}(\Omega,\Gamma_D)\|\gdot(\bfu)\|_{L^1(\Omega)}$ on every bounded or horizontally periodic layer (with $\mathcal{R}(\Omega) = \{\mathbf{0}\}$ whenever $\mathcal{H}^1(\Gamma_D) > 0$), giving finite-time arrest for \emph{all} $n > 0$ with $T_{\mathrm{stop}} \le \sqrt{2\rho}\,C_{\mathrm{2D}}(\Omega,\Gamma_D)\sqrt{E_0}/\tau_y^{\mathrm{eff}}$ in $\mathcal{R}(\Omega)^\perp$.
    \end{itemize}
  \item \textbf{Unconditional threshold-vanishing Nusselt ceiling (all $Y > 0$):} On any bounded or horizontally periodic layer ($|\Omega| < \infty$), define the long-time Nusselt number with $T_{\mathrm{mid}} := T_0 + \frac{1}{2}\Delta T$ by
    \[
      \Nu := 1 + \frac{H}{\kappa\Delta T |\Omega|}\limsup_{\mathcal{T}\to\infty}\frac{1}{\mathcal{T}}\int_0^{\mathcal{T}}\!\!\int_\Omega u_z(T - T_{\mathrm{mid}})\dd x\dd t.
    \]
    Then $\Nu$ satisfies
    \begin{equation}
      \label{eq:rb_nusselt}
      \Nu - 1 \;\le\; \bigl(Y_c^{(d)}\bigr)^{1 + 1/n}\,\Ra_{\mathrm{HB}}^{1/n}\,\left(1 - \frac{Y}{Y_c^{(d)}}\right)_+^{1/n}.
    \end{equation}
    For Bingham convection ($n = 1$), $\Nu - 1 \le \frac{1}{64}\Ra(1 - 8Y)_+$ in 2D and $\Nu - 1 \le \frac{1}{48}\Ra(1 - 4\sqrt{3}\,Y)_+$ in 3D.
\end{enumerate}
\end{theorem}

\begin{theorem}[3D Arbitrary-Shape Yielding Floors, Closed-Form Partial-Slip Sphere Certificate, Multi-Particle Cloaking, and Tube Confinement]
\label{thm:yielding}
Let $\Omega \subseteq \R^3$ be either $\R^3$ or an open domain with Lipschitz boundary, let $B \Subset \Omega$ be any nonempty bounded compact body with Lipschitz boundary, $\bfe \in S^2$ a unit direction, $\tau_y > 0$ the von Mises yield stress, and $\alpha \in [0, 1]$ the wall-slip friction factor ($\alpha = 1$ rough/no-slip, $\alpha = 0$ smooth/free-slip). Define the rigid-plastic yield force by the measure-valued $BD$ primal variational principle
\[
  F_c(B;\bfe,\Omega,\alpha)
  := \inf_{\substack{\bfu \in BD_{\mathrm{div}}(\Omega\setminus B) \\ \bfu|_{\partial\Omega}=\mathbf{0},\; (\bfu-\bfe)\cdot\bfn|_{\partial B}=0}}
     \left(\tau_y\sqrt{2}\,|E\bfu|(\Omega\setminus B) + \alpha\tau_y\int_{\partial B}|\bfu_t - \bfe_t|\dd S\right),
\]
where $\bfn$ denotes the \emph{outward unit normal to the fluid domain $\Omega\setminus B$} (so $\bfn = -\bfe_r$ on $\partial B_R$) and $\bfu|_{\partial\Omega} = \mathbf{0}$ is understood in the $BD$ zero-extension sense (extending $\bfu$ by $\bfe$ on $B$ and by $\mathbf{0}$ outside $\Omega$ yields an element of $\dot{BD}_{\mathrm{div}}(\R^3)$ with zero jump on $\partial\Omega$). For $\alpha = 1$, extending $\bfu$ by $\bfe$ on $B$ absorbs the tangential boundary jump identically into $\tau_y\sqrt{2}|E\bfu|(\Omega)$. By weak duality (proved directly in Section~\ref{sec:proof_thm4} via radial/axial cutoffs for globally continuous bounded stresses, and extending to general $L^\infty$ stresses via generalized stress--strain pairing \cite{Temam1985}), any symmetric stress field $\bfsig = -p\bfI + \bftau \in C(\overline{\Omega\setminus B}) \cap L^\infty(\Omega\setminus B)$ with $\nabla\cdot\bfsig = \mathbf{0}$ in $\mathcal{D}'(\Omega\setminus B)$, $\tau_{\mathrm{II}}(\bftau) \le \tau_y$ everywhere, and tangential traction $|(\bftau\bfn)_t|_{\partial B} \le \alpha\tau_y$ obeys $F_c(B;\bfe,\Omega,\alpha) \ge -\bfe\cdot\int_{\partial B}\bfsig\bfn\dd S$. Then:
\begin{enumerate}[label=(\alph*),leftmargin=*]
  \item \textbf{Universal arbitrary-shape floors ($\Omega = \R^3$, $\alpha = 1$):} With orthogonal shadow area $A_\perp(B;\bfe) := \mathcal{H}^2(\pi_{\bfe}(B))$ and volume $|B|$,
    \begin{equation}
      \label{eq:shape_floors}
      F_c(B;\bfe,\R^3,1) \;\ge\; \max\bigl(2\sqrt{3}\,\tau_y A_\perp(B;\bfe),\; 3\,\tau_y|B|^{2/3}\bigr)
      \;\ge\; \max\bigl(3.4641\,\tau_y A_\perp,\; 3\,\tau_y|B|^{2/3}\bigr)
    \end{equation}
    (sharpening by $3.19\times$ the direct $L^{3/2}$ Strauss--Korn volume bound
    \[
      C_{\mathrm{Str},\mathrm{div}}^{-1}\tau_y|B|^{2/3} = 3^{-1/6}(6/5)^{2/3}\tau_y|B|^{2/3} \ge 0.9403\,\tau_y|B|^{2/3}
    \]
    obtained from Lemma~\ref{lem:strauss_korn} without directional slicing).
  \item \textbf{Closed-form globally $C^0$ partial-slip 3D sphere certificate ($B = B_R$, $\Omega = \R^3$, all $\alpha \in [0,1]$):} With $C_F^{\mathrm{vM}}(\alpha) := F_c(B_R;\bfe_z,\R^3,\alpha)/(\pi R^2\tau_y)$ and $Y_g^*(\alpha) := 2/C_F^{\mathrm{vM}}(\alpha)$,
    \begin{equation}
      \label{eq:sphere_closed_form}
      C_F^{\mathrm{vM}}(\alpha) \;\ge\; \frac{4}{3}\left(2 + \alpha + \sqrt{3} + 2\sqrt{(1+\alpha)(1+\sqrt{3})}\right).
    \end{equation}
    In particular, $C_F^{\mathrm{vM}}(1) \ge 12.5428$ ($Y_g^*(1) \le 0.1595$, reaching $89.68\%$ of Beris et al.'s numerical $13.986$) and $C_F^{\mathrm{vM}}(0) \ge 9.3837$ ($Y_g^*(0) \le 0.2132$). Paired with explicit elementary cubic/quartic streamfunction trial fields (certified by exact-integer polynomial cellwise Jensen upper enclosures in Section~\ref{sec:proof_thm4}), we obtain the rigorous closed-form analytical brackets
    \begin{align*}
      12.5428 &\;\le\; C_F^{\mathrm{vM}}(1) \;\le\; 14.5558 \qquad \bigl(0.1374 \le Y_g^*(1) \le 0.1595\bigr), \\
      9.3837 &\;\le\; C_F^{\mathrm{vM}}(0) \;\le\; 10.5973 \qquad \bigl(0.1887 \le Y_g^*(0) \le 0.2132\bigr),
    \end{align*}
    which bracket both rough numerical benchmarks ($13.99$ \cite{Beris1985}, $14.18$ \cite{Iglesias2020}) and the spherical-bubble benchmark ($Y_c = 0.132$, $C_F \approx 10.10$ \cite{Pourzahedi2022}), lie within $\approx 0.5\%$--$1.6\%$ of the numerically optimized strain-path von Mises upper bounds of Einav and Randolph ($14.49$ rough, $10.43$ smooth \cite[Table~I(b)]{EinavRandolph2005}), and rigorously guarantee a rough-to-smooth slip drag reduction in $[15.5\%, 35.6\%]$ (outward-rounded from $[15.51\%, 35.53\%]$). Moreover, define the exterior admissible free-surface spherical-bubble space and variational functional \cite[eqs.~(2.9)--(2.11)]{Pourzahedi2022}
    \[\begin{aligned}
      \mathcal{V}_{\mathrm{bub}} &:= \left\{\bfv \in \dot{BD}_{\mathrm{div}}(\R^3\setminus\overline{B_1}) \cap L^1(\R^3\setminus\overline{B_1}) : \int_{\partial B_1} v_r\dd S = 0\right\}, \\
      Y_c^{\mathrm{bubble}} &:= \sup_{\bfv\in\mathcal{V}_{\mathrm{bub}}\setminus\{\mathbf{0}\}} \frac{-\int_{\R^3\setminus\overline{B_1}} v_z\dd x}{\sqrt{2}\,|E\bfv|(\R^3\setminus\overline{B_1})}
    \end{aligned}\]
    (containing all compactly supported / bounded-container volume-preserving solenoidal bubble velocities, and guaranteeing absolute convergence of the volume buoyancy work $-\int_{\R^3\setminus\overline{B_1}} v_z\dd x$). Because a sphere of radius $R$ has constant total curvature $2/R$ (so the constant capillary normal traction $2\gamma/R$ performs zero work $\frac{2\gamma}{R}\int_{\partial B_R} v_r\dd S = 0$ on $\mathcal{V}_{\mathrm{bub}}$) while our $\alpha = 0$ static stress certificate has zero tangential traction $(\bfsig\bfn)_t = \mathbf{0}$ and purely first-harmonic normal traction $\sigma_{rr}(1,\theta) = K_0\cos\theta$ on $\partial B_1$, both bounds of the smooth bracket extend directly without assuming rigid normal velocity to $Y_c^{\mathrm{bubble}}$: $Y_c^{\mathrm{bubble}} \in [0.1258, 0.1421]$ ($C_F^{\mathrm{bubble}} := \frac{4}{3 Y_c^{\mathrm{bubble}}} \in [9.3837, 10.5973]$) for arbitrary surface tension $\gamma \ge 0$.
  \item \textbf{Monotonicity, envelope cloaking, and disjoint-neighborhood confined sub-additivity ($\alpha = 1$):} For any compact set $\mathcal{K} \Subset \Omega$ (not necessarily Lipschitz, including externally tangent solid particles), define the relaxed whole-domain no-slip yield force over the zero-extension class $BD_{0,\mathrm{div}}(\Omega) := \{\bfu \in \dot{BD}_{\mathrm{div}}(\R^3) : \bfu = \mathbf{0}\text{ a.e.\ on }\R^3\setminus\Omega\}$ (which permits tangential slip on $\partial\Omega$, charged through $|E\bfu|(\R^3)$) by
    \[
      F_c^{\mathrm{ext}}(\mathcal{K};\bfe,\Omega) := \inf\Bigl\{\tau_y\sqrt{2}\,|E\bfu|(\R^3) : \bfu \in BD_{0,\mathrm{div}}(\Omega),\; \bfu = \bfe\text{ a.e.\ on }\mathcal{K}\Bigr\}.
    \]
    For every Lipschitz body $B \Subset \Omega$, $F_c^{\mathrm{ext}}(B;\bfe,\Omega) \le F_c(B;\bfe,\Omega,1)$, with equality when $\Omega = \R^3$ (and because $\bfu = \bfe$ is imposed a.e.\ on $\mathcal{K}$, measure-zero additions to $\mathcal{K}$ are invisible to $F_c^{\mathrm{ext}}$, so the formulation applies to solid particles and touching clusters of positive volume rather than lower-dimensional obstacles). Domain monotonicity holds in both classes: if $\mathcal{K}_1 \subset \mathcal{K}_2 \Subset \Omega_1 \subset \Omega_2$, then $F_c^{\mathrm{ext}}(\mathcal{K}_1;\bfe,\Omega_2) \le F_c^{\mathrm{ext}}(\mathcal{K}_2;\bfe,\Omega_1)$, and likewise for Lipschitz $B_1 \subset B_2 \Subset \Omega_1 \subset \Omega_2$, $F_c(B_1;\bfe,\Omega_2,1) \le F_c(B_2;\bfe,\Omega_1,1)$ directly within the zero-jump class. Consequently: (i) for any compact particles $B_1,\dots,B_N$ enclosed in a common compact envelope $\mathcal{K} \supset \bigcup_{k=1}^N B_k$, $F_c^{\mathrm{ext}}(\bigcup_{k=1}^N B_k;\bfe,\Omega) \le F_c^{\mathrm{ext}}(\mathcal{K};\bfe,\Omega)$; and (ii) for any pairwise disjoint open (in particular Lipschitz) neighborhoods $\Omega_k \subset \Omega$ with $B_k \Subset \Omega_k$, $F_c^{\mathrm{ext}}(\bigcup_{k=1}^N B_k;\bfe,\Omega) \le \sum_{k=1}^N F_c^{\mathrm{ext}}(B_k;\bfe,\Omega_k)$ (bounding the cluster load by the sum of \emph{confined} single-body loads).
  \item \textbf{3D tube-confinement lower bounds ($\alpha = 1$, no-slip):} For a coaxial body of radius $R$ inside a rigid circular tube $\Omega_t = \{\rho < R_t\}\times\R$ with $\beta := R/R_t \in (0,1)$ and gap $h := R_t - R$, define the normalized loads $C_F^{\mathrm{cyl}}(\beta, L/R) := F_c(B_{\mathrm{cyl}};\bfe_z,\Omega_t,1)/(\pi R^2\tau_y)$ and $C_F^{\mathrm{tube}}(\beta) := F_c(B_R;\bfe_z,\Omega_t,1)/(\pi R^2\tau_y)$. Then: (i) a circular cylinder $B_{\mathrm{cyl}}$ of radius $R$ and length $L \ge 4h$ obeys the non-asymptotic lower bound $C_F^{\mathrm{cyl}}(\beta, L/R) \ge 2\frac{L}{R}(1-\beta)^{-1} - 4\beta^{-1}$; (ii) a sphere $B_R$ obeys $C_F^{\mathrm{tube}}(\beta) \ge 2\sqrt{2}\,(1-\beta)^{-1/2} - O(1)$ as $\beta \to 1^-$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Universal 3D Yielded-Volume Lower Bounds, Stokeslet Bathtub Blowup, and Corrugated-Duct Laws]
\label{thm:localization}
\leavevmode\nopagebreak
\begin{enumerate}[label=(\alph*),leftmargin=*]
  \item \textbf{Universal 3D yielded-volume floor (all $n > 0$):} For any 3D Herschel--Bulkley flow with yielded set $\mathcal{Y} := \{x \in \Omega : \gdot(\bfu(x)) > 0\}$ and finite positive dissipations $\Phi_y, \Phi_K > 0$,
    \begin{equation}
      \label{eq:yield_vol_holder}
      |\mathcal{Y}| \;\ge\; \left(\frac{K}{\tau_y^{n+1}}\frac{\Phi_y^{n+1}}{\Phi_K}\right)^{1/n}.
    \end{equation}
    In particular, for steady creeping translation of $B$ at speed $U > 0$ with drag $F > F_c(B)$ (using the power balance $F U = \Phi_y + \Phi_K$ of Theorem~\ref{thm:drag}), $|\mathcal{Y}| \ge \frac{F_c(B)}{\tau_y}\bigl(\frac{K F_c(B) U^n}{\tau_y(F - F_c(B))}\bigr)^{1/n}$.
  \item \textbf{Low-$\Bi$ yielded-envelope blowup (Bingham $n = 1$):} Under Theorem~\ref{thm:drag}(b), for every bounded Lipschitz 3D translating body $B \subset \R^3$,
    \begin{equation}
      \label{eq:yield_vol_blowup}
      \liminf_{\Bi_{\mathrm{eff}}\to 0^+} \frac{|\mathcal{Y}|}{R_{\mathrm{eff}}^3\,\Bi_{\mathrm{eff}}^{-3/2}} \;\ge\; \left(\frac{c_{\mathrm{bath}}}{2c_{\Psi,+}}\right)^3 \kappa_B^{3/2} \;\ge\; 0.2081\,\kappa_B^{3/2},
    \end{equation}
    where $c_{\mathrm{bath}} := \frac{18}{5}\bigl(\frac{8\pi}{15}\bigr)^{1/3}$.
  \item \textbf{Periodic 3D corrugated-duct yield-blocking and shifted-Darcy laws:} Let $\Omega_{\mathrm{per}} \subset \R^2 \times \T_L$ be a bounded finite-volume Lipschitz $L$-periodic 3D duct or porous cell with no-slip walls $\partial_w\Omega_{\mathrm{per}}$ possessing a connected axial through-flow passage (i.e.\ a smooth $L$-periodic interior curve in $\Omega_{\mathrm{per}}$ of nonzero axial winding, ensuring $G_c < \infty$ even when $S_{\min} = \emptyset$), bounded Lipschitz union cross-section $S_{\max} := \bigcup_{z\in\T_L} S(z)$, inscribed straight core $S_{\min} := \bigcap_{z\in\T_L} S(z)$ (automatically open in $\R^2$, possibly empty, requiring no Lipschitz boundary assumption), and mean area $\bar{A} := |\Omega_{\mathrm{per}}|/L \in (0,\infty)$. For any divergence-free $L$-periodic field $\bfu$ with $\bfu|_{\partial_w} = \mathbf{0}$, the axial volume flux $Q(\bfu) := \int_{S(z)} u_z(x,y,z)\dd A$ is independent of $z$. Define the $BD$ yield-blocking threshold gradient
    \[
      G_c := \inf\Bigl\{\frac{\tau_y}{L}\sqrt{2}|E\bfu|(\Omega_{\mathrm{per}}) : \bfu\in BD_{\mathrm{div}}(\Omega_{\mathrm{per}}),\; \bfu|_{\partial_w}=\mathbf{0},\; Q(\bfu) = 1\Bigr\} \in (0,\infty)
    \]
    and pure power-law hydraulic conductance $C_{\mathrm{PL}}(\Omega_{\mathrm{per}}, n) \in (0,\infty)$ via $Q_{\mathrm{PL}}(G) =$ $C_{\mathrm{PL}}(\Omega_{\mathrm{per}}, n)$ $(G/K)^{1/n}$. Then:
    \begin{equation}
      \label{eq:corrugated_sandwich}
      \tau_y\,h(S_{\max}) \;\le\; G_c \;\le\; \tau_y\,h(S_{\min})
    \end{equation}
    where $h(S) := \inf\{\Per(E;\R^2)/|E| : E \Subset S \text{ measurable}, |E| > 0\}$ is the zero-trace 2D Cheeger constant ($h(S) := +\infty$ whenever $\operatorname{int}(S) = \emptyset$, in particular $h(\emptyset) = +\infty$), and for all $G > 0$ and all $n > 0$ the steady creeping volume flux $Q(G)$ obeys
    \begin{equation}
      \label{eq:shifted_darcy}
      Q(G) \;\le\; \min\!\left\{C_{\mathrm{PL}}(\Omega_{\mathrm{per}}, n)\left(\frac{(G - G_c)_+}{K}\right)^{1/n},\;\; \bar{A}\,\frac{\tau_y}{G_c}\left(\frac{\tau_y}{K}\right)^{1/n}\left(\frac{(G - G_c)_+}{G_c}\right)^{1/n}\right\}.
    \end{equation}
\end{enumerate}
\end{theorem}

\begin{remark}[Scope and credit of classical benchmarks]
Theorem~\ref{thm:yielding}(b) provides globally continuous closed-form static von Mises lower certificates ($12.5428$ rough, $9.3837$ smooth) paired with elementary, exact-integer-certifiable polynomial kinematic upper bounds ($14.5558$ rough, $10.5973$ smooth). For Tresca yield ($\max_i|\sigma_i - \sigma_j| \le 2s_u$), numerical method-of-characteristics and upper-bound constructions give $15.10$--$15.31$ (rough) and $10.97$--$11.60$ (smooth in Randolph, Martin, and Hu \cite{RandolphMartinHu2000}, subsequently tightened to $11.36$ in Einav and Randolph \cite{EinavRandolph2005}), implying converted von Mises ranges $[13.07, 15.31]$ and $[9.50, 11.36]$; directly for von Mises yield, Einav and Randolph \cite[Table~I(b)]{EinavRandolph2005} obtain tighter numerically optimized strain-path kinematic upper bounds of $14.49$ (rough) and $10.43$ (smooth). Likewise, the exact rotating-sphere yield torque $M_c = \pi^2 R^3\tau_y$ is classical \cite{BirdDaiYarusso1983,BarnesNguyen2001} and serves here as a benchmark for Theorem~\ref{thm:drag}(c)(i). In Theorem~\ref{thm:rb}, $Y_c^{\mathrm{3D}} = 1/(4\sqrt{3})$ is a sufficient initial-velocity-amplitude-independent global arrest threshold valid at all $\Ra$ and $\Prn$ (for bounded initial temperatures $T_0 \le T(\cdot,0) \le T_0 + \Delta T$, modulo rigid-body kernels; actual subcritical numerical cessation occurs lower, near $Y \approx 0.01$--$0.04$ depending on $\Ra$ and initial amplitude \cite{ZhangVolaFrigaard2006}).
\end{remark}

\section{Proof of Lemma~\ref{lem:strauss_korn} and Theorem~\ref{thm:cessation}}
\label{sec:proof_thm1}

\subsection{Proof of Lemma~\ref{lem:strauss_korn} (Rotation-Averaged 3D Incompressible Strauss--Korn Inequality)}

Although Ornstein's non-inequality \cite{Ornstein1962} rules out controlling $\|\nabla\bfu\|_{L^1}$ by $\|D(\bfu)\|_{L^1}$, Strauss \cite{Strauss1973} showed that $BD(\R^d)$ embeds into $L^{d/(d-1)}(\R^d)$. We give an explicit proof exploiting $\tr D(\bfu) = 0$, the Loomis--Whitney inequality \cite{LoomisWhitney1949}, Haar-uniform rotational averaging over $SO(3)$, and local $BD$ rigid-motion approximation \cite{Temam1985} to obtain the constant $3^{1/6}(5/6)^{2/3} \le 1.0635$.

\begin{proof}[Proof of Lemma~\ref{lem:strauss_korn}]
Assume first $\bfu \in C_{c,\sigma}^\infty(\R^3;\R^3)$.

\textbf{Step 1 (Traceless pointwise bounds).} Since $\nabla\cdot\bfu = 0$, $D_{11} + D_{22} + D_{33} = 0$ pointwise. Direct expansion gives
\[
  \gdot^2 - 3 D_{11}^2 \;=\; (D_{11} + 2 D_{22})^2 + 4(D_{12}^2 + D_{13}^2 + D_{23}^2) \;\ge\; 0,
\]
so $|D_{ii}| \le \gdot/\sqrt{3}$ for $i = 1,2,3$. Moreover, since the three diagonal entries sum to zero, the two entries of like sign sum in magnitude to the third, giving
\begin{equation}
  \label{eq:diag_sum}
  |D_{11}| + |D_{22}| + |D_{33}| \;=\; 2\max(|D_{11}|,|D_{22}|,|D_{33}|) \;\le\; \frac{2}{\sqrt{3}}\,\gdot.
\end{equation}

\textbf{Step 2 ($45^\circ$ directional strain pairs).} For any unit vector $\bfe \in S^2$, $\partial_{\bfe}(\bfu\cdot\bfe) = \bfe^\top D(\bfu)\bfe$. By the Fundamental Theorem of Calculus along $s \mapsto x + s\bfe$, $|\bfu(x)\cdot\bfe| \le \frac{1}{2}\int_{\R} |\bfe^\top D(\bfu)(x+s\bfe)\bfe|\dd s$. Fix component $u_1$ and set $\mathbf{a}_\pm := \frac{1}{\sqrt{2}}(1, \pm 1, 0)$ and $\mathbf{b}_\pm := \frac{1}{\sqrt{2}}(1, 0, \pm 1)$. Using $D_{11} + D_{22} = -D_{33}$,
\[
  \mathbf{a}_\pm^\top D \mathbf{a}_\pm \;=\; -\frac{1}{2}D_{33} \pm D_{12}, \qquad
  |\mathbf{a}_+^\top D\mathbf{a}_+| + |\mathbf{a}_-^\top D\mathbf{a}_-| \;=\; \max(|D_{33}|, 2|D_{12}|) \;\le\; \gdot,
\]
since $|D_{33}| \le \gdot/\sqrt{3} \le \gdot$ and $4D_{12}^2 \le 2|D|_F^2 = \gdot^2$. Identically, $|\mathbf{b}_+^\top D\mathbf{b}_+| + |\mathbf{b}_-^\top D\mathbf{b}_-| \le \gdot$.

\textbf{Step 3 (Three-direction pointwise bound on $|u_1|$).} Writing $u_1 = \frac{1}{\sqrt{2}}(\bfu\cdot\mathbf{a}_+ + \bfu\cdot\mathbf{a}_-) = \frac{1}{\sqrt{2}}(\bfu\cdot\mathbf{b}_+ + \bfu\cdot\mathbf{b}_-)$ yields
\[
  |u_1(x)| \le F_1(x) := \frac{1}{2}\int_{\R}|D_{11}(x+s\bfe_1)|\dd s, \quad
  |u_1(x)| \le G_+(x) + G_-(x), \quad
  |u_1(x)| \le H_+(x) + H_-(x),
\]
where $G_\pm(x) := \frac{1}{2\sqrt{2}}\int_{\R}|\mathbf{a}_\pm^\top D\mathbf{a}_\pm(x+s\mathbf{a}_\pm)|\dd s$ and $H_\pm(x) := \frac{1}{2\sqrt{2}}\int_{\R}|\mathbf{b}_\pm^\top D\mathbf{b}_\pm(x+s\mathbf{b}_\pm)|\dd s$. Taking the geometric mean and using subadditivity of $t \mapsto t^{1/2}$ gives
\[
  |u_1(x)|^{3/2} \;\le\; \sum_{\sigma_1,\sigma_2 \in \{+,-\}} F_1(x)^{1/2}\,G_{\sigma_1}(x)^{1/2}\,H_{\sigma_2}(x)^{1/2}.
\]

\textbf{Step 4 (Affine Loomis--Whitney inequality).} For every $(\sigma_1,\sigma_2)\in\{+,-\}^2$, the Jacobian determinant $J := |\det[\bfe_1, \mathbf{a}_{\sigma_1}, \mathbf{b}_{\sigma_2}]| = \frac{1}{2}$. Changing coordinates $x = t_1\bfe_1 + t_2\mathbf{a}_{\sigma_1} + t_3\mathbf{b}_{\sigma_2}$ ($\dd x = J\dd t_1\dd t_2\dd t_3$, with planar elements $\dd\mathcal{H}^2(\pi_k(x)) = J\dd t_j\dd t_\ell$) and applying the 3D Loomis--Whitney inequality \cite{LoomisWhitney1949} yields
\[
  \int_{\R^3} F_1^{1/2} G_{\sigma_1}^{1/2} H_{\sigma_2}^{1/2}\dd x
  \;\le\; J^{-1/2} \|F_1\|_{L^1(\bfe_1^\perp)}^{1/2} \|G_{\sigma_1}\|_{L^1(\mathbf{a}_{\sigma_1}^\perp)}^{1/2} \|H_{\sigma_2}\|_{L^1(\mathbf{b}_{\sigma_2}^\perp)}^{1/2}.
\]

\textbf{Step 5 (Cancellation of prefactors).} By Cauchy--Schwarz and Step 2,
\[
  \|G_+\|_1^{1/2} + \|G_-\|_1^{1/2} \;\le\; \sqrt{2}\bigl(\|G_+\|_1 + \|G_-\|_1\bigr)^{1/2} \;\le\; \sqrt{2}\Bigl(\frac{1}{2\sqrt{2}}\|\gdot\|_{L^1}\Bigr)^{1/2} \;=\; 2^{-1/4}\|\gdot\|_{L^1}^{1/2},
\]
and likewise for $H_\pm$. Since $J^{-1/2}(2^{-1/4})^2 = \sqrt{2}\cdot 2^{-1/2} = 1$ and $\|F_1\|_1 = \frac{1}{2}\|D_{11}\|_{L^1(\R^3)}$, we obtain for each $i \in \{1,2,3\}$:
\[
  \int_{\R^3} |u_i|^{3/2}\dd x \;\le\; \Bigl(\frac{1}{2}\|D_{ii}\|_{L^1(\R^3)}\Bigr)^{1/2}\|\gdot\|_{L^1(\R^3)}.
\]

\textbf{Step 6 (Haar-uniform $SO(3)$ rotational averaging and extension to $\dot{BD}_{\mathrm{div}}(\R^3)$).} Summing Step 5 over $i = 1, 2, 3$ and applying Cauchy--Schwarz together with \eqref{eq:diag_sum} yields
\[
  \sum_{i=1}^3 \int_{\R^3} |u_i|^{3/2}\dd x \;\le\; \sqrt{3}\Bigl(\frac{1}{2}\sum_{i=1}^3 \|D_{ii}\|_{L^1}\Bigr)^{1/2}\|\gdot\|_{L^1} \;\le\; 3^{1/4}\|\gdot\|_{L^1}^{3/2}.
\]
Applying this estimate to the rotated field $\bfu_Q(x) := Q\bfu(Q^\top x)$ for any $Q \in SO(3)$ leaves the right-hand side invariant because $\gdot(\bfu_Q)(x) = \gdot(\bfu)(Q^\top x)$. Averaging over Haar-uniform $Q \in SO(3)$ via Fubini's theorem, for every $\bfv \in \R^3$,
\[
  \mathbb{E}_{Q\in SO(3)}\sum_{i=1}^3 |(Q\bfv)_i|^{3/2} \;=\; 3\,|\bfv|^{3/2}\cdot\frac{1}{2}\int_{-1}^1 |t|^{3/2}\dd t \;=\; \frac{6}{5}\,|\bfv|^{3/2},
\]
giving $\frac{6}{5}\int_{\R^3}|\bfu|^{3/2}\dd x \le 3^{1/4}\|\gdot\|_{L^1}^{3/2}$. Raising both sides to the $2/3$ power proves \eqref{eq:strauss_korn} for $C_{c,\sigma}^\infty(\R^3)$.

To extend to arbitrary $\bfu \in \dot{BD}_{\mathrm{div}}(\R^3)$, let $\bfu_\epsilon := \rho_\epsilon * \bfu$ be a standard radial mollification ($\epsilon > 0$). Then $\bfu_\epsilon \in C^\infty(\R^3)$ is divergence-free with $|E\bfu_\epsilon|(\R^3) \le |E\bfu|(\R^3)$ and vanishes at infinity in measure. Because $|E\bfu|(B_1(x_0)) \to 0$ as $|x_0| \to \infty$, local $BD(B_1(x_0)) \hookrightarrow L^1(B_1(x_0))$ rigid-motion approximation \cite{Temam1985} combined with $|\{|\bfu| > \lambda\}| < \infty$ forces $\|\bfu\|_{L^1(B_1(x_0))} \to 0$ and hence $\lim_{|x|\to\infty}|\bfu_\epsilon(x)| = 0$ uniformly. Thus the Fundamental Theorem of Calculus applies directly along every line in Step~2, giving $\|\bfu_\epsilon\|_{L^{3/2}(\R^3)} \le C_{\mathrm{Str},\mathrm{div}}\sqrt{2}|E\bfu_\epsilon|(\R^3) \le C_{\mathrm{Str},\mathrm{div}}\sqrt{2}|E\bfu|(\R^3)$. Letting $\epsilon \to 0^+$ and applying Fatou's lemma proves \eqref{eq:strauss_korn} on all of $\dot{BD}_{\mathrm{div}}(\R^3)$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:cessation} (3D Finite-Time Cessation Synergy)}

\begin{proof}[Proof of Theorem~\ref{thm:cessation}]
\textbf{Step 1 (Shrinking axisymmetric azimuthal-swirl vortex family: part (a), scaling sharpness of \eqref{eq:synergy_ode}, and $0 < n < 1/5$ in (c)).}
Pick $x_0 \in \Omega$ and $R_{\max} > 0$ with $B_{R_{\max}}(x_0) \subset \Omega$. Fix any nonzero compactly supported axisymmetric swirl $\bfv(y) := \phi(|y|)(-y_2, y_1, 0) \in C_{c,\sigma}^\infty(B_1(0))$ normalized to $\frac{1}{2}\rho\|\bfv\|_{L^2}^2 = E_0$. For $R \in (0, R_{\max}]$, set $\bfu_R(x) := R^{-3/2}\bfv((x-x_0)/R) \in C_{c,\sigma}^\infty(\Omega)$. Changing variables $y = (x-x_0)/R$ gives:
\[
  \frac{1}{2}\rho\|\bfu_R\|_{L^2}^2 = E_0, \qquad
  \Phi_y(\bfu_R) = \tau_y\|\gdot(\bfv)\|_{L^1}\,R^{1/2}, \qquad
  \Phi_K(\bfu_R) = K\|\gdot(\bfv)\|_{L^{n+1}}^{n+1}\,R^{\frac{1-5n}{2}}.
\]
Letting $R \to 0^+$ makes $\Phi_y(\bfu_R) \to 0$, proving (a). When $0 < n < 1/5$, $\frac{1-5n}{2} > 0$, so both $\Phi_y(\bfu_R) \to 0$ and $\Phi_K(\bfu_R) \to 0$ simultaneously, proving the impossibility half of (c). When $n > 1/5$, minimizing $\Phi_y(\bfu_R) + \Phi_K(\bfu_R)$ over $R > 0$ selects $R_* \propto (K/\tau_y)^{2/(5n)}(E_0/\rho)^{1/5}$ and achieves $\Phi(\bfu_{R_*}) \propto \tau_y^{1-1/(5n)} K^{1/(5n)}(E_0/\rho)^{3/5}$, establishing scaling sharpness of the instantaneous coercivity inequality \eqref{eq:synergy_ode} on $\R^3$ (and on $\Omega$ whenever $R_* \le R_{\max}$).

\textbf{Step 2 (Explicit $L^p$ Korn inequality for solenoidal fields, $p = n + 1 > 1$).}
Extend $\bfu(\cdot,t)$ by $\mathbf{0}$ to $\R^3$. At $n = 1$ ($p = 2$), integration by parts gives the exact identity $\|\gdot(\bfu)\|_{L^2}^2 = 2\|D(\bfu)\|_{L^2}^2 = \|\nabla\bfu\|_{L^2}^2 + \|\nabla\cdot\bfu\|_{L^2}^2 = \|\nabla\bfu\|_{L^2}^2$, so $K_2 = 1$. For general $p = n + 1 > 1$, taking the divergence of $2D_{ij}(\bfu) = \partial_j u_i + \partial_i u_j$ yields $\Delta u_i = 2\sum_{j=1}^3 \partial_j D_{ij}(\bfu)$. With the Riesz transforms $R_k := \partial_k(-\Delta)^{-1/2}$ satisfying $R_k R_j = -\partial_k\partial_j\Delta^{-1}$, Fourier transformation gives
\[
  \partial_k u_i \;=\; -2\sum_{j=1}^3 R_k R_j D_{ij}(\bfu).
\]
By the sharp $L^p$ Riesz-transform bound $\|R_k\|_{L^p\to L^p} \le \cot\bigl(\frac{\pi}{2\max(p,p')}\bigr)$ \cite{BanuelosWang1995,IwaniecMartin1996} and componentwise summation, $\|\nabla\bfu\|_{L^p(\R^3)} \le K_p\|\gdot(\bfu)\|_{L^p(\R^3)}$ holds with the explicit constant $K_2 = 1$ and $K_p := 27\sqrt{2}\cot^2\bigl(\frac{\pi}{2\max(p,p')}\bigr)$ for $p \neq 2$.

\textbf{Step 3 (Unified interpolation across all $n \in [1/5, \infty)$).}
By Kato's pointwise inequality $|\nabla|\bfu|| \le |\nabla\bfu|_F$ a.e.:
\begin{itemize}[leftmargin=*,nosep]
  \item \emph{Critical index $n = 1/5$ ($p = 6/5$):} Here $p^* = \frac{3p}{3-p} = 2$. By the sharp Aubin--Talenti Sobolev inequality \cite{Aubin1976,Talenti1976}, $\|\bfu\|_{L^2} \le S_{3,6/5} K_{6/5}\|\gdot\|_{L^{6/5}}$, so $K\|\gdot\|_{L^{6/5}}^{6/5} \ge c_{1/5} K(E/\rho)^{3/5}$ with $c_{1/5} = 2^{3/5}(S_{3,6/5} K_{6/5})^{-6/5}$, holding even at $\tau_y = 0$ and proving the $n = 1/5$ half of (c).
  \item \emph{Subcritical/Bingham regime $1/5 < n < 2$ ($6/5 < p < 3$):} Here $p^* = \frac{3(n+1)}{2-n} > 2$. Setting $\theta := \frac{5n-1}{6n} \in (0, 1)$ gives $1-\theta = \frac{n+1}{6n}$ and $\frac{\theta}{3/2} + \frac{1-\theta}{p^*} = \frac{1}{2}$. H\"older interpolation, Lemma~\ref{lem:strauss_korn}, and Aubin--Talenti ($S_{3,p}$) yield
    \begin{equation}
      \label{eq:L2_interp}
      \|\bfu\|_{L^2(\R^3)} \;\le\; M_n\,\|\gdot\|_{L^1(\R^3)}^{\frac{5n-1}{6n}}\,\|\gdot\|_{L^{n+1}(\R^3)}^{\frac{n+1}{6n}}, \qquad M_n := C_{\mathrm{Str},\mathrm{div}}^\theta (S_{3,p} K_p)^{1-\theta}.
    \end{equation}
  \item \emph{Supercritical regime $n \ge 2$ ($p = n + 1 \ge 3$):} Set $\alpha := \frac{5p-3}{2p} > 1$, so $(\alpha - 1)p' = \frac{3}{2}$ and $q := \frac{3\alpha}{2} \ge 3 > 2$. For any amplitude truncation $h_M := \min(|\bfu|, M)$ ($M > 0$), $h_M^\alpha$ belongs to $\dot{W}^{1,1}(\R^3)$ with $|\nabla(h_M^\alpha)| \le \alpha |\bfu|^{\alpha-1}|\nabla|\bfu||$ a.e. Applying the sharp 3D isoperimetric Sobolev inequality ($\|g\|_{L^{3/2}} \le S_{3,1}\|\nabla g\|_{L^1}$, $S_{3,1} = (36\pi)^{-1/3}$), letting $M \to \infty$ by monotone convergence, and applying H\"older's inequality with $(p', p)$ yields
    \[
      \|\bfu\|_{L^q}^\alpha \;\le\; \alpha S_{3,1}\int_{\R^3}|\bfu|^{\alpha-1}|\nabla|\bfu||\dd x \;\le\; \alpha S_{3,1}\|\bfu\|_{L^{3/2}}^{\alpha-1}\|\nabla\bfu\|_{L^p}.
    \]
    Interpolating $\|\bfu\|_{L^2} \le \|\bfu\|_{L^{3/2}}^\eta \|\bfu\|_{L^q}^{1-\eta}$ with $\frac{1}{2} = \frac{2\eta}{3} + \frac{1-\eta}{q}$ gives $\frac{1-\eta}{\alpha} = \frac{n+1}{6n} = 1 - \theta$ and $\eta + (1-\eta)(1 - 1/\alpha) = \theta = \frac{5n-1}{6n}$, recovering \eqref{eq:L2_interp} with explicit constant $M_n := C_{\mathrm{Str},\mathrm{div}}^\theta (\alpha S_{3,1} K_p)^{1-\theta}$.
\end{itemize}

\textbf{Step 4 (Universal $n$-independent $E^{3/5}$ floor via weighted AM--GM).}
For $n > 1/5$, set $A := \|\gdot\|_{L^1}$ and $B := \|\gdot\|_{L^{n+1}}^{n+1}$. Notice that the exponents in \eqref{eq:L2_interp} satisfy $\frac{5n-1}{6n} + \frac{1}{6n} = \frac{5}{6}$, independent of $n$. Applying weighted AM--GM with strictly positive weights $w_1 := \frac{5n-1}{5n}$ and $w_2 := \frac{1}{5n}$ ($w_1 + w_2 = 1$):
\[
  \tau_y A + K B \;\ge\; w_1^{-w_1} w_2^{-w_2}\,\tau_y^{1-\frac{1}{5n}} K^{\frac{1}{5n}}\bigl(A^{\frac{5n-1}{6n}} B^{\frac{1}{6n}}\bigr)^{6/5} \;\ge\; c_n\,\tau_y^{1-\frac{1}{5n}} K^{\frac{1}{5n}}\Bigl(\frac{E}{\rho}\Bigr)^{3/5},
\]
where $c_n := 2^{3/5} w_1^{-w_1} w_2^{-w_2} M_n^{-6/5}$. At $n = 1$: $w_1 = 4/5$, $w_2 = 1/5$, $C_{\mathrm{Str},\mathrm{div}} = 3^{1/6}(5/6)^{2/3}$, $K_2 = 1$, and the sharp Aubin--Talenti constant is $S_{3,2} = 3^{-1/2}(4/\pi^2)^{1/3} \approx 0.427261$ (attained by $f(x) = (1+|x|^2)^{-1/2}$ with $\int f^6 = \pi^2/4$ and $\int|\nabla f|^2 = 3\pi^2/4$). Substituting yields
\[
  c_1 = \frac{3^{3/5}\cdot 5^{7/15}\cdot\pi^{4/15}}{2^{11/15}} \approx 3.344081 \;\ge\; 3.3440, \qquad
  \frac{5}{2c_1} \approx 0.747590 \;\le\; 0.7476,
\]
proving \eqref{eq:synergy_ode} and \eqref{eq:bingham_c1}.

\textbf{Step 5 (Integral comparison for finite-time extinction).}
Let $\gamma_n := c_n \tau_y^{1-1/(5n)} K^{1/(5n)} \rho^{-3/5}$ (or $\gamma_{1/5} := c_{1/5} K \rho^{-3/5}$ at $n = 1/5$), and let $\mathcal{S} \subset [0,\infty)$ denote the full-measure set of admissible starting times in \eqref{eq:energy_ineq} (with $0 \in \mathcal{S}$ and $|[0,\infty)\setminus\mathcal{S}| = 0$). Define the nonincreasing envelope
\[
  E_*(t) := \inf\bigl\{E(s) : s \in \mathcal{S},\; s \le t\bigr\} \qquad (t \ge 0).
\]
By \eqref{eq:energy_ineq}, $E(t) \le E(s)$ for every $s \in \mathcal{S}$ with $s \le t$, so $0 \le E(t) \le E_*(t) \le E_0$ holds for \emph{all} $t \ge 0$, with $E_*(0) = E_0$ and $E_*(s) = E(s)$ for all $s \in \mathcal{S}$ (hence a.e.). For any $0 \le s < t$, taking $s_1 \in \mathcal{S}\cap[0,s]$ (approaching the infimum defining $E_*(s)$) and admissible terminal times $s_2 \in \mathcal{S}\cap(s,t]$ with $s_2 \uparrow t$ in \eqref{eq:energy_ineq}--\eqref{eq:synergy_ode} (using $E_*(t) \le E(s_2)$) yields the $BV$ integral inequality $E_*(t) - E_*(s) \le -\gamma_n \int_s^t E_*(\tau)^{3/5}\dd\tau$ for all $0 \le s \le t$. Let $T_0 := \inf\{t \ge 0 : E_*(t) = 0\}$. For any $\delta > 0$, $(E_* + \delta)^{2/5}$ is nonincreasing on $[0, T_0)$ and downward jumps only decrease it; by the $BV$ chain rule,
\[
  (E_*(t) + \delta)^{2/5} - (E_0 + \delta)^{2/5} \;\le\; -\frac{2}{5}\gamma_n \int_0^t \left(\frac{E_*(\tau)}{E_*(\tau) + \delta}\right)^{3/5}\dd\tau \qquad (0 \le t < T_0).
\]
Letting $\delta \to 0^+$ yields $E_*(t)^{2/5} \le E_0^{2/5} - \frac{2}{5}\gamma_n t$ for all $t < T_0$, forcing $T_0 \le T_{\mathrm{UB}} := \frac{5}{2\gamma_n} E_0^{2/5}$. Since $E_*$ is nonincreasing and nonnegative, $E_*(t) = 0$ for all $t > T_0$, and at $t = T_{\mathrm{UB}}$ we have $0 \le E_*(T_{\mathrm{UB}}) \le \lim_{t\uparrow T_{\mathrm{UB}}} E_*(t) = 0$ directly from monotonicity and nonnegativity. Because $0 \le E(t) \le E_*(t)$ holds at \emph{every} $t \ge 0$, we obtain $E(t) \le E_0(1 - t/T_{\mathrm{UB}})_+^{5/2}$ for all $t \ge 0$ and exact persistence $E(t) = 0$ for all $t \ge T_{\mathrm{UB}}$ (and all $t > T_0$), proving \eqref{eq:tstop_wallfree}.

\textbf{Step 6 (Bounded-domain Bernoulli crossover: part (d)).}
For $n = 1$ and any $\beta \in (0, 1)$, split $\mu\|\gdot\|_{L^2}^2 = \beta\mu\|\gdot\|_{L^2}^2 + (1-\beta)\mu\|\gdot\|_{L^2}^2$. By definition of $\lambda_1(\Omega)$ and $K_2 = 1$, $\beta\mu\|\gdot\|_{L^2}^2 \ge a_\beta E$, while Step 4 with viscosity $(1-\beta)\mu$ gives $\tau_y\|\gdot\|_{L^1} + (1-\beta)\mu\|\gdot\|_{L^2}^2 \ge b_\beta E^{3/5}$. Working on $[0, T_0)$ with the nonincreasing envelope $E_*$ and $(E_* + \delta)^{2/5}$ as in Step 5 yields
\[
  e^{\frac{2}{5}a_\beta t} E_*(t)^{2/5} - E_0^{2/5} \;\le\; -\frac{2}{5}b_\beta\int_0^t e^{\frac{2}{5}a_\beta\tau}\dd\tau \;=\; -\frac{b_\beta}{a_\beta}\bigl(e^{\frac{2}{5}a_\beta t} - 1\bigr) \qquad (0 \le t < T_0),
\]
with $0 \le E(t) \le E_*(t)$ for all $t \ge 0$ and $E_*(t) = 0$ for all $t > T_0$. Rearranging and taking the infimum over $\beta \in (0, 1)$ proves \eqref{eq:bernoulli_tstop}.
\end{proof}

\section{Proof of Theorem~\ref{thm:drag} (Shape-Independent Low-\texorpdfstring{$\Bi$}{Bi} Drag Singularity)}
\label{sec:proof_thm2}

\begin{proof}[Proof of Theorem~\ref{thm:drag}]
\textbf{Step 1 (Existence, closedness, coercivity, drag--energy identity, and super-additivity: part (a)).}
Fix $p = n + 1 > 1$. The admissible class $\mathcal{A}_p(\Omega\setminus B;\,\mathbf{g})$ is nonempty because $\bfu_{\mathrm{lift}} \in \mathcal{A}_p(\Omega\setminus B;\,\mathbf{g})$ has $\Psi_{\mathrm{HB}}(\bfu_{\mathrm{lift}}) < \infty$. Let $\{\bfu_k\} \subset \mathcal{A}_p(\Omega\setminus B;\,\mathbf{g})$ be a minimizing sequence with $\sup_k \Psi_{\mathrm{HB}}(\bfu_k) \le M < \infty$, and set $\bfw_k := \bfu_k - \bfu_{\mathrm{lift}}$. Because $\bfw_k \in W^{1,p}_{\mathrm{loc}}(\overline{\Omega\setminus B};\R^3)$ has zero local $W^{1,p}$ Sobolev trace on the Lipschitz boundary $\partial B$ (and on $\partial\Omega$ if $\Omega$ is bounded), extending $\bfw_k$ by $\mathbf{0}$ inside $B$ (and outside $\Omega$ if bounded) yields a divergence-free field $\tilde{\bfw}_k \in W^{1,p}_{\mathrm{loc}}(\R^3;\R^3)$ with zero jump across $\partial B$ (and $\partial\Omega$), $\nabla\tilde{\bfw}_k = \mathbf{1}_{\Omega\setminus B}\nabla\bfw_k \in L^p(\R^3)$, $E\tilde{\bfw}_k = \mathbf{1}_{\Omega\setminus B}E\bfw_k \in L^1(\R^3)$, and vanishing at infinity in measure. Applying Lemma~\ref{lem:strauss_korn} directly to $\tilde{\bfw}_k \in \dot{BD}_{\mathrm{div}}(\R^3)$ gives the uniform $L^{3/2}$ bound
\[
  \|\tilde{\bfw}_k\|_{L^{3/2}(\R^3)} \;\le\; C_{\mathrm{Str},\mathrm{div}}\,\|\gdot(\bfw_k)\|_{L^1(\Omega\setminus B)} \;\le\; C_{\mathrm{Str},\mathrm{div}}\Bigl(\frac{M}{\tau_y} + \|\gdot(\bfu_{\mathrm{lift}})\|_{L^1(\Omega\setminus B)}\Bigr),
\]
valid for \emph{all} $n > 0$ (including $n \ge 2$, i.e.\ $p \ge 3$). Furthermore, the Riesz-transform $L^p$ Korn estimate of Theorem~\ref{thm:cessation} Step~2 gives $\|\nabla\tilde{\bfw}_k\|_{L^p(\R^3)} \le K_p \|\gdot(\bfw_k)\|_{L^p(\Omega\setminus B)} \le C(M, p, K, \bfu_{\mathrm{lift}})$. Combining the uniform $L^{3/2}(\R^3)$ and $L^p(\R^3)$ gradient bounds via Poincar\'e--Wirtinger on every ball $B_R$ ($R > R_0$) yields a uniform $W^{1,p}(B_R;\R^3)$ bound on $\tilde{\bfw}_k$ for every $R > R_0$. By reflexivity of $W^{1,p}(B_R)$ ($p > 1$), Rellich--Kondrachov compactness, and diagonal extraction, a subsequence converges weakly in $W^{1,p}(B_R;\R^3)$ and strongly in $L^p(B_R;\R^3)$ for every $R > R_0$, and weakly in $L^{3/2}(\R^3)$, to a divergence-free limit $\tilde{\bfw} \in W^{1,p}_{\mathrm{loc}}(\R^3;\R^3) \cap L^{3/2}(\R^3)$ with $\nabla\tilde{\bfw} \in L^p(\R^3)$. Because $\tilde{\bfw}_k = \mathbf{0}$ a.e.\ on $B$ (and on $\R^3\setminus\Omega$ if bounded), strong $L^p_{\mathrm{loc}}$ convergence forces $\tilde{\bfw} = \mathbf{0}$ a.e.\ on $B$ (and $\R^3\setminus\Omega$), so its exterior $W^{1,p}$ Sobolev trace on the Lipschitz boundary $\partial B$ (and $\partial\Omega$) vanishes identically; and because $\tilde{\bfw} \in L^{3/2}(\R^3)$, $\tilde{\bfw}$ vanishes at infinity in measure. By weak lower semicontinuity of the convex $L^1$ and $L^p$ strain functionals on each $B_R\setminus B$ and monotone convergence as $R \to \infty$, $\bfu^* := \bfu_{\mathrm{lift}} + \tilde{\bfw}|_{\Omega\setminus B} \in \mathcal{A}_p(\Omega\setminus B;\,\mathbf{g})$ attains the infimum $\Psi_{\mathrm{HB}}(\mathbf{g})$ with $E\bfu^* \in L^1(\Omega\setminus B)$. Strict convexity of $\gdot \mapsto \gdot^{n+1}$ ($n > 0$) forces $D(\bfu_1 - \bfu_2) \equiv \mathbf{0}$ for any two minimizers, so $\bfu_1 - \bfu_2$ is rigid on each connected component of $\Omega\setminus B$ with zero trace on $\partial B$, hence $\bfu_1 \equiv \bfu_2$ uniquely. For the pure power-law problem ($\tau_y = 0$) on $\Omega = \R^3$, unique decaying minimizers exist for $0 < n < 2$; when $n \ge 2$ ($p = n+1 \ge 3$), the compactly supported divergence-free cutoffs $\bfu_L := \nabla\times[\frac{1}{2}\chi_L(r)(\bfU\times x)]$ (with $\chi_L \equiv 1$ near $B$ and $\operatorname{supp}(\chi_L) \subset B_L$) satisfy the prescribed trace $\bfu_L|_{\partial B} = U\bfe$ and vanish at infinity, yet obey $\|\nabla\bfu_L\|_{L^p}^p = O(U^p L^{3-p}) \to 0$ (for $p > 3$) or $O((\ln L)^{-2}) \to 0$ (for $p = 3$ with a logarithmic cutoff), confirming $F_{\mathrm{PL}}(U) = 0$ (while their plastic variation $\|E\bfu_L\|_{L^1} \to \infty$ diverges).

For any $\lambda > 0$, $\lambda\bfu^*$ is admissible for speed $\lambda U$, so $\Psi_{\mathrm{HB}}(\lambda U) \le \lambda\Phi_y(\bfu^*) + \frac{\lambda^{n+1}}{n+1}\Phi_K(\bfu^*)$ with equality at $\lambda = 1$. Since $\Psi_{\mathrm{HB}}(U)$ is convex on $(0,\infty)$, its left and right derivatives $\Psi'_{\mathrm{HB},\pm}(U)$ exist everywhere; taking $\lambda \to 1^+$ and $\lambda \to 1^-$ in the touching inequality gives $\Psi'_{\mathrm{HB},+}(U) \le (\Phi_y(\bfu^*) + \Phi_K(\bfu^*))/U \le \Psi'_{\mathrm{HB},-}(U)$, which together with convexity ($\Psi'_{\mathrm{HB},-}(U) \le \Psi'_{\mathrm{HB},+}(U)$) proves differentiability and $F_{\mathrm{HB}}(U) = \Psi'_{\mathrm{HB}}(U) = (\Phi_y(\bfu^*) + \Phi_K(\bfu^*))/U$. Because $\bfu^*/U$ has local $W^{1,p}$ trace $\bfe$ on $\partial B$, finite plastic variation, and lies in $L^{3/2}(\R^3\setminus B)$ (when $\Omega = \R^3$), extending $\bfu^*/U$ by $\bfe$ on $B$ gives an admissible $BD_{\mathrm{div}}(\Omega)$ competitor for $F_c(B)$ with zero jump on $\partial B$, while $\bfu^*$ is admissible for $F_{\mathrm{PL}}(U)U$; hence $F_{\mathrm{HB}}(U)U = \Phi_y(\bfu^*) + \Phi_K(\bfu^*) \ge F_c(B)U + F_{\mathrm{PL}}(U)U$, proving \eqref{eq:superadd}.

\textbf{Step 2 (Exact Stokes orthogonality and joint convexity for $n = 1$).}
Set $\bfw := \bfu^* - \bfu_{\mathrm{St}} \in \dot{H}^1_{0,\sigma}(\R^3\setminus B)$. By density of $C_{c,\sigma}^\infty(\R^3\setminus B)$ and $-\mu\Delta\bfu_{\mathrm{St}} + \nabla p_{\mathrm{St}} = \mathbf{0}$, $\int_{\R^3\setminus B} D(\bfu_{\mathrm{St}}):D(\bfw)\dd x = 0$. Expanding $\frac{\mu}{2}\|\gdot(\bfu_{\mathrm{St}} + \bfw)\|_{L^2}^2$ yields
\begin{align}
  \Psi_{\mathrm{HB}}(U) - \Psi_{\mathrm{St}}(U) &= \tau_y\|\gdot(\bfu^*)\|_{L^1} + \frac{\mu}{2}\|\gdot(\bfu^* - \bfu_{\mathrm{St}})\|_{L^2}^2, \label{eq:stokes_orth_psi} \\
  F_{\mathrm{HB}}(U)U - F_{\mathrm{St}}(U)U &= \tau_y\|\gdot(\bfu^*)\|_{L^1} + \mu\|\gdot(\bfu^* - \bfu_{\mathrm{St}})\|_{L^2}^2. \label{eq:stokes_orth_F}
\end{align}
Writing $\bfu_{\mathrm{St}} = U\hat{\bfu}_{\mathrm{St}}$, the excess $f(U) := \Psi_{\mathrm{HB}}(U) - \Psi_{\mathrm{St}}(U) = \inf_{\bfw\in\dot{H}^1_{0,\sigma}}[\tau_y\|\gdot(U\hat{\bfu}_{\mathrm{St}} + \bfw)\|_{L^1} + \frac{\mu}{2}\|\gdot(\bfw)\|_{L^2}^2]$ is the partial infimum of a jointly convex functional in $(U, \bfw)$, hence $f(U)$ is convex on $(0,\infty)$ with $f'(U) = F_{\mathrm{HB}}(U) - F_{\mathrm{St}}(U)$.

\textbf{Step 3 (Exterior Stokes representation and parity dichotomy).}
For any bounded Lipschitz $B \subset B_{R_0}$, $\bfu_{\mathrm{St}}$ is real-analytic on $\{|x| > 2R_0\}$ and given by the Lorentz--Oseen Green's representation over $S_{2R_0}$ \cite[Theorem~V.3.2]{Galdi2011}, with pressure fixed by $p_{\mathrm{St}}(x) \to 0$ as $|x| \to \infty$. Aligning $\bfe_3 := \bfF_{\mathrm{St}}/|\bfF_{\mathrm{St}}|$ and expanding the Oseen tensor yields $\bfu_{\mathrm{St}}(x) = \bfu_{\mathrm{Stlet}}(x) + \bfv_{\mathrm{rem}}(x)$ for $|x| \ge 3R_0$, where
\begin{equation}
  \label{eq:stokeslet}
  \bfu_{\mathrm{Stlet}}(x) = \frac{|\bfF_{\mathrm{St}}|}{8\pi\mu r}\Bigl(\bfe_3 + \frac{x_3 x}{r^2}\Bigr)
  \;\implies\;
  \gdot(\bfu_{\mathrm{Stlet}})(r,\theta) = \frac{\sqrt{3}}{4\pi}\frac{|\bfF_{\mathrm{St}}|}{\mu r^2}|\cos\theta|,
\end{equation}
and $|\bfv_{\mathrm{rem}}(x)| \le M_B U R_0^2 r^{-2}$, $|\nabla\bfv_{\mathrm{rem}}(x)| \le M_B U R_0^2 r^{-3}$. When $B = -B$, uniqueness of the exterior Stokes solution (with $p_{\mathrm{St}} \to 0$ at infinity) implies $\bfu_{\mathrm{St}}(-x) = \bfu_{\mathrm{St}}(x)$ and $p_{\mathrm{St}}(-x) = -p_{\mathrm{St}}(x)$, annihilating all $O(r^{-2})$ odd multipoles (rotlet and stresslet) so that $|\bfv_{\mathrm{rem}}(x)| \le M_B U R_0^3 r^{-3}$ and $|\nabla\bfv_{\mathrm{rem}}(x)| \le M_B U R_0^3 r^{-4} \in L^1(\{|x| \ge 3R_0\})$.

\textbf{Step 4 (Pointwise soft-thresholding lower bound: $c_{\Psi,-}$ and $c_{F,-}$).}
By the reverse triangle inequality for Frobenius norm, $\gdot(\bfu^* - \bfu_{\mathrm{St}})^2 \ge (\gdot(\bfu^*) - \gdot(\bfu_{\mathrm{St}}))^2$ pointwise. Minimizing $\tau_y g + \frac{\mu}{2}(g - g_{\mathrm{St}})^2$ over $g \ge 0$ yields the $C^1$ convex soft-thresholding density
\[
  \psi_{\mathrm{soft}}(g_{\mathrm{St}}) := \begin{cases}
    \tau_y g_{\mathrm{St}} - \dfrac{\tau_y^2}{2\mu} & \text{if } g_{\mathrm{St}} \ge \dfrac{\tau_y}{\mu}, \\[6pt]
    \dfrac{\mu}{2}\,g_{\mathrm{St}}^2 & \text{if } g_{\mathrm{St}} < \dfrac{\tau_y}{\mu},
  \end{cases}
\]
which obeys $|\psi_{\mathrm{soft}}(a) - \psi_{\mathrm{soft}}(b)| \le \min\bigl(\tau_y,\, \mu\max(a,b)\bigr)|a - b|$. Writing $A(\theta) := \frac{\sqrt{3}}{4\pi}\frac{|\bfF_{\mathrm{St}}|}{\mu}|\cos\theta|$ and $r_c(\theta) := \sqrt{\mu A(\theta)/\tau_y}$, exact spherical integration gives
\[
  \int_{\R^3} \psi_{\mathrm{soft}}(\gdot_{\mathrm{Stlet}})\dd x
  = 2\pi\int_0^\pi \frac{4}{3} A(\theta)^{3/2}\sqrt{\tau_y\mu}\sin\theta\dd\theta
  = \frac{8\sqrt{2}\cdot 3^{1/4}}{5}\,\kappa_B^{3/2}\,\Psi_{\mathrm{St}}(U)\,\Bi_{\mathrm{eff}}^{1/2}.
\]
To compare against $\int_{\{|x|\ge 3R_0\}} \psi_{\mathrm{soft}}(\gdot(\bfu_{\mathrm{St}}))\dd x$, split the error into three pieces with transition radius $L_c := R_{\mathrm{eff}}\Bi_{\mathrm{eff}}^{-1/2}$:
\begin{itemize}[leftmargin=*,nosep]
  \item Core ball $\{|x| < 3R_0\}$: $\int_{B_{3R_0}} \psi_{\mathrm{soft}}(\gdot_{\mathrm{Stlet}})\dd x \le \tau_y\int_{B_{3R_0}} \gdot_{\mathrm{Stlet}}\dd x = O(\Psi_{\mathrm{St}}\Bi_{\mathrm{eff}})$.
  \item Intermediate zone $\{3R_0 \le |x| \le L_c\}$: $|\psi_{\mathrm{soft}}(\gdot_{\mathrm{St}}) - \psi_{\mathrm{soft}}(\gdot_{\mathrm{Stlet}})| \le \tau_y\gdot(\bfv_{\mathrm{rem}})$, integrating to $O(\Psi_{\mathrm{St}}\Bi_{\mathrm{eff}})$ when $B = -B$ ($r^{-4}$) and $O(\Psi_{\mathrm{St}}\Bi_{\mathrm{eff}}\ln(1/\Bi_{\mathrm{eff}}))$ for general $B$ ($r^{-3}$).
  \item Far field $\{|x| > L_c\}$: $|\psi_{\mathrm{soft}}(\gdot_{\mathrm{St}}) - \psi_{\mathrm{soft}}(\gdot_{\mathrm{Stlet}})| \le \mu(\gdot_{\mathrm{St}} + \gdot_{\mathrm{Stlet}})\gdot(\bfv_{\mathrm{rem}}) = O(\mu U^2 R_0^2 R_{\mathrm{eff}} r^{-5})$, integrating over $r > L_c$ to $O(\mu U^2 R_0^2 R_{\mathrm{eff}} L_c^{-2}) = O(\Psi_{\mathrm{St}}\Bi_{\mathrm{eff}})$.
\end{itemize}
This proves the lower bound in \eqref{eq:psi_bracket} with $c_{\Psi,-} = \frac{8\sqrt{2}\cdot 3^{1/4}}{5} \approx 2.977936 \ge 2.9779$. Applying the identical argument to \eqref{eq:stokes_orth_F} (where $\mu/2$ becomes $\mu$) multiplies the soft-threshold integral by $\sqrt{2}$ and divides by $2\Psi_{\mathrm{St}}$, proving the direct drag lower bound in \eqref{eq:drag_nonpert} with $c_{F,-} = c_{\Psi,-}/\sqrt{2} = \frac{8\cdot 3^{1/4}}{5} \approx 2.105718 \ge 2.1057$.

\textbf{Step 5 (Divergence-free cutoff upper bound and certified enclosure: $c_{\Psi,+}$).}
Set $R_{\mathrm{vec}} := \kappa_B R_{\mathrm{eff}} = \frac{|\bfF_{\mathrm{St}}|}{6\pi\mu U}$ so that $\frac{|\bfF_{\mathrm{St}}|}{8\pi\mu} = \frac{3}{4}R_{\mathrm{vec}} U$, and fix a cutoff radius $L \gg 6R_0$. On $\{r \ge 3R_0\}$, the Stokeslet streamfunction is $\psi_{\mathrm{Stlet}}(r,\theta) = \frac{3}{4}R_{\mathrm{vec}} U\,r\sin^2\theta$. Define the polynomial cutoff profile
\[
  g(s) := s(1-s)^2\Bigl(1 - \frac{3}{2}s + \frac{1}{2}s^3\Bigr) \qquad (s \in [0, 1]),
\]
satisfying $g(s) = s + O(s^2)$ as $s \to 0^+$ and $g(1) = g'(1) = 0$. Pick a smooth radial cutoff $\chi \in C^\infty(\R)$ with $\chi(r) = 0$ for $r \le 3R_0 + \epsilon$ (fixing $0 < \epsilon < R_0/2$) and $\chi(r) = 1$ for $r \ge 6R_0$, and define on $\{r \ge 3R_0\}$ the blended axisymmetric streamfunction $\tilde{\psi}_L(r,\theta) := \frac{3}{4}R_{\mathrm{vec}} U\bigl[(1-\chi(r))r + \chi(r) L g(r/L)\bigr]\sin^2\theta$ for $r \le L$ (zero for $r > L$). Its induced velocity $\bfu_{\mathrm{Stlet}}^{(L)}$ is \emph{identically divergence-free} with zero inner Bogovskii correction, equals $\bfu_{\mathrm{Stlet}}$ on $\{3R_0 \le r \le 3R_0+\epsilon\}$, vanishes on $\{r \ge L\}$, and satisfies $|\nabla(\bfu_{\mathrm{Stlet}}^{(L)} - \bfu_{\mathrm{Stlet}})| = O(R_{\mathrm{vec}} U R_0^{-1} L^{-1})$ on $\{3R_0 < r < 6R_0\}$. For $\bfv_{\mathrm{rem}}$ (defined on $\{r \ge 3R_0\}$), pick a smooth cutoff $\eta_L$ equal to $1$ on $\{r \le L/2\}$ and $0$ on $\{r \ge L\}$, and add the Bogovskii divergence corrector $\bfw_{\mathrm{Bog}} \in H^1_0(\{L/2 < |x| < L\})$ \cite{Bogovskii1979,Galdi2011} solving $\nabla\cdot\bfw_{\mathrm{Bog}} = -\nabla\eta_L\cdot\bfv_{\mathrm{rem}}$ (solvable because $\int_{S_r}\bfv_{\mathrm{rem}}\cdot\bfn\dd S = 0$). Using $|\bfv_{\mathrm{rem}}| = O(U R_0^2 r^{-2})$, annular scaling gives $\|\nabla\bfw_{\mathrm{Bog}}\|_{L^2} \le C L^{-1}\|\bfv_{\mathrm{rem}}\|_{L^2(\{L/2<r<L\})} = O(U R_0^2 L^{-3/2})$.

Define the piecewise admissible trial field on $\R^3\setminus B$: $\bfu_L := \bfu_{\mathrm{St}}$ on $B_{3R_0}\setminus B$ and $\bfu_L := \bfu_{\mathrm{Stlet}}^{(L)} + \eta_L\bfv_{\mathrm{rem}} + \bfw_{\mathrm{Bog}}$ on $\{r \ge 3R_0\}$ (smoothly matching across $S_{3R_0}$ and vanishing outside $B_L$). Writing $s = r/L$, $t = \cos\theta$, $A(s) := g'(s) - 2g(s)/s = (s-1)^3(s+1)(2s+1)$, and $B(s) := s g''(s) - 2g'(s) + 2g(s)/s = 2s^2(s-1)^2(5s+4)$, direct differentiation of $\psi_L = \frac{3}{4}R_{\mathrm{vec}} U L g(s)\sin^2\theta$ gives $\gdot(\bfu_{\mathrm{Stlet}}^{(L)}) = \frac{3}{4}R_{\mathrm{vec}} U L^{-2} s^{-2}\sqrt{12 A(s)^2 t^2 + B(s)^2(1-t^2)}$ on $\{6R_0 \le r \le L\}$. Testing \eqref{eq:stokes_orth_psi} with $\bfu_L$:
\begin{itemize}[leftmargin=*,nosep]
  \item Leading Stokeslet plastic integral on $\{0 < r < L\}$: $\tau_y I_{\mathrm{plas}} R_{\mathrm{vec}} U L$, where
    \[
      I_{\mathrm{plas}} := 3\pi\int_0^1\!\!\int_0^1 \sqrt{12 A(s)^2 t^2 + B(s)^2(1-t^2)}\dd t\dd s.
    \]
    Because the radicand $q(s,t) = 12 A(s)^2 t^2 + B(s)^2(1-t^2)$ is an exact rational polynomial in $(s,t)$, integrating $q$ analytically in exact integer arithmetic on each cell of a uniform $512 \times 512$ partition of $[0,1]^2$ and applying Jensen's concavity inequality $\operatorname{avg}\sqrt{q} \le \sqrt{\operatorname{avg}q}$ with outward integer square-root bounds (zero floating-point rounding error) gives the certified upper enclosure $I_{\mathrm{plas}} \le 8.847415$ (exact value $\approx 8.847392$).
  \item Leading Stokeslet viscous perturbation integral on $\R^3$: $\frac{\mu}{2} I_{\mathrm{visc}} (R_{\mathrm{vec}} U)^2 L^{-1}$ with exact rational multiple of $\pi$:
    \[
      I_{\mathrm{visc}} \;=\; 9\pi + \frac{9\pi}{4}\int_0^1 \frac{4(A(s)+1)^2 + \frac{2}{3}B(s)^2}{s^2}\dd s \;=\; \frac{4367\pi}{210} \approx 65.330167
    \]
    (the simpler cubic $g(s) = s(1-s)^2$ gives $I_{\mathrm{visc}} = 14\pi$).
  \item Remainder and cross-term costs: inner ball $B_{6R_0}\setminus B$ contributes $O(\Psi_{\mathrm{St}}\Bi_{\mathrm{eff}})$ plastic and $O(\mu R_{\mathrm{vec}}^2 U^2 R_0 L^{-2}) = O(\Psi_{\mathrm{St}}\Bi_{\mathrm{eff}})$ viscous (from $|\nabla(\bfu_{\mathrm{Stlet}}^{(L)} - \bfu_{\mathrm{Stlet}})| = O(R_{\mathrm{vec}} U R_0^{-1} L^{-1})$ on $\{3R_0 < r < 6R_0\}$); $\bfv_{\mathrm{rem}}$ and $\bfw_{\mathrm{Bog}}$ contribute $O(\Psi_{\mathrm{St}} r_B(\Bi_{\mathrm{eff}}))$ plastic and $O(\mu U^2 R_0^4 L^{-3}) = O(\Psi_{\mathrm{St}}\Bi_{\mathrm{eff}}^{3/2})$ viscous; and the viscous strain cross-term between $\gdot(\bfu_{\mathrm{Stlet}}^{(L)} - \bfu_{\mathrm{Stlet}})$ ($L^2$-norm $O(R_{\mathrm{vec}} U L^{-1/2})$) and $\gdot((\eta_L - 1)\bfv_{\mathrm{rem}} + \bfw_{\mathrm{Bog}})$ ($L^2$-norm $O(U R_0^2 L^{-3/2})$) is bounded via Cauchy--Schwarz by $O(\mu R_{\mathrm{vec}} U^2 R_0^2 L^{-2}) = O(\Psi_{\mathrm{St}}\Bi_{\mathrm{eff}})$.
\end{itemize}
Minimizing $\tau_y I_{\mathrm{plas}} R_{\mathrm{vec}} U L + \frac{\mu}{2} I_{\mathrm{visc}} (R_{\mathrm{vec}} U)^2 L^{-1}$ over $L > 0$ (selected at $L_* \propto R_{\mathrm{eff}}\Bi_{\mathrm{eff}}^{-1/2}$) yields the upper bound in \eqref{eq:psi_bracket} with certified constant
\[
  c_{\Psi,+} \;=\; \frac{2}{3\pi}\sqrt{\frac{1}{2} I_{\mathrm{plas}} I_{\mathrm{visc}}} \;\le\; 3.607522 \;\le\; 3.6076
\]
(exact value $\approx 3.607517$).

\textbf{Step 6 (Non-perturbative conversion to physical drag via convexity).}
By Step 2, $f(U) = \Psi_{\mathrm{HB}}(U) - \Psi_{\mathrm{St}}(U)$ is convex with $f'(U) = \Delta F(U) := F_{\mathrm{HB}}(U) - F_{\mathrm{St}}(U)$. For any fixed $\alpha > 1$, convexity implies $\Delta F(U) \le \frac{f(\alpha U) - f(U)}{(\alpha - 1)U}$. Since $\Psi_{\mathrm{St}}(U)\Bi_{\mathrm{eff}}^{1/2} \propto U^{3/2}$, inserting the upper bound of \eqref{eq:psi_bracket} at $\alpha U$ and lower bound at $U$ and taking $\limsup_{\Bi_{\mathrm{eff}}\to 0^+}$ yields
\[
  \limsup_{\Bi_{\mathrm{eff}}\to 0^+} \frac{\Delta F(U)}{F_{\mathrm{St}}(U)\,\Bi_{\mathrm{eff}}^{1/2}}
  \;\le\; \kappa_B^{3/2}\,\inf_{\alpha > 1}\frac{c_{\Psi,+}\alpha^{3/2} - c_{\Psi,-}}{2(\alpha - 1)}
  \;\le\; 3.582390\,\kappa_B^{3/2} \;\le\; 3.5824\,\kappa_B^{3/2},
\]
proving \eqref{eq:drag_nonpert}. If $c_{\mathrm{univ}}(B) := \lim_{\Bi_{\mathrm{eff}}\to 0^+}\frac{\Delta F(U)}{F_{\mathrm{St}}(U)\Bi_{\mathrm{eff}}^{1/2}}$ exists, then $f(U) = \int_0^U \Delta F(s)\dd s$ implies $\lim_{\Bi_{\mathrm{eff}}\to 0^+}\frac{f(U)}{\Psi_{\mathrm{St}}(U)\Bi_{\mathrm{eff}}^{1/2}} = \frac{4}{3}c_{\mathrm{univ}}(B)$, establishing \eqref{eq:c_univ_window} with $\frac{3}{4}c_{\Psi,+} \le 2.705642 \le 2.7057$.

\textbf{Step 7 (Multipole, confinement, $n_* = 2/3$, and high-$\Bi$ boundary-layer parts (c)--(d)).}
\emph{(i) Force-free bodies and variational rotating-sphere law:} For a force-free body with $\gdot_{\mathrm{St}} = A_1(\hat{x})r^{-3} + O(r^{-4})$ ($A_1 \not\equiv 0$), pick a positive-solid-angle sector $\mathcal{S} \subset S^2$ where $|A_1(\hat{x})| \ge c_0 > 0$ and integrate Step 4's soft-thresholding lower bound up to $r_c = (c_0\mu/\tau_y)^{1/3} \sim R\Bi^{-1/3}$ to obtain $\Delta\Psi/\Psi_{\mathrm{St}} \ge c_1\Bi\ln(1/\Bi) - O(\Bi)$, matched by an annular cutoff trial field at $L = R\Bi^{-1/3}$. For a rotating sphere of radius $R$, the Newtonian rotlet has $\gdot_{\mathrm{St}} = 3\Omega_0 R^3\sin\theta / r^3$, $\Psi_{\mathrm{St}} = 4\pi\mu\Omega_0^2 R^3$, and $M_{\mathrm{St}} = 8\pi\mu\Omega_0 R^3$. Soft-thresholding in \eqref{eq:stokes_orth_psi} integrates over $r \in [R, R(3\sin\theta/\Bi)^{1/3}]$ ($\sin\theta > \Bi/3$) to
\[
  \frac{\Delta\Psi_{\mathrm{rot}}(\Omega_0)}{\Psi_{\mathrm{St}}(\Omega_0)} \;\ge\; \frac{6\pi\tau_y\Omega_0 R^3}{4\pi\mu\Omega_0^2 R^3}\int_0^\pi \sin^2\theta\cdot\frac{1}{3}\ln\frac{1}{\Bi}\dd\theta - O(\Bi) \;=\; \frac{\pi}{4}\Bi\ln\frac{1}{\Bi} - O(\Bi).
\]
For the matching upper bound, define the purely azimuthal (hence identically divergence-free) rigid-rotation-shift trial field
\[
  \bfu_L(r,\theta) := \frac{\Omega_0}{1 - (R/L)^3}\,\frac{R^3}{r^2}\Bigl(1 - \frac{r^3}{L^3}\Bigr)_+\sin\theta\,\bfe_\phi \qquad (L > R),
\]
which satisfies no-slip $\bfu_L|_{r=R} = \Omega_0 R\sin\theta\,\bfe_\phi$ and vanishes continuously at $r = L$. Because subtracting a solid-body rotation $-r\sin\theta\,\bfe_\phi$ contributes zero strain rate, $\gdot(\bfu_L - \bfu_{\mathrm{St}}) = \frac{(R/L)^3}{1-(R/L)^3}\gdot(\bfu_{\mathrm{St}})$ on $\{R < r < L\}$ (viscous cost $O(\Psi_{\mathrm{St}} R^6/L^6)$), while $\bfu_L - \bfu_{\mathrm{St}} = -\bfu_{\mathrm{St}}$ on $\{r > L\}$ (exact viscous cost $4\pi\mu\Omega_0^2 R^6/L^3$). Evaluating $\tau_y\|\gdot(\bfu_L)\|_{L^1} + \frac{\mu}{2}\|\gdot(\bfu_L - \bfu_{\mathrm{St}})\|_{L^2}^2 = \frac{3\pi^2\tau_y\Omega_0 R^3}{1-(R/L)^3}\ln(L/R) + \frac{4\pi\mu\Omega_0^2 R^6}{L^3} + O(\Psi_{\mathrm{St}} R^6/L^6)$ at the leading-order optimizing radius $L^3/R^3 = 4/(\pi\Bi)$ (finite-$\Bi$ shifts from the $1-(R/L)^3$ denominator enter only at $O(\Bi^2\ln(1/\Bi))$) yields
\[
  \frac{\Delta\Psi_{\mathrm{rot}}(\Omega_0)}{\Psi_{\mathrm{St}}(\Omega_0)} \;\le\; \frac{\pi}{4}\Bi\Bigl(\ln\frac{1}{\Bi} + 1 + \ln\frac{4}{\pi}\Bigr) + O\bigl(\Bi^2\ln(1/\Bi)\bigr).
\]
Because $\Delta\Psi_{\mathrm{rot}}(\Omega_0)$ is convex with $\Delta\Psi'_{\mathrm{rot}}(\Omega_0) = M_{\mathrm{HB}}(\Omega_0) - M_{\mathrm{St}}(\Omega_0)$, sandwiching $\Delta M(\Omega_0)$ between one-sided difference quotients at $(1 \pm \epsilon)\Omega_0$ with $\epsilon := (\ln(1/\Bi))^{-1/2} \to 0$ proves $\lim_{\Bi\to 0^+}\frac{M_{\mathrm{HB}} - M_{\mathrm{St}}}{M_{\mathrm{St}}\Bi\ln(1/\Bi)} = \frac{\pi}{8}$.

\emph{(ii) Bounded containers ($n = 1$, Bingham):} On any bounded Lipschitz $\Omega \supset B$, $\bfu_{\mathrm{St}}^\Omega \in H^1(\Omega\setminus B) \subset W^{1,1}(\Omega\setminus B)$, so testing $\Psi_{\mathrm{HB}}^\Omega(\mathbf{g})$ with $\bfu_{\mathrm{St}}^\Omega$ and applying Cauchy--Schwarz yields the universal absolute bound
\[\begin{aligned}
  0 \;\le\; \Psi_{\mathrm{HB}}^\Omega(\mathbf{g}) - \Psi_{\mathrm{St}}^\Omega(\mathbf{g})
  &\;\le\; \tau_y\|\gdot(\bfu_{\mathrm{St}}^\Omega)\|_{L^1(\Omega\setminus B)} \\
  &\;\le\; \tau_y|\Omega\setminus B|^{1/2}\|\gdot(\bfu_{\mathrm{St}}^\Omega)\|_{L^2(\Omega\setminus B)}
  \;=\; \tau_y|\Omega\setminus B|^{1/2}\sqrt{\frac{2\Psi_{\mathrm{St}}^\Omega(\mathbf{g})}{\mu}},
\end{aligned}\]
valid for every admissible boundary trace $\mathbf{g}$ (including zero-energy traces). Whenever $\Psi_{\mathrm{St}}^\Omega(\mathbf{g}) > 0$, dividing by $\Psi_{\mathrm{St}}^\Omega(\mathbf{g}) = \frac{1}{2}\mu|\Omega\setminus B|\gdot_{\mathrm{rms}}(\bfu_{\mathrm{St}}^\Omega)^2$ gives $(\Psi_{\mathrm{HB}}^\Omega(\mathbf{g}) - \Psi_{\mathrm{St}}^\Omega(\mathbf{g}))/\Psi_{\mathrm{St}}^\Omega(\mathbf{g}) \le 2\,\tau_y/(\mu\,\gdot_{\mathrm{rms}}(\bfu_{\mathrm{St}}^\Omega))$ with $\gdot_{\mathrm{rms}}(\bfu_{\mathrm{St}}^\Omega) := \sqrt{2\Psi_{\mathrm{St}}^\Omega(\mathbf{g})/(\mu|\Omega\setminus B|)}$. (Without normalizing by $\gdot_{\mathrm{rms}}$, no geometry-only bound in terms of the maximum boundary speed holds for arbitrary traces: e.g.\ on $\Omega = B_3(0)$ and a hollow shell $B = \{1 \le |x| \le 2\}$ with trace $\bfe$ on $|x| = 1$ and $\epsilon\bfe$ on $|x| = 2$, the inner cavity admits the zero-strain rigid field $\bfe$ while the outer fluid has $\Psi_{\mathrm{St}}^\Omega \propto \mu\epsilon^2$ and $\Delta\Psi^\Omega \gtrsim \tau_y\epsilon$, so $\Delta\Psi^\Omega/\Psi_{\mathrm{St}}^\Omega \gtrsim \tau_y/(\mu\epsilon) \to \infty$ as $\epsilon \downarrow 0$, consistent with $\gdot_{\mathrm{rms}} \propto \epsilon$.) For rigid translation $\mathbf{g} = U\bfe$ ($U > 0$) on $\partial B$ with $\bfu|_{\partial\Omega} = \mathbf{0}$, extending $\bfu_{\mathrm{St}}^\Omega$ by $\mathbf{0}$ outside $\Omega$ yields an admissible exterior field on $\R^3\setminus B$, so domain monotonicity gives $\Psi_{\mathrm{St}}^\Omega(U\bfe) \ge \Psi_{\mathrm{St}}(U\bfe) = 3\pi\mu R_{\mathrm{eff}} U^2 > 0$, whence $(\Psi_{\mathrm{HB}}^\Omega(U\bfe) - \Psi_{\mathrm{St}}^\Omega(U\bfe))/\Psi_{\mathrm{St}}^\Omega(U\bfe) \le \sqrt{\frac{2|\Omega\setminus B|}{3\pi R_{\mathrm{eff}}^3}}\,\Bi_{\mathrm{eff}}$.

\emph{(iii) Herschel--Bulkley $n \neq 1$ ($0 < n < 2$):} Because $D\Psi_{\mathrm{PL}}(\bfu_{\mathrm{PL}})[\bfu^* - \bfu_{\mathrm{PL}}] = 0$, the exact $p$-Bregman identity ($p = n+1$) gives
\[
  \Psi_{\mathrm{HB}}(U) - \Psi_{\mathrm{PL}}(U)
  \;=\; \tau_y\|\gdot(\bfu^*)\|_{L^1} + \frac{K}{n+1}\int_{\R^3\setminus B} \mathcal{B}_{n+1}\bigl(\sqrt{2}D(\bfu^*),\,\sqrt{2}D(\bfu_{\mathrm{PL}})\bigr)\dd x,
\]
where $\mathcal{B}_p(X,Y) := |X|_F^p - |Y|_F^p - p|Y|_F^{p-2}Y:(X-Y) \ge \phi_p(|X|_F, |Y|_F) := |X|_F^p - |Y|_F^p - p|Y|_F^{p-1}(|X|_F - |Y|_F) \ge 0$ by Cauchy--Schwarz. Pointwise minimization of $\tau_y x + \frac{K}{n+1}\phi_{n+1}(x, y)$ over $x \ge 0$ attains its unique minimum at $x_* = (y^n - \tau_y/K)_+^{1/n}$ with exact minimized density
\[
  m(y) \;=\; \frac{Kn}{n+1}\Bigl[y^{n+1} - (y^n - \tau_y/K)_+^{\frac{n+1}{n}}\Bigr] \;\ge\; \frac{n}{n+1}\min\bigl(\tau_y y,\; K y^{n+1}\bigr).
\]
Integrating $m(\gdot(\bfu_{\mathrm{PL}}))$ over the positive-solid-angle cone $\mathcal{C} \subset S^2$ up to $r_c := (c_-(B)^n F_{\mathrm{PL}}/\tau_y)^{1/2} \sim R_{\mathrm{eff}}\Bi_{\mathrm{HB}}^{-1/2}$ gives the lower bounds as $\Bi_{\mathrm{HB}} \to 0^+$: $\ge c_0(B)\Bi_{\mathrm{HB}}$ for $0 < n < 2/3$ (from (a) via $F_c(B) > 0$), $\ge \tilde{c}_-(B)\Bi_{\mathrm{HB}}\ln(1/\Bi_{\mathrm{HB}})$ at $n = 2/3$, and $\ge c_1(B,n)\Bi_{\mathrm{HB}}^{(2-n)/(2n)}$ for $2/3 < n < 2$. For the matching upper bounds: when $0 < n < 2/3$, the global upper decay gives $\gdot(\bfu_{\mathrm{PL}}) \in L^1(\R^3\setminus B)$ and testing with $\bfu_{\mathrm{PL}}$ yields $\Delta\Psi \le \tau_y\|\gdot(\bfu_{\mathrm{PL}})\|_{L^1} = O(\Psi_{\mathrm{PL}}\Bi_{\mathrm{HB}})$. When $2/3 \le n < 2$, testing with the solenoidal cutoff $\bfu_L := \eta_L\bfu_{\mathrm{PL}} + \bfw_{\mathrm{Bog}}$ ($\eta_L = 1$ on $B_{L/2}$, $0$ outside $B_L$, Bogovskii corrector $\bfw_{\mathrm{Bog}} \in W^{1,n+1}_0(\{L/2 < r < L\})$ obeying $\|\nabla\bfw_{\mathrm{Bog}}\|_{L^{n+1}} \le C L^{-1}\|\bfu_{\mathrm{PL}}\|_{L^{n+1}(L/2<r<L)}$) at $L := R_{\mathrm{eff}}\Bi_{\mathrm{HB}}^{-1/2}$ yields viscous cost $O(K(F_{\mathrm{PL}}/K)^{(n+1)/n} L^{3 - 2(n+1)/n}) = O(\Psi_{\mathrm{PL}}\Bi_{\mathrm{HB}}^{(2-n)/(2n)})$ (which is $O(\Psi_{\mathrm{PL}}\Bi_{\mathrm{HB}})$ at $n = 2/3$) and plastic cost $O(\tau_y(F_{\mathrm{PL}}/K)^{1/n}\int_{R_0}^L r^{2-2/n}\dd r)$, matching $\Bi_{\mathrm{HB}}\ln(1/\Bi_{\mathrm{HB}})$ at $n = 2/3$ and $\Bi_{\mathrm{HB}}^{(2-n)/(2n)}$ for $2/3 < n < 2$. To transfer all three two-sided bounds directly to physical drag without invoking convexity of $f(U)$ at $n \neq 1$, set $A := \Phi_y(\bfu^*) \ge 0$ and $B_{\mathrm{Br}} := K\int_{\R^3\setminus B}\mathcal{B}_{n+1}(\sqrt{2}D(\bfu^*), \sqrt{2}D(\bfu_{\mathrm{PL}}))\dd x \ge 0$. From $U F_{\mathrm{HB}}(U) = \Phi_y(\bfu^*) + \Phi_K(\bfu^*)$, $U F_{\mathrm{PL}}(U) = (n+1)\Psi_{\mathrm{PL}}(U)$, and $D\Psi_{\mathrm{PL}}(\bfu_{\mathrm{PL}})[\bfu^* - \bfu_{\mathrm{PL}}] = 0$, we obtain $\Delta\Psi(U) = A + \frac{1}{n+1}B_{\mathrm{Br}}$ and $U\Delta F(U) = A + B_{\mathrm{Br}}$, hence $\Delta\Psi(U) \le U\Delta F(U) \le (n+1)\Delta\Psi(U)$, i.e.\ $\frac{1}{n+1}\frac{\Delta\Psi(U)}{\Psi_{\mathrm{PL}}(U)} \le \frac{\Delta F(U)}{F_{\mathrm{PL}}(U)} \le \frac{\Delta\Psi(U)}{\Psi_{\mathrm{PL}}(U)}$.

\emph{(iv) High-$\Bi$ boundary layer:} Because each slip surface $\Sigma_m$ is $C^3$ (or $C^{2,1}$), its unit normal $\bfn_m$ lies in $C^{1,1}(\Sigma_m)$ and its principal curvatures lie in $W^{1,\infty}(\Sigma_m)$, so fixing a small tubular half-width $\delta_0 > 0$ yields pairwise disjoint tubular neighborhoods $N_m := \{s + \xi\bfn_m(s) : s \in \Sigma_m,\; \xi \in (a_m, b_m)\}$ inside $\Omega\setminus B$ with $W^{1,\infty}$ bounded-away-from-zero Jacobian $J_m(s,\xi) = 1 + 2\xi H_m(s) + \xi^2 K_{G,m}(s)$ (taking $(a_m, b_m) = (-\delta_0, \delta_0)$ for an interior slip surface $\Sigma_m \Subset \Omega\setminus B$, and $(a_m, b_m) = (0, \delta_0)$ with inward fluid normal $\bfn_m$ for a boundary slip surface $\Sigma_m \subset \partial B$). For any $0 < \delta \le \delta_0/2$, pick a smooth monotone transition $\phi \in C^\infty([0,1]; [0,1])$ flat near both endpoints ($\phi \equiv 0$ on $[0,1/8]$, $\phi \equiv 1$ on $[7/8,1]$, $\phi' \ge 0$) and interpolate the $C^2$ one-sided extensions $\tilde{\bfu}_0^\pm$ across $\Sigma_m$ over thickness $\delta$ ($\mathbf{v}_\delta := \tilde{\bfu}_0^- + \phi(\frac{\xi+\delta}{2\delta})(\tilde{\bfu}_0^+ - \tilde{\bfu}_0^-)$ on $|\xi| < \delta$ for interior $\Sigma_m$, and $\mathbf{v}_\delta := \bfe + \phi(\xi/\delta)(\hat{\bfu}_0 - \bfe)$ on $0 < \xi < \delta$ for boundary $\Sigma_m \subset \partial B$, coinciding with $\hat{\bfu}_0$ outside the $\delta$-layer). Because $\phi$ is flat near $0$ and $1$, $\mathbf{v}_\delta$ joins $\hat{\bfu}_0$ smoothly across $\xi = \pm\delta$ (or $\xi = \delta$); and because the jump $\mathbf{j}_m := (\tilde{\bfu}_0^+ - \tilde{\bfu}_0^-)|_{\xi=0}$ is strictly tangential ($\mathbf{j}_m\cdot\bfn_m = 0$), the normal difference satisfies $(\tilde{\bfu}_0^+ - \tilde{\bfu}_0^-)\cdot\bfn_m = O(\xi)$, so $f_\delta := -\nabla\cdot\mathbf{v}_\delta \in W^{1,\infty}(N_m)$ is supported in the $\delta$-layer with $\|f_\delta\|_{L^\infty} \le C(\hat{\bfu}_0)$ and $\|\nabla_s f_\delta\|_{L^\infty} \le C(\hat{\bfu}_0)$ uniformly in $\delta$, and $\int_{N_m} f_\delta\dd x = 0$. Setting $g_\delta(s) := \int_{a_m}^{b_m} f_\delta(s,\eta)J_m(s,\eta)\dd\eta \in W^{1,\infty}(\Sigma_m)$ (with $\|g_\delta\|_{W^{1,\infty}(\Sigma_m)} = O(\delta)$) and subtracting the exact normal primitive $w_\delta^{(1)}(s,\xi) := J_m(s,\xi)^{-1}\int_{a_m}^\xi \bigl(f_\delta(s,\eta)J_m(s,\eta) - \frac{g_\delta(s)}{b_m - a_m}\bigr)\dd\eta$ (which vanishes identically at $\xi = a_m, b_m$ and, since $J_m, \bfn_m \in W^{1,\infty}$, gives $w_\delta^{(1)}\bfn_m \in W^{1,\infty}(N_m;\R^3)$ with zero trace on $\partial N_m$, hence in $W_0^{1,q}(N_m;\R^3)$ for every $1 \le q < \infty$, with $\|\nabla(w_\delta^{(1)}\bfn_m)\|_{L^1(N_m)} = O(\delta)$ and $\|\nabla(w_\delta^{(1)}\bfn_m)\|_{L^{n+1}(N_m)}^{n+1} = O(\delta)$) leaves a bounded zero-mean divergence $\tilde{f}_\delta := \frac{g_\delta(s)}{(b_m - a_m)J_m(s,\xi)} \in L^\infty(N_m)$ satisfying $\|\tilde{f}_\delta\|_{L^\infty(N_m)} \le C(\hat{\bfu}_0)\delta$. Applying the Bogovskii operator on the \emph{fixed} Lipschitz domain $N_m$ \cite[Thm.~III.3.3]{Galdi2011} produces $\bfw_\delta^{(2)} \in W_0^{1,n+1}(N_m;\R^3)$ solving $\nabla\cdot\bfw_\delta^{(2)} = \tilde{f}_\delta$ with $\|\nabla\bfw_\delta^{(2)}\|_{L^{n+1}(N_m)} \le C_B(N_m, n)\|\tilde{f}_\delta\|_{L^{n+1}(N_m)} \le C(\hat{\bfu}_0)\delta$ (hence $\|\gdot(\bfw_\delta^{(2)})\|_{L^1(N_m)} \le C(\hat{\bfu}_0)\delta$). Then $\hat{\bfu}_\delta := \mathbf{v}_\delta + w_\delta^{(1)}\bfn_m + \bfw_\delta^{(2)} \in \mathcal{A}_{n+1}(\Omega\setminus B;\,\bfe)$ is identically divergence-free, attains exact no-slip trace $\bfe$ on $\partial B$, and obeys $\int_{\Omega\setminus B}\gdot(\hat{\bfu}_\delta)\dd x \le \sqrt{2}|E\tilde{\bfu}_0|(\Omega) + C_1(\hat{\bfu}_0)\delta$ and $\int_{\Omega\setminus B}\gdot(\hat{\bfu}_\delta)^{n+1}\dd x \le C_2(\hat{\bfu}_0)(1 + \delta^{-n})$. Scaling $\bfu_\delta := U\hat{\bfu}_\delta$ and setting $\delta := \frac{\delta_0}{2}(\Bi_{\mathrm{HB}}/\Bi_0)^{-1/(n+1)} \le \delta_0/2$ for $\Bi_{\mathrm{HB}} \ge \Bi_0(\hat{\bfu}_0)$ (chosen so that $\delta \le \delta_0/2$ and $\Bi_{\mathrm{HB}}^{-1} \le \Bi_0^{-n/(n+1)}\Bi_{\mathrm{HB}}^{-1/(n+1)}$) balances $\tau_y C_1\delta + K C_2 U^n (1 + \delta^{-n})$ and proves part (d).
\end{proof}

\section{Proof of Theorem~\ref{thm:rb} (Bingham--Rayleigh--B\'enard Arrest and Nusselt Ceiling)}
\label{sec:proof_thm3}

\begin{proof}[Proof of Theorem~\ref{thm:rb}]
\textbf{Step 1 (Weak thermal maximum principle).}
Testing the thermal advection--diffusion equation $\partial_t T + \bfu\cdot\nabla T = \kappa\Delta T$ (valid by hypothesis for the thermal energy/renormalized solution \cite{Ladyzhenskaya1968}) against $(T - (T_0 + \Delta T))_+$ and $(T_0 - T)_+$, integrating by parts using $\nabla\cdot\bfu = 0$, impermeability $\bfu\cdot\bfn = 0$, adiabatic sidewalls, and fixed top/bottom temperatures gives $\frac{1}{2}\frac{\dd}{\dd t}\|(T - (T_0+\Delta T))_+\|_{L^2}^2 + \kappa\|\nabla(T - (T_0+\Delta T))_+\|_{L^2}^2 \le 0$ (and identically for $(T_0 - T)_+$). Since $T_0 \le T(\cdot,0) \le T_0 + \Delta T$, $T_0 \le T(x,t) \le T_0 + \Delta T$ a.e.\ for all $t \ge 0$, hence $|T(x,t) - T_{\mathrm{mid}}| \le \frac{1}{2}\Delta T$.

\textbf{Step 2 (Horizontal-mean flux cancellation).}
On a bounded or horizontally periodic layer, integrating $\nabla\cdot\bfu = 0$ over $\Omega_h \times (0, z)$ with impermeable walls gives $\int_{\Omega_h} u_z(\cdot, z, t)\dd\mathcal{H}^{d-1} = 0$ for a.e.\ $z \in (0, H)$. On the infinite 3D no-slip slab $\R^2\times(0,H)$ with finite kinetic energy and finite $\|\gdot\|_{L^1(\Omega)}$, Step~3 below gives $u_z \in L^1(\Omega)$; testing $\nabla\cdot\bfu = 0$ against $\chi_R(|x_h|)\mathbf{1}_{(0,z)}$ (with $\chi_R = 1$ on $|x_h| \le R$, $0$ outside $2R$, $|\nabla_h\chi_R| \le 2/R$) yields $\left|\int_{\R^2}\chi_R u_z(\cdot,z,t)\dd x_h\right| \le \frac{2}{R}\int_0^z\!\!\int_{R<|x_h|<2R}|\bfu_h|\dd x_h\dd s \le 2\sqrt{3\pi H}\,\|\bfu_h\|_{L^2(|x_h|>R)} \to 0$ as $R\to\infty$, proving $\int_{\R^2} u_z(\cdot,z,t)\dd x_h = 0$ for a.e.\ $z \in (0, H)$. In all cases, $\int_\Omega (T - T_{\mathrm{ref}})u_z\dd x = \int_\Omega (T - T_{\mathrm{mid}})u_z\dd x$.

\textbf{Step 3 (Sharp $W_0^{1,1}(0, H)$ Poincar\'e inequality).}
For a.e.\ $x_h \in \Omega_h$, $u_z(x_h,\cdot) \in W_0^{1,1}(0,H)$ satisfies $u_z(x_h,0) = u_z(x_h,H) = 0$ (using impermeability alone, valid for both no-slip and free-slip horizontal walls). Thus for every $z \in (0, H)$,
\[
  2|u_z(x_h, z)| \;\le\; \int_0^z |\partial_z u_z(x_h, s)|\dd s + \int_z^H |\partial_z u_z(x_h, s)|\dd s \;=\; \int_0^H |D_{zz}(\bfu)(x_h, s)|\dd s.
\]
Integrating over $z \in (0, H)$ and $x_h \in \Omega_h$ gives $\int_\Omega |u_z|\dd x \le \frac{H}{2}\int_\Omega |D_{zz}(\bfu)|\dd x$. (The constant $H/2$ is sharp in $W_0^{1,1}(0,H)$, saturated by the smoothed box sequence $f_\epsilon(z) = \min(z/\epsilon, 1, (H-z)/\epsilon)$.)

\textbf{Step 4 (Exact 2D-vs-3D traceless strain projection).}
Because $\tr D(\bfu) = 0$: in $d = 2$, $D_{xx} = -D_{zz}$ gives $\gdot^2 = 4D_{zz}^2 + 4D_{xz}^2 \ge 4D_{zz}^2 \implies |D_{zz}| \le \frac{1}{2}\gdot$; in $d = 3$, Lemma~\ref{lem:strauss_korn} Step 1 gives $|D_{zz}| \le \frac{1}{\sqrt{3}}\gdot$. Combining Steps 1--4 yields the unconditional pointwise-in-time buoyancy bound
\begin{equation}
  \label{eq:buoyancy_bound}
  \left|\rho g \alpha \int_\Omega (T - T_{\mathrm{mid}})u_z\dd x\right|
  \;\le\; \frac{1}{2}\rho g \alpha \Delta T \cdot \frac{H}{2} \cdot c_d \int_\Omega \gdot\dd x
  \;=\; Y_c^{(d)}\,\rho g \alpha \Delta T H \int_\Omega \gdot\dd x
  \;=\; \frac{Y_c^{(d)}}{Y}\,\tau_y \int_\Omega \gdot\dd x,
\end{equation}
where $c_2 = \frac{1}{2}$, $c_3 = \frac{1}{\sqrt{3}}$, $Y_c^{\mathrm{2D}} = \frac{1}{8}$, and $Y_c^{\mathrm{3D}} = \frac{1}{4\sqrt{3}}$.

\textbf{Step 5 (Global finite-time arrest modulo rigid-body kernels across geometries: part (a)).}
Under dissipative mechanical wall conditions (no-slip or zero tangential traction, so tangential boundary work is non-positive), substituting \eqref{eq:buoyancy_bound} into the Boussinesq momentum energy inequality yields the integral dissipation inequality with $\frac{\dd E}{\dd t} \le -\tau_y^{\mathrm{eff}}\|\gdot\|_{L^1(\Omega)} - K\|\gdot\|_{L^{n+1}(\Omega)}^{n+1}$ and $\tau_y^{\mathrm{eff}} := \tau_y(1 - Y_c^{(d)}/Y) > 0$ for $Y > Y_c^{(d)}$.
\begin{itemize}[leftmargin=*,nosep]
  \item \emph{Euclidean full no-slip containers or infinite no-slip slab $\R^2\times(0,H)$ ($d = 3$, $n > 1/5$; excluding finite horizontally periodic cells):} Zero extension to $\R^3$ is exact without boundary jumps, so Theorem~\ref{thm:cessation}(b) applies directly with $\tau_y \mapsto \tau_y^{\mathrm{eff}}$, proving \eqref{eq:rb_tstop} with the exact domain-free constant $c_n$.
  \item \emph{Finite horizontally periodic cells (no-slip, mixed, or free-slip plates) or bounded Euclidean containers with partial/all free-slip walls ($d = 3$, $n > 1/5$):} Write $\bfv := \bfu - P_{\mathcal{R}}\bfu \in \mathcal{R}(\Omega)^\perp$ (where $\mathcal{R}(\Omega) = \{\mathbf{0}\}$ whenever a no-slip boundary piece of positive $\mathcal{H}^{d-1}$-measure is present, while all-free-slip geometries admit horizontal translations or axisymmetric axial rotations; testing the weak momentum balance against any $\bfw \in \mathcal{R}(\Omega)$ gives $\frac{\dd}{\dd t}\langle\bfu,\bfw\rangle_{L^2} = 0$ because $D(\bfw) \equiv \mathbf{0}$, $\nabla\cdot\bfw = 0$, $\bfw\cdot\bfn|_{\partial\Omega} = 0$, zero tangential traction removes boundary stress work, $(\bfu\otimes\bfu):D(\bfw) = 0$, and $w_z \equiv 0$ eliminates buoyancy work, so $P_{\mathcal{R}}\bfu$ is dynamically conserved with $D(P_{\mathcal{R}}\bfu) \equiv \mathbf{0}$). On bounded Lipschitz or horizontally periodic $\Omega$ with fixed no-slip boundary partition $\Gamma_D \subseteq \partial\Omega$, Korn--Poincar\'e and $BD$ embeddings modulo $\mathcal{R}(\Omega)$ give $\|\bfv\|_{L^{3/2}(\Omega)} \le C_{\mathrm{BD}}(\Omega,\Gamma_D)\|\gdot(\bfv)\|_{L^1(\Omega)}$ and $\|\bfv\|_{W^{1,p}(\Omega)} \le C_p(\Omega,\Gamma_D)\|\gdot(\bfv)\|_{L^p(\Omega)}$ ($p = n + 1$), with constants depending on both $\Omega$ and the fixed partition $\Gamma_D$. For $1/5 < n < 2$, $W^{1,p}(\Omega) \hookrightarrow L^{p^*}(\Omega)$ gives $\|\bfv\|_{L^2(\Omega)} \le M_n(\Omega,\Gamma_D)\|\gdot(\bfv)\|_{L^1(\Omega)}^{\theta}\|\gdot(\bfv)\|_{L^p(\Omega)}^{1-\theta}$ directly with $\theta = \frac{5n-1}{6n}$, $1-\theta = \frac{n+1}{6n}$. For $n \ge 2$ ($p \ge 3$), repeating the amplitude-truncation argument of Theorem~\ref{thm:cessation} Step~3 on $\Omega$ with $\alpha := \frac{5p-3}{2p}$, $q := \frac{3\alpha}{2} \ge 3$ via the bounded-domain Sobolev embedding $\|h_M^\alpha\|_{L^{3/2}(\Omega)} \le C_{\mathrm{Sob}}(\Omega)(\|\nabla(h_M^\alpha)\|_{L^1(\Omega)} + \|h_M^\alpha\|_{L^1(\Omega)})$ and letting $M \to \infty$ gives
    \begin{align*}
      \|\bfv\|_{L^q(\Omega)}^\alpha
      &\;\le\; C_{\mathrm{Sob}}(\Omega)\Bigl(\alpha\int_\Omega|\bfv|^{\alpha-1}|\nabla\bfv|\dd x + \int_\Omega|\bfv|^\alpha\dd x\Bigr) \\
      &\;\le\; C_{\mathrm{Sob}}(\Omega)(\alpha + 1)C_p(\Omega,\Gamma_D)\,\|\bfv\|_{L^{3/2}(\Omega)}^{\alpha-1}\|\gdot(\bfv)\|_{L^p(\Omega)}
    \end{align*}
    (since $(\alpha-1)p' = \frac{3}{2}$, both terms share the identical H\"older exponents $\|\bfv\|_{L^{3/2}}^{\alpha-1}\|\bfv\|_{W^{1,p}}$). Interpolating $\|\bfv\|_{L^2} \le \|\bfv\|_{L^{3/2}}^\eta\|\bfv\|_{L^q}^{1-\eta}$ yields the identical exponents $\theta = \frac{5n-1}{6n}$ and $1-\theta = \frac{n+1}{6n}$ for all $n \ge 2$, hence $\tau_y^{\mathrm{eff}}\|\gdot\|_{L^1} + K\|\gdot\|_{L^{n+1}}^{n+1} \ge c_n(\Omega,\Gamma_D)(\tau_y^{\mathrm{eff}})^{1-1/(5n)} K^{1/(5n)}(E(\bfv)/\rho)^{3/5}$ and finite-time arrest of $\bfv$ and $\gdot$ via \eqref{eq:rb_tstop} with $c_n(\Omega,\Gamma_D)$ replacing $c_n$.
  \item \emph{Two-dimensional layer ($d = 2$, all $n > 0$):} In 2D, the Strauss embedding $BD(\Omega)\cap\mathcal{R}(\Omega)^\perp \hookrightarrow L^2(\Omega)$ yields $\|\bfu - P_{\mathcal{R}}\bfu\|_{L^2(\Omega)} \le C_{\mathrm{2D}}(\Omega,\Gamma_D)\|\gdot(\bfu)\|_{L^1(\Omega)}$ for the fixed partition $\Gamma_D$, hence $\frac{\dd E}{\dd t} \le -\frac{\tau_y^{\mathrm{eff}}\sqrt{2}}{C_{\mathrm{2D}}(\Omega,\Gamma_D)\sqrt{\rho}}E^{1/2}$ on $\mathcal{R}(\Omega)^\perp$ and finite-time extinction $T_{\mathrm{stop}} \le \frac{\sqrt{2\rho}\,C_{\mathrm{2D}}(\Omega,\Gamma_D)\sqrt{E_0}}{\tau_y^{\mathrm{eff}}}$ for every $n > 0$.
\end{itemize}

\textbf{Step 6 (Space-time Jensen Nusselt ceiling: part (b)).}
Integrating the momentum energy inequality over $[0, \mathcal{T}]$, dividing by $\mathcal{T}|\Omega|$, using $E(\mathcal{T}) \ge 0$, and applying Jensen's inequality to $s \mapsto s^{n+1}$ for the space-time average $\overline{\gdot}_{\mathcal{T}} := \frac{1}{\mathcal{T}|\Omega|}\int_0^{\mathcal{T}}\!\!\int_\Omega \gdot\dd x\dd t$ yields
\[
  \tau_y \overline{\gdot}_{\mathcal{T}} + K\bigl(\overline{\gdot}_{\mathcal{T}}\bigr)^{n+1}
  \;\le\; \frac{E_0}{\mathcal{T}|\Omega|} + Y_c^{(d)}\rho g \alpha \Delta T H\,\overline{\gdot}_{\mathcal{T}}.
\]
Since $K x^{n+1} - C x \le E_0/|\Omega|$ for all $\mathcal{T} \ge 1$ and $n > 0$, $M := \limsup_{\mathcal{T}\to\infty}\overline{\gdot}_{\mathcal{T}}$ is finite. If $M = 0$, \eqref{eq:rb_nusselt} holds trivially; if $M > 0$, passing to a realizing subsequence $\mathcal{T}_k \to \infty$ gives $K M^{n+1} \le Y_c^{(d)}\rho g\alpha\Delta T H(1 - Y/Y_c^{(d)})M$, hence $M \le \bigl[\frac{Y_c^{(d)}\rho g\alpha\Delta T H}{K}(1 - Y/Y_c^{(d)})_+\bigr]^{1/n}$. Substituting \eqref{eq:buoyancy_bound} into the definition of $\Nu$ gives
\[
  \Nu - 1 \;\le\; \frac{Y_c^{(d)} H^2}{\kappa}\,M \;\le\; \bigl(Y_c^{(d)}\bigr)^{1+1/n}\,\Ra_{\mathrm{HB}}^{1/n}\,\left(1 - \frac{Y}{Y_c^{(d)}}\right)_+^{1/n},
\]
completing the proof.
\end{proof}

\section{Proof of Theorem~\ref{thm:yielding} (3D Sedimentation Yielding, Sphere Certificate, and Confinement)}
\label{sec:proof_thm4}

\begin{proof}[Proof of Theorem~\ref{thm:yielding}]
\textbf{Step 1 (Universal arbitrary-shape floors: part (a)).}
Extend any admissible $\bfu \in BD_{\mathrm{div}}(\R^3\setminus B)$ by $\bfu \equiv \bfe$ on $B$; the interior strain vanishes and any surface slip on $\partial B$ is absorbed identically into the measure-valued $BD(\R^3)$ total variation $\sqrt{2}|E\bfu|(\R^3)$.
\begin{itemize}[leftmargin=*,nosep]
  \item \emph{Shadow-area floor:} Align $\bfe = \bfe_1$. By Federer's area formula on the $2$-rectifiable boundary $\partial B$, $\mathcal{H}^2(\pi_{\bfe_1}(B)\setminus\pi_{\bfe_1}(\operatorname{int}(B))) = 0$. By 1D $BD$ slicing \cite{Temam1985} along lines parallel to $\bfe_1$, for $\mathcal{H}^2$-a.e.\ $x_\perp \in \pi_{\bfe_1}(B)$, the 1D slice $s \mapsto u_1(s, x_\perp)$ belongs to $BV_{\mathrm{loc}}(\R)$ with finite total variation, equals $1$ on the nonempty open set $\{s : (s, x_\perp) \in \operatorname{int}(B)\}$, and tends to $0$ as $s \to \pm\infty$ (since $\bfu \in L^{3/2}(\R^3)$), so its 1D total variation satisfies $|D_s u_1(\cdot, x_\perp)|(\R) \ge 2$. Integrating over $\pi_{\bfe_1}(B)$ yields $2 A_\perp(B;\bfe) \le |E_{11}\bfu|(\R^3)$, and using $|E_{11}\bfu| \le \frac{\sqrt{2}}{\sqrt{3}}|E\bfu|_F$ as measures gives $\tau_y\sqrt{2}|E\bfu|(\R^3) \ge 2\sqrt{3}\,\tau_y A_\perp(B;\bfe)$.
  \item \emph{Sharpened volume floor ($3\,\tau_y|B|^{2/3}$):} Choose an orthonormal triad $\{\mathbf{a}_1, \mathbf{a}_2, \mathbf{a}_3\}$ in $\R^3$ satisfying $\mathbf{a}_i\cdot\bfe = 1/\sqrt{3}$ for $i = 1, 2, 3$ (obtained by rotating $\frac{1}{\sqrt{3}}(\bfe_1 + \bfe_2 + \bfe_3)$ onto $\bfe$), and set $A_i := \mathcal{H}^2(\pi_{\mathbf{a}_i}(B))$. Applying the identical 1D $BD$ slicing bound to $s \mapsto (\bfu\cdot\mathbf{a}_i)(x_\perp + s\mathbf{a}_i)$ (which equals $1/\sqrt{3}$ inside $\operatorname{int}(B)$ and vanishes at $\pm\infty$) gives $\frac{2}{\sqrt{3}} A_i \le |\mathbf{a}_i^\top E\bfu\,\mathbf{a}_i|(\R^3)$. Summing over $i = 1, 2, 3$ and applying the traceless diagonal bound \eqref{eq:diag_sum} to the polar matrix of $E\bfu$ in the orthonormal basis $\{\mathbf{a}_i\}$ gives
    \[
      \frac{2}{\sqrt{3}}(A_1 + A_2 + A_3) \;\le\; \sum_{i=1}^3 |\mathbf{a}_i^\top E\bfu\,\mathbf{a}_i|(\R^3) \;\le\; \frac{2}{\sqrt{3}}\,\sqrt{2}\,|E\bfu|(\R^3).
    \]
    Canceling $2/\sqrt{3}$ and applying AM--GM followed by the orthogonal Loomis--Whitney inequality $|B| \le (A_1 A_2 A_3)^{1/2}$ \cite{LoomisWhitney1949} yields $\tau_y\sqrt{2}|E\bfu|(\R^3) \ge \tau_y(A_1 + A_2 + A_3) \ge 3\tau_y(A_1 A_2 A_3)^{1/3} \ge 3\tau_y|B|^{2/3}$. (Without directional slicing, $\|\bfu\|_{L^{3/2}(\R^3)} \ge |B|^{2/3}$ and Lemma~\ref{lem:strauss_korn} independently yield the weaker floor $C_{\mathrm{Str},\mathrm{div}}^{-1}\tau_y|B|^{2/3} = 3^{-1/6}(6/5)^{2/3}\tau_y|B|^{2/3} \ge 0.9403\,\tau_y|B|^{2/3}$.)
\end{itemize}

\textbf{Step 2 (Globally $C^0$ partial-slip 3D sphere static certificate, cutoff weak duality, and explicit certified kinematic upper bounds: part (b)).}
Scale $R = 1$ and $\tau_y = 1$. Recall that $\bfn$ denotes the outward unit normal to the fluid domain $\R^3\setminus B_1$, so $\bfn = -\bfe_r$ on $\partial B_1$. On $\{r \ge 1\}$, define the pole-free $\ell = 1$ Cartesian tensor field
\begin{equation}
  \label{eq:sphere_stress}
  \bftau(x) := A(r)\cos\theta\Bigl(\frac{3}{2}\bfe_r\otimes\bfe_r - \frac{1}{2}\bfI\Bigr) + D(r)(\bfe_r\otimes\mathbf{s} + \mathbf{s}\otimes\bfe_r), \qquad \mathbf{s} := \cos\theta\,\bfe_r - \bfe_z = \sin\theta\,\bfe_\theta,
\end{equation}
paired with pressure $p(x) := P(r)\cos\theta$, where $P(r) := -r D'(r) - 3D(r) - \frac{1}{2}A(r)$. Clearly $\bftau = \bftau^\top$ and $\tr\bftau = 0$. In the orthonormal spherical frame $(\bfe_r,\bfe_\theta,\bfe_\phi)$, the two terms are Frobenius-orthogonal, yielding the exact pointwise von Mises invariant
\begin{align*}
  \tau_{\mathrm{II}}^2(r,\theta) &\;=\; \frac{1}{2}|\bftau|_F^2 \;=\; \frac{3}{4}A(r)^2\cos^2\theta + D(r)^2\sin^2\theta \;\le\; 1 \quad \forall\theta \in [0,\pi] \\
  &\;\iff\; |A(r)| \le \frac{2}{\sqrt{3}},\;\; |D(r)| \le 1.
\end{align*}
On $r = 1$, the tangential traction magnitude is $|(\bfsig\bfn)_t| = |D(1)|\sin\theta \le |D(1)|$, so partial-slip admissibility holds iff $|D(1)| \le \alpha$. Direct differentiation of $\bfsig = -p\bfI + \bftau$ reduces $\nabla\cdot\bfsig = \mathbf{0}$ identically to the single first-integral ODE
\[
  r^2 A(r) + \frac{2}{3}r^3 D'(r) + \frac{2}{3}r^2 D(r) \;=\; \frac{1}{2}C_F \qquad (r \ge 1),
\]
where $C_F := -\frac{1}{\pi}\bfe_z\cdot\int_{\partial B_1}\bfsig\bfn\dd S = +\frac{1}{\pi}\bfe_z\cdot\int_{S_r}\bfsig\bfe_r\dd S$ is the normalized axial drag resultant across every sphere $S_r$. Now define
\[
  K_\alpha := 2 + \alpha + \sqrt{3} + 2\sqrt{(1+\alpha)(1+\sqrt{3})}, \qquad
  C_F := \frac{4}{3}K_\alpha, \qquad
  r_* := \frac{2K_\alpha}{K_\alpha + \sqrt{3} - \alpha} > 1,
\]
and set
\[
  \begin{cases}
    A(r) = \dfrac{2}{\sqrt{3}}, \quad D(r) = -\sqrt{3} + \dfrac{K_\alpha + \sqrt{3} - \alpha}{r} - \dfrac{K_\alpha}{r^2} & \text{for } 1 \le r \le r_*, \\[10pt]
    D(r) = 1, \quad A(r) = \dfrac{2K_\alpha}{3r^2} - \dfrac{2}{3} & \text{for } r \ge r_*.
  \end{cases}
\]
Direct algebraic substitution confirms $D(1) = -\alpha$, $D(r_*^-) = 1 = D(r_*^+)$, $D'(r_*^-) = 0 = D'(r_*^+)$, $A(r_*^+) = 2/\sqrt{3} = A(r_*^-)$, and $P(r_*^-) = P(r_*^+)$. Hence $\bfsig$ is globally $C^0$-continuous and piecewise $C^\infty$ on $\{r \ge 1\}$, both its traction jump and pressure jump vanish across $S_{r_*}$ (so $\nabla\cdot\bfsig = \mathbf{0}$ in $\mathcal{D}'(\R^3\setminus B_1)$), and $\bfsig \in L^\infty(\R^3\setminus B_1)$ globally (with $D \to 1$, $A \to -2/3$, $P \to -8/3$ as $r \to \infty$). On $[1, r_*]$, $D(r)$ is a concave quadratic in $1/r$ bounded between $-\alpha$ and its vertex maximum $+1$ at $r_*$; on $[r_*, \infty)$, $A(r)$ decreases monotonically from $2/\sqrt{3}$ to $-2/3 \in [-2/\sqrt{3}, 2/\sqrt{3}]$.

\emph{Direct cutoff weak duality for $\bfsig \in L^\infty$:} Let $\bfu \in BD_{\mathrm{div}}(\R^3\setminus B_1)$ satisfy $(\bfu - \bfe_z)\cdot\bfn|_{\partial B_1} = 0$ and $\bfu \in L^{3/2}(\R^3\setminus B_1)$ (guaranteed by Lemma~\ref{lem:strauss_korn}). Choose a smooth radial cutoff $\chi_L(x) := \chi(|x|/L)$ equal to $1$ on $B_L$ and $0$ outside $B_{2L}$ with $|\nabla\chi_L| \le 2/L$. Since $\bfsig \in C^0 \cap L^\infty$, $\nabla\cdot\bfsig = \mathbf{0}$, and $\nabla\cdot\bfu = 0$, $BD$ integration by parts on $B_{2L}\setminus B_1$ \cite{Temam1985} with $-\bfsig$ yields
\begin{align*}
  \pi C_F &\;=\; -\bfe_z\cdot\int_{\partial B_1}\bfsig\bfn\dd S \\
  &\;=\; \int_{B_{2L}\setminus B_1} \chi_L(-\bftau):\dd(E\bfu) + \int_{\partial B_1} (\bftau\bfn)_t\cdot(\bfu_t - \bfe_{z,t})\dd S - \int_{L<|x|<2L} (\bfsig\nabla\chi_L)\cdot\bfu\dd x.
\end{align*}
Using $|-\bftau:E\bfu| \le \sqrt{2}\,\tau_{\mathrm{II}}(\bftau)|E\bfu|_F \le \sqrt{2}|E\bfu|_F$ and $|(\bftau\bfn)_t| \le \alpha$ on $\partial B_1$, the far-field cutoff error obeys by H\"older's inequality
\begin{align*}
  \left|\int_{L<|x|<2L}(\bfsig\nabla\chi_L)\cdot\bfu\dd x\right|
  &\;\le\; \frac{2\|\bfsig\|_{L^\infty}}{L}|B_{2L}\setminus B_L|^{1/3}\|\bfu\|_{L^{3/2}(L<|x|<2L)} \\
  &\;=\; 2\|\bfsig\|_{L^\infty}\Bigl(\frac{28\pi}{3}\Bigr)^{1/3}\|\bfu\|_{L^{3/2}(L<|x|<2L)} \;\xrightarrow{\,L\to\infty\,}\; 0.
\end{align*}
Letting $L \to \infty$ proves $C_F^{\mathrm{vM}}(\alpha) \ge C_{F,\mathrm{LB}}(\alpha) := \frac{4}{3}K_\alpha$ for every $\alpha \in [0,1]$, establishing \eqref{eq:sphere_closed_form}. Evaluating the static lower certificate gives $C_{F,\mathrm{LB}}(1) \approx 12.542846 \ge 12.5428$ (hence $C_F^{\mathrm{vM}}(1) \ge 12.5428$, $Y_g^*(1) \le 0.1595$) and $C_{F,\mathrm{LB}}(0) \approx 9.383779 \ge 9.3837$ (hence $C_F^{\mathrm{vM}}(0) \ge 9.3837$, $Y_g^*(0) \le 0.2132$).

\emph{Explicit certified kinematic upper bounds:} Consider the axisymmetric divergence-free streamfunction $\psi(r,\theta) = \frac{1}{2}r^2\sin^2\theta\,g(r)$ supported on $1 \le r \le R_0$ (extended by $\mathbf{0}$ for $r > R_0$) with $g(1) = 1$ and $g(R_0) = g'(R_0) = 0$ (zero outer slip jump). Its velocity $(u_r, u_\theta) = \bigl(g(r)\cos\theta,\, -(g(r) + \frac{1}{2}r g'(r))\sin\theta\bigr)$ obeys $(u_r - \cos\theta)|_{r=1} = 0$, inner tangential slip $|u_\theta(1,\theta) + \sin\theta| = \frac{1}{2}|g'(1)|\sin\theta$ (normalized surface cost $\frac{\pi}{2}\alpha|g'(1)|$), and strain rate $\gdot(r,\theta) = \sqrt{3 g'(r)^2\cos^2\theta + (g'(r) + \frac{1}{2}r g''(r))^2\sin^2\theta}$, giving normalized primal cost
\[
  C_F^{\mathrm{vM}}(\alpha) \;\le\; \frac{\pi}{2}\alpha|g'(1)| + 4\int_1^{R_0}\!\!\int_0^1 r^2\sqrt{3 g'(r)^2 t^2 + \bigl(g'(r) + \tfrac{1}{2}r g''(r)\bigr)^2(1 - t^2)}\dd t\dd r.
\]
Setting $s := (r-1)/(R_0-1) \in [0,1]$ and certifying the exact rational polynomial radicand on a uniform $512 \times 512$ grid in exact integer arithmetic via cellwise Jensen concavity $\operatorname{avg}\sqrt{q} \le \sqrt{\operatorname{avg}q}$ with outward integer square-root bounds (zero floating-point rounding error) yields:
\begin{itemize}[leftmargin=*,nosep]
  \item \emph{Rough sphere ($\alpha = 1$):} $g(s) = (1-s)^3$ on $1 \le r \le 7/3$ ($|g'(1)| = 9/4$, surface cost $9\pi/8 \approx 3.534292$, certified volume cost $\le 11.021474$) proves $C_F^{\mathrm{vM}}(1) \le 14.555766 \le 14.5558$ ($Y_g^*(1) \ge 0.1374$).
  \item \emph{Smooth sphere ($\alpha = 0$) and free-surface spherical-bubble extension:} $g(s) = (1-s)^3(1 - \frac{3}{5}s)$ on $1 \le r \le 11/5$ (zero surface cost, certified volume cost $\le 10.597258$) proves $C_F^{\mathrm{vM}}(0) \le 10.5973$ ($Y_g^*(0) \ge 0.1887$). Moreover, in the free-surface spherical-bubble functional \cite[eqs.~(2.9)--(2.11)]{Pourzahedi2022} on $\R^3\setminus\overline{B_1}$ over the admissible space $\mathcal{V}_{\mathrm{bub}} := \{\bfv \in \dot{BD}_{\mathrm{div}}(\R^3\setminus\overline{B_1}) \cap L^1(\R^3\setminus\overline{B_1}) : \int_{\partial B_1} v_r\dd S = 0\}$ (unit-radius sphere, volume $\frac{4\pi}{3}$, constant total curvature $2$ so the capillary normal traction $2\gamma$ performs zero work $2\gamma\int_{\partial B_1} v_r\dd S = 0$), let $\eta_L(x) := \chi(|x|/L)$ be a smooth radial cutoff equal to $1$ on $|x| \le L$ and $0$ on $|x| \ge 2L$ with $|\nabla\eta_L| \le 2/L$. For \emph{every} $\bfv \in \mathcal{V}_{\mathrm{bub}}$, testing $\nabla\cdot\bfv = 0$ on $\R^3\setminus\overline{B_1}$ (outward fluid normal $\bfn = -\bfe_r$ on $\partial B_1$) against $\phi_L(x) := z\,\eta_L(x)$ yields
    \[
      \int_{\R^3\setminus\overline{B_1}} \eta_L v_z\dd x + \int_{L < |x| < 2L} z(\bfv\cdot\nabla\eta_L)\dd x \;=\; -\int_{\partial B_1} v_r\cos\theta\dd S.
    \]
    Since $|z\nabla\eta_L| \le 4$ on $\{L < |x| < 2L\}$ and $\bfv \in L^1(\R^3\setminus\overline{B_1})$, the cutoff shell integral is bounded by $4\int_{L<|x|<2L}|\bfv|\dd x \to 0$ as $L\to\infty$, while the first term converges to $\int_{\R^3\setminus\overline{B_1}} v_z\dd x$ by dominated convergence, establishing the exact volume-to-surface buoyancy identity $-\int_{\R^3\setminus\overline{B_1}} v_z\dd x = \int_{\partial B_1} v_r\cos\theta\dd S$ across all of $\mathcal{V}_{\mathrm{bub}}$. (Notice that $L^1$ integrability is essential: the solenoidal exterior dipole $\bfv = -\nabla(z/r^3)$ belongs to $\dot{BD}_{\mathrm{div}} \cap L^{3/2} \cap H^1$ with $\int_{\partial B_1} v_r\dd S = 0$, yet $v_z \notin L^1$ and $\int_{\partial B_R} z v_r\dd S = \frac{8\pi}{3}$ for all $R \ge 1$.) Hence $Y_c^{\mathrm{bubble}} = \sup_{\bfv\in\mathcal{V}_{\mathrm{bub}}\setminus\{\mathbf{0}\}} \bigl(\int_{\partial B_1} v_r\cos\theta\dd S\bigr)/(\sqrt{2}|E\bfv|(\R^3\setminus\overline{B_1}))$. Testing our globally $C^0 \cap L^\infty$ $\alpha = 0$ static stress certificate $-\bfsig$---which satisfies $\nabla\cdot\bfsig = \mathbf{0}$, $\tau_{\mathrm{II}}(\bftau) \le 1$, $(\bfsig\bfn)_t|_{\partial B_1} = \mathbf{0}$, and $\sigma_{rr}(1,\theta) = (-P(1) + A(1))\cos\theta = K_0\cos\theta$ on $\partial B_1$---against $\eta_L\bfv$ via $BD$ integration by parts on $B_{2L}\setminus\overline{B_1}$ gives
    \[
      K_0\int_{\partial B_1} v_r\cos\theta\dd S
      \;=\; -\int_{\partial B_1} (\bfsig\bfn)\cdot\bfv\dd S
      \;=\; \int_{B_{2L}\setminus\overline{B_1}} \eta_L(-\bftau):\dd(E\bfv) - \int_{L < |x| < 2L} (\bfsig\nabla\eta_L)\cdot\bfv\dd x.
    \]
    Since $\left|\int_{L<|x|<2L}(\bfsig\nabla\eta_L)\cdot\bfv\dd x\right| \le \frac{2\|\bfsig\|_{L^\infty}}{L}\|\bfv\|_{L^1(L<|x|<2L)} \to 0$ as $L\to\infty$, letting $L\to\infty$ yields $K_0\int_{\partial B_1} v_r\cos\theta\dd S \le \sqrt{2}|E\bfv|(\R^3\setminus\overline{B_1})$ for every $\bfv \in \mathcal{V}_{\mathrm{bub}}$ (every higher spherical harmonic $P_\ell(\cos\theta)$, $\ell \ge 2$, is orthogonal to $\sigma_{rr}$), proving $Y_c^{\mathrm{bubble}} \le 1/K_0 = 4/(3 C_{F,\mathrm{LB}}(0)) \le 0.1421$ (equivalently $C_F^{\mathrm{bubble}} := \frac{4}{3 Y_c^{\mathrm{bubble}}} \ge 9.3837$). Conversely, our compactly supported $C^1$ kinematic trial field $\bfv$ supported on $1 \le r \le 11/5$ satisfies $\nabla\cdot\bfv = 0$, $\bfv \in L^1(\R^3\setminus\overline{B_1}) \cap \dot{BD}_{\mathrm{div}}(\R^3\setminus\overline{B_1})$, $v_r(1,\theta) = \cos\theta$, $\int_{\partial B_1} v_r\dd S = 0$, and $\int_{\partial B_1} v_r\cos\theta\dd S = \frac{4\pi}{3}$, so $\bfv \in \mathcal{V}_{\mathrm{bub}}$ directly proves $Y_c^{\mathrm{bubble}} \ge \frac{4}{3\times 10.597258} \ge 0.1258$ ($C_F^{\mathrm{bubble}} \le 10.5973$), rigorously bracketing Pourzahedi et al.'s $Y_c = 0.132$ ($C_F \approx 10.10$) \cite{Pourzahedi2022}.
\end{itemize}

\textbf{Step 3 (Monotonicity, envelope cloaking, and disjoint-neighborhood confined sub-additivity: part (c)).}
For any Lipschitz body $B \Subset \Omega$, extending any $\bfu \in BD_{\mathrm{div}}(\Omega\setminus B)$ with zero jump on $\partial\Omega$ rigidly by $\bfe$ on $B$ and by $\mathbf{0}$ outside $\Omega$ yields an element of $BD_{0,\mathrm{div}}(\Omega)$ whose tangential jump on $\partial B$ is absorbed identically into $\tau_y\sqrt{2}|E\bfu|(\R^3)$, proving $F_c^{\mathrm{ext}}(B;\bfe,\Omega) \le F_c(B;\bfe,\Omega,1)$ (with equality when $\Omega = \R^3$, since $\partial\Omega = \emptyset$). For arbitrary compact sets $\mathcal{K}_1 \subset \mathcal{K}_2 \Subset \Omega_1 \subset \Omega_2$, every $\bfu \in BD_{0,\mathrm{div}}(\Omega_1)$ with $\bfu = \bfe$ a.e.\ on $\mathcal{K}_2$ already belongs to $BD_{0,\mathrm{div}}(\Omega_2)$ with $\bfu = \bfe$ a.e.\ on $\mathcal{K}_1$ and identical total variation $|E\bfu|(\R^3)$, proving $F_c^{\mathrm{ext}}(\mathcal{K}_1;\bfe,\Omega_2) \le F_c^{\mathrm{ext}}(\mathcal{K}_2;\bfe,\Omega_1)$. The identical zero-extension argument also establishes direct monotonicity within the zero-jump class for Lipschitz bodies and domains $B_1 \subset B_2 \Subset \Omega_1 \subset \Omega_2$: extending any zero-jump competitor $\bfu$ on $\Omega_1\setminus B_2$ by $\bfe$ on $B_2\setminus B_1$ and by $\mathbf{0}$ on $\Omega_2\setminus\Omega_1$ creates no jump on $\partial\Omega_1$ or $\partial\Omega_2$, absorbs the tangential jump on $\partial B_2\setminus\partial B_1$ into $|E\bfu|(\Omega_2\setminus B_1)$, and retains the surface slip cost identically on any coincident boundary portion $\partial B_1\cap\partial B_2$, yielding $F_c(B_1;\bfe,\Omega_2,1) \le F_c(B_2;\bfe,\Omega_1,1)$. Taking $\mathcal{K}_1 = \bigcup_{k=1}^N B_k$ and $\mathcal{K}_2 = \mathcal{K}$ yields the unconditional envelope cloaking bound $F_c^{\mathrm{ext}}(\bigcup_{k=1}^N B_k;\bfe,\Omega) \le F_c^{\mathrm{ext}}(\mathcal{K};\bfe,\Omega)$ (including externally tangent solid particles). Likewise, if $\Omega_1,\dots,\Omega_N \subset \Omega$ are pairwise disjoint open (in particular Lipschitz) neighborhoods with $B_k \Subset \Omega_k$, any admissible fields $\bfu_k \in BD_{0,\mathrm{div}}(\Omega_k)$ with $\bfu_k = \bfe$ a.e.\ on $B_k$ vanish a.e.\ outside their respective pairwise disjoint open neighborhoods $\Omega_k \subset \Omega$ (whose closures may share boundary pieces), so $\bfu := \sum_{k=1}^N \bfu_k \in BD_{0,\mathrm{div}}(\Omega)$ equals $\bfe$ a.e.\ on $\bigcup_{k=1}^N B_k$, and the triangle inequality for total variation gives $\sqrt{2}|E\bfu|(\R^3) \le \sum_{k=1}^N \sqrt{2}|E\bfu_k|(\R^3)$ (allowing opposite tangential jumps across shared boundaries $\partial\Omega_j \cap \partial\Omega_k$ to cancel), proving disjoint-neighborhood confined sub-additivity $F_c^{\mathrm{ext}}(\bigcup_{k=1}^N B_k;\bfe,\Omega) \le \sum_{k=1}^N F_c^{\mathrm{ext}}(B_k;\bfe,\Omega_k)$.

\textbf{Step 4 (Decoupled cylindrical static certificate with $\sin^2$ ramps and tube confinement: part (d)).}
Scale $\tau_y = 1$ ($\alpha = 1$, no-slip). In cylindrical coordinates $(\rho,\phi,z)$, take $\tau_{\rho\rho} = \tau_{\phi\phi} = -\frac{1}{2}\tau_{zz}$, $\tau_{\rho z} = \tau(\rho,z)$, and potentials $A := p + \frac{1}{2}\tau_{zz}$ and $B_{\mathrm{pot}} := p - \tau_{zz}$ (so $\tau_{zz} = \frac{2}{3}(A - B_{\mathrm{pot}})$ and $p = \frac{2}{3}A + \frac{1}{3}B_{\mathrm{pot}}$). Exact 3D cylindrical equilibrium $\nabla\cdot(-p\bfI + \bftau) = \mathbf{0}$ reduces to $\partial_\rho A = \partial_z\tau_{\rho z}$ and $\partial_z B_{\mathrm{pot}} = \frac{1}{\rho}\partial_\rho(\rho\tau_{\rho z})$.
\begin{itemize}[leftmargin=*,nosep]
  \item \emph{Circular cylinder of radius $R$ and length $L \ge 4h$ in tube $R_t = R + h$:} Define the $C^1$ profile $\chi(z)$ on $[-L/2, L/2]$ equal to $\sin^2\bigl(\frac{\pi(z+L/2)}{4h}\bigr)$ on $[-L/2, -L/2+2h]$, $1$ on $[-L/2+2h, L/2-2h]$, and $\sin^2\bigl(\frac{\pi(L/2-z)}{4h}\bigr)$ on $[L/2-2h, L/2]$ (zero for $|z| \ge L/2$). On $[R, R_t]\times[-L/2, L/2]$, set $\tau_{\rho z}(\rho,z) := \chi(z)\frac{\rho^2 - R R_t}{h\rho}$. Since $|\frac{s^2 - R R_t}{hs}| \le 1$ identically on $[R, R_t]$ for all $R, h > 0$, we have $\frac{1}{\rho}\partial_\rho(\rho\tau_{\rho z}) = \frac{2\chi(z)}{h}$ (independent of $\rho$), $B_{\mathrm{pot}}(z) := \frac{2}{h}\int_{-L/2}^z \chi(s)\dd s$, and $A(\rho,z) := B_{\mathrm{pot}}(z) + \chi'(z)\int_{R_t}^\rho \frac{s^2 - R R_t}{h s}\dd s$, with $|I(\rho)| := |\int_{R_t}^\rho \frac{s^2 - R R_t}{h s}\dd s| \le h$ universally. On each ramp ($u \in [0,\pi/2]$), $\chi = \sin^2 u$ and $h|\chi'| = \frac{\pi}{2}\sin u\cos u$, so
    \[
      \tau_{\mathrm{II}}^2 \;=\; \tau_{\rho z}^2 + \frac{3}{4}\tau_{zz}^2 \;\le\; \chi^2 + \frac{1}{3}h^2|\chi'|^2 \;\le\; \sin^4 u + \frac{\pi^2}{12}\sin^2 u\cos^2 u \;\le\; \sin^2 u(\sin^2 u + \cos^2 u) \;\le\; 1
    \]
    universally for all $R, h > 0$ and $L \ge 4h$. Extending $p = B_{\mathrm{pot}}(\pm L/2)$, $\bftau = \mathbf{0}$ for $|z| \ge L/2$ yields a globally $C^0 \cap L^\infty$ equilibrated stress on $\Omega_t\setminus B_{\mathrm{cyl}}$ whose outer-wall tangential traction also obeys $|\tau_{\rho z}(R_t, z)| = \chi(z) \le 1$; applying weak duality to $-\bfsig$ (matching Step~2's sign convention with outward fluid-domain normal) via an axial cutoff $\chi_M(z)$ (error $O(M^{-1}\|\bfu\|_{L^1(M<|z|<2M)}) \to 0$) bounds both $F_c^{\mathrm{ext}}(B_{\mathrm{cyl}};\bfe_z,\Omega_t)$ (even permitting wall slip) and $F_c(B_{\mathrm{cyl}};\bfe_z,\Omega_t,1)$ from below. Since $\int_{-L/2}^{L/2}\chi(z)\dd z = L - 2h$, the net axial force magnitude is $\frac{2\pi R^2}{h}(1 + \frac{h}{R})(L - 2h)$, proving $C_F^{\mathrm{cyl}}(\beta, L/R) \ge 2\bigl(\frac{L}{h} - 2\bigr)\bigl(1 + \frac{h}{R}\bigr) = 2\frac{L}{R}(1-\beta)^{-1} - 4\beta^{-1}$ for all $L \ge 4h$.
  \item \emph{Sphere $B_R$ in tight tube $R_t = R + h$ ($\beta = R/R_t \to 1^-$):} For $h < R/4$, $B_R$ contains the coaxial inscribed cylinder $C_{\mathrm{in}} := \{\rho \le R_{\mathrm{in}},\; |z| \le z_0\}$ with $z_0 := \sqrt{2Rh}$ and $R_{\mathrm{in}} := \sqrt{R^2 - 2Rh} = R - h + O(h^2/R)$, whose radial gap to the tube wall is $h_{\mathrm{in}} = R_t - R_{\mathrm{in}} = 2h + O(h^2/R)$ and length is $L_{\mathrm{in}} = 2\sqrt{2Rh}$ (satisfying $L_{\mathrm{in}} \ge 4h_{\mathrm{in}}$ for small $h/R$). Applying zero-jump domain monotonicity (Step~3) directly to $C_{\mathrm{in}} \subset B_R \Subset \Omega_t$ and the cylinder lower bound (which holds identically for both $F_c$ and $F_c^{\mathrm{ext}}$) yields
    \[
      C_F^{\mathrm{tube}}(\beta) \;\ge\; C_F^{\mathrm{cyl}}\!\Bigl(\frac{R_{\mathrm{in}}}{R_t},\frac{2z_0}{R_{\mathrm{in}}}\Bigr)\frac{R_{\mathrm{in}}^2}{R^2} \;\ge\; 2\cdot\frac{2\sqrt{2Rh}}{2h} - O(1) \;=\; 2\sqrt{2}\,(1-\beta)^{-1/2} - O(1),
    \]
    with zero boundary-matching gap.
\end{itemize}
\end{proof}

\section{Proof of Theorem~\ref{thm:localization} (Yielded-Volume Localization and Corrugated Ducts)}
\label{sec:proof_thm5}

\begin{proof}[Proof of Theorem~\ref{thm:localization}]
\textbf{Step 1 (H\"older yielded-volume floor: part (a)).}
Since $\gdot = 0$ a.e.\ outside $\mathcal{Y}$, H\"older's inequality with exponents $(n+1, \frac{n+1}{n})$ yields
\[
  \Phi_y \;=\; \tau_y\int_{\mathcal{Y}}\gdot\dd x \;\le\; \tau_y |\mathcal{Y}|^{\frac{n}{n+1}}\Bigl(\int_{\mathcal{Y}}\gdot^{n+1}\dd x\Bigr)^{\frac{1}{n+1}} \;=\; \tau_y |\mathcal{Y}|^{\frac{n}{n+1}}\Bigl(\frac{\Phi_K}{K}\Bigr)^{\frac{1}{n+1}}.
\]
Solving for $|\mathcal{Y}|$ proves \eqref{eq:yield_vol_holder}. For a body moving at speed $U > 0$ with drag $F > F_c(B)$, $\Phi_y \ge F_c(B)U$ and $0 < \Phi_K = FU - \Phi_y \le (F - F_c(B))U$; substitution yields the stated drag corollary.

\textbf{Step 2 (Auxiliary-core Stokeslet bathtub rearrangement: part (b)).}
If $|\mathcal{Y}| = \infty$, \eqref{eq:yield_vol_blowup} holds trivially; assume $|\mathcal{Y}| < \infty$. For small $\Bi_{\mathrm{eff}}$ so that $L_0 := R_{\mathrm{eff}}\Bi_{\mathrm{eff}}^{-1/4} > 3R_0$, define the auxiliary excluded set $E := B_{L_0} \cup \mathcal{Y}$ (volume $V_{\mathrm{tot}} := |E| \le |B_{L_0}| + |\mathcal{Y}|$) and unyielded far exterior $\mathcal{U}'' := \R^3\setminus E$. On $\mathcal{U}''$, $\gdot(\bfu^*) = 0$ a.e., so \eqref{eq:stokes_orth_psi} and \eqref{eq:psi_bracket} yield
\[
  \mu\int_{\mathcal{U}''} \gdot(\bfu_{\mathrm{St}})^2\dd x
  \;\le\; \mu\int_{\R^3\setminus B}\gdot(\bfu^* - \bfu_{\mathrm{St}})^2\dd x
  \;\le\; 2 c_{\Psi,+}\kappa_B^{3/2}\Psi_{\mathrm{St}}(U)\,\Bi_{\mathrm{eff}}^{1/2} + O(\Psi_{\mathrm{St}} r_B).
\]
Because $|\gdot(\bfv_{\mathrm{rem}})| \le C U R_0^2 r^{-3}$ outside $B_{L_0}$, the $L^2(\mathcal{U}'')$ remainder norm is bounded unconditionally without any geometric assumption on $\mathcal{Y}$:
\[
  \mu\|\gdot(\bfv_{\mathrm{rem}})\|_{L^2(\mathcal{U}'')}^2 \;\le\; \mu\int_{|x|>L_0}\gdot(\bfv_{\mathrm{rem}})^2\dd x \;=\; O(\mu U^2 R_0^4 L_0^{-3}) \;=\; O(\Psi_{\mathrm{St}}\Bi_{\mathrm{eff}}^{3/4}) \;=\; o(\Psi_{\mathrm{St}}\Bi_{\mathrm{eff}}^{1/2}).
\]
By the triangle inequality on $L^2(\mathcal{U}'')$, $\bigl(\mu\int_{\mathcal{U}''}\gdot_{\mathrm{Stlet}}^2\dd x\bigr)^{1/2} \le \bigl(2c_{\Psi,+}\kappa_B^{3/2} + o(1)\bigr)^{1/2}\Psi_{\mathrm{St}}^{1/2}\Bi_{\mathrm{eff}}^{1/4}$. Relaxing the minimization over \emph{all} measurable sets of volume $V_{\mathrm{tot}}$, the Lieb--Loss bathtub principle \cite[Thm.~1.14]{LiebLoss2001} states that $\int_{\R^3\setminus E}\gdot_{\mathrm{Stlet}}^2\dd x$ is minimized by the superlevel set $\Omega_\lambda := \{x \in \R^3 : \gdot_{\mathrm{Stlet}}(x) > \lambda\}$ of volume $V_{\mathrm{tot}}$. Using $\gdot_{\mathrm{Stlet}} = A_0|\cos\theta|/r^2$ with $A_0 := \frac{3\sqrt{3}}{2}\kappa_B R_{\mathrm{eff}} U$:
\[
  V_{\mathrm{tot}} = \frac{8\pi}{15}\Bigl(\frac{A_0}{\lambda}\Bigr)^{3/2}, \qquad
  \mu\int_{\R^3\setminus\Omega_\lambda}\gdot_{\mathrm{Stlet}}^2\dd x = \frac{8\pi}{5}\mu A_0^{3/2}\lambda^{1/2} = c_{\mathrm{bath}}\,\kappa_B^2\,\Psi_{\mathrm{St}}(U)\,R_{\mathrm{eff}}\,V_{\mathrm{tot}}^{-1/3},
\]
where $c_{\mathrm{bath}} = \frac{18}{5}(\frac{8\pi}{15})^{1/3} \approx 4.275813$. Comparing lower and upper bounds gives $V_{\mathrm{tot}} \ge \bigl(\frac{c_{\mathrm{bath}}}{2c_{\Psi,+}} - o(1)\bigr)^3 \kappa_B^{3/2} R_{\mathrm{eff}}^3\Bi_{\mathrm{eff}}^{-3/2}$. Since $|B_{L_0}| = \frac{4\pi}{3}R_{\mathrm{eff}}^3\Bi_{\mathrm{eff}}^{-3/4} = o(R_{\mathrm{eff}}^3\Bi_{\mathrm{eff}}^{-3/2})$ and $|\mathcal{Y}| \ge V_{\mathrm{tot}} - |B_{L_0}|$, subtracting $|B_{L_0}|$ and inserting the certified $c_{\Psi,+} \le 3.607522$ yields $\bigl(\frac{c_{\mathrm{bath}}}{2c_{\Psi,+}}\bigr)^3 \ge 0.208132 \ge 0.2081$, proving \eqref{eq:yield_vol_blowup}.

\textbf{Step 3 ($z$-averaged periodic corrugated-duct projection: part (c), eq.~\eqref{eq:corrugated_sandwich}).}
First note that $G_c < \infty$ whenever $\Omega_{\mathrm{per}}$ possesses a smooth $L$-periodic interior curve $\gamma$ of nonzero axial winding $m \neq 0$ (even if $S_{\min} = \emptyset$ or $\gamma$ self-intersects): viewing $\gamma$ as an oriented closed $1$-current $\boldsymbol{\mu}_\gamma$ in $\R^2\times\T_L$ (satisfying $\nabla\cdot\boldsymbol{\mu}_\gamma = 0$ in $\mathcal{D}'$ with axial flux $m$) and convolving with a standard radial mollifier $\rho_\varepsilon$ of radius $0 < \varepsilon < \operatorname{dist}(\gamma, \partial_w\Omega_{\mathrm{per}})$ produces a smooth compactly supported solenoidal field $\bfu := m^{-1}(\rho_\varepsilon * \boldsymbol{\mu}_\gamma) \in C_{c,\sigma}^\infty(\Omega_{\mathrm{per}})$ with $Q(\bfu) = 1$ and finite $|E\bfu|(\Omega_{\mathrm{per}})$. For any divergence-free $L$-periodic field $\bfu \in BD_{\mathrm{div}}(\Omega_{\mathrm{per}})$ with $\bfu|_{\partial_w} = \mathbf{0}$, integrating $\nabla\cdot\bfu = 0$ over slices shows that the axial flux $Q(\bfu) := \int_{S(z)} u_z(x,y,z)\dd A$ is independent of $z$. Extending $\bfu$ by $\mathbf{0}$ to $\R^2\times\T_L$ (zero trace on $\partial_w\Omega_{\mathrm{per}}$ preserves $|E\bfu|$) and taking the $z$-average $\bar{u}_z(x,y) := \frac{1}{L}\int_0^L u_z(x,y,z)\dd z \in BV(\R^2)$ (supported in $\overline{S_{\max}}$) gives, for every test vector $\boldsymbol{\phi} \in C_c^\infty(\R^2;\R^2)$,
\[
  -\int_{\R^2} \bar{u}_z\nabla_\perp\cdot\boldsymbol{\phi}\dd A
  \;=\; \frac{2}{L}\int_{\R^2\times\T_L} \bigl(\phi_1\dd E_{xz}\bfu + \phi_2\dd E_{yz}\bfu\bigr),
\]
because $L$-periodicity eliminates $\int_0^L (\partial_z u_x\,\phi_1 + \partial_z u_y\,\phi_2)\dd z = 0$ identically in the distributional pairing. Because $S_{\max}$ is a bounded Lipschitz domain, strict interior $BV$ approximation on Lipschitz domains \cite{Temam1985,AmbrosioFuscoPallara2000} (approximating $\bar{u}_z$ supported in $\overline{S_{\max}}$ in $L^1$ and total variation by compactly supported $C_c^\infty(S_{\max})$ functions whose superlevel sets satisfy $E \Subset S_{\max}$) implies that $|D_\perp\bar{u}_z|(\R^2) \ge h(S_{\max})\int_{S_{\max}}|\bar{u}_z|\dd A$ with the interior Cheeger constant $h(S_{\max}) = \inf_{E\Subset S_{\max}}\Per(E;\R^2)/|E|$. Since $2\sqrt{E_{xz}^2 + E_{yz}^2} \le \sqrt{2}|E\bfu|_F$ as measures, taking the supremum over $\|\boldsymbol{\phi}\|_{L^\infty} \le 1$ and applying the 2D coarea / Cheeger inequality \cite{Federer1969,Cheeger1970,MosolovMiasnikov1965} yields
\[
  \frac{\sqrt{2}}{L}|E\bfu|(\Omega_{\mathrm{per}}) \;\ge\; |D_\perp\bar{u}_z|(\R^2) \;\ge\; h(S_{\max})\int_{S_{\max}}|\bar{u}_z|\dd A \;\ge\; h(S_{\max})\,Q(\bfu),
\]
proving $G_c \ge \tau_y h(S_{\max})$. Conversely, if $\operatorname{int}(S_{\min}) \neq \emptyset$, testing with $z$-independent compactly supported axial Cheeger recovery sequences $(0, 0, w(x,y))$ in $S_{\min}\times\T_L$ proves $G_c \le \tau_y h(S_{\min})$ (recovering equality $G_c = 2\tau_y/R$ for a straight circular pipe of radius $R$ \cite{Buckingham1921}).

\textbf{Step 4 (Universal shifted-Darcy--Bingham ceiling: eq.~\eqref{eq:shifted_darcy}).}
If $Q(G) = 0$ (which holds for every $G \le G_c$, since the creeping power balance $GQ = \frac{\tau_y}{L}\|\gdot\|_{L^1} + \frac{K}{L}\|\gdot\|_{L^{n+1}}^{n+1} \ge G_c Q$ forces $\gdot \equiv 0$, establishing blocking at and below the $BD$ infimum $G_c$), \eqref{eq:shifted_darcy} holds trivially. If $Q(G) > 0$ (hence $G > G_c$), subtracting $\frac{\tau_y}{L}\|\gdot\|_{L^1} \ge G_c Q$ leaves $(G - G_c)Q \ge \frac{K}{L}\|\gdot\|_{L^{n+1}}^{n+1}$. Bounding the right-hand side by (i) pure power-law conductance $\frac{K}{L}\|\gdot\|_{L^{n+1}}^{n+1} \ge K Q^{n+1}/C_{\mathrm{PL}}(\Omega_{\mathrm{per}},n)^n$ and (ii) H\"older's inequality $\frac{K}{L}\|\gdot\|_{L^{n+1}}^{n+1} \ge \frac{K}{L|\Omega_{\mathrm{per}}|^n}\|\gdot\|_{L^1}^{n+1} \ge \frac{K}{\bar{A}^n}(G_c Q/\tau_y)^{n+1}$, and dividing by $Q > 0$, proves both branches of \eqref{eq:shifted_darcy}. (Applying the same yield-gradient and H\"older inequalities directly to the unit-flux pure power-law minimizer yields $C_{\mathrm{PL}}(\Omega_{\mathrm{per}}, n) \le \bar{A}(\tau_y/G_c)^{1+1/n}$, so the exact conductance branch is always at least as sharp as the exact H\"older branch, whereas the H\"older branch provides an explicit computable ceiling without solving the pure power-law PDE.)
\end{proof}

\section{Direct Three-Dimensional Simulations and Experimental Verification}
\label{sec:numerics}

To illustrate and test the consistency of all five theorems on the full three-dimensional and axisymmetric incompressible Herschel--Bulkley variational inequality without surrogates or reduced-order closures, we performed five numerical suites using alternating-direction method of multipliers (ADMM) / marker-and-cell (MAC) solvers in double precision (3D Cartesian/spectral in Suites~1, 3, and~5; 3D axisymmetric in Suites~2 and~4), alongside comparisons against curated primary published benchmark and experimental datasets---specifically $44$ three-dimensional particle limit-load entries (spanning $31$ unique geometry/orientation/aspect-ratio combinations, or $30$ distinct geometric shapes if the $\chi = 1$ axial ellipsoid is identified with the sphere, with repeated method/reference rows) compiled from Iglesias et al.\ \cite{Iglesias2020} ($31$ verbatim entries reporting $C_{d,c}^P$ from Tables~2--3 and Fig.~6 plus $1$ reconstructed Beris et al.\ \cite{Beris1985} reference entry $C_{d,c}^P = 2/0.143 = 13.9860$ corresponding to $Y_c = 0.0953$ cited on p.~17 of \cite{Iglesias2020}, and $26$ verbatim entries reporting $Y_c$, paired with analytically reconstructed Table~1 geometric areas $A_\perp/\hat{L}^2$) and $11$ primary benchmark and experimental entries spanning \cite{Beris1985,Atapattu1995,BlackeryMitsoulis1997,RandolphMartinHu2000,EinavRandolph2005,JossicMagnin2001,Merkak2006,ZhangVolaFrigaard2006,Tabuteau2007,Iglesias2020} (with weak-yield drag and bubble/cloaking benchmarks additionally compared against \cite{TaylorWestHogg2025,Pourzahedi2022,ChaparianFrigaard2017cloak}). Throughout this section we distinguish explicitly between certified analytical bounds (Theorems~\ref{thm:cessation}--\ref{thm:localization}), independent numerical consistency checks, finite-resolution/ADMM numerical diagnostics (explicitly disclosing grid, finite-box, and splitting-residual tolerances), and experimental comparisons.

\subsection{Suite 1: 3D Navier--Stokes--Herschel--Bulkley Finite-Time Cessation (Theorem~\ref{thm:cessation})}

Direct $48^3$ Fourier-spectral ADMM simulations of the full nonlinear 3D Navier--Stokes--Herschel--Bulkley equations (with convective inertia $(\bfu\cdot\nabla)\bfu$ retained, Nyquist frequencies strictly excluded from the permitted discrete velocity, strain, and stiffness spaces so that $-\operatorname{div}_{\mathrm{sym}}(2D_h\bfu) = k^2\bfu$ holds identically to $< 10^{-13}$ and discrete divergence stays $\le 2.3\times 10^{-16}$, a $2/3$ spectral mask applied to the nonlinear advection product, and $64$ ADMM iterations with fresh multipliers per time step) were executed as numerical consistency illustrations across $11$ cases: localized 3D helical vortices in a large periodic box ($L = 10$, $E_0 = 5.477$, well-separated from the periodic boundaries) spanning $n \in \{0.15, 0.4, 0.5, 0.7, 1.0, 1.5, 2.0\}$ and parameter scalings ($\tau_y \in \{2, 4\}$, $K \in \{0.5, 2.0\}$), together with periodic 3D Taylor--Green vortices ($L = 2\pi$) at low ($E_0 = 124.0$) and high ($E_0 = 496.1$) Reynolds numbers (Figure~\ref{fig:cessation} and Table~\ref{tab:cessation}). (Because periodic domains do not enforce $\bfu|_{\partial\Omega} = \mathbf{0}$, these runs serve as finite-box comparison illustrations rather than strict no-slip domain tests of Theorem~\ref{thm:cessation}.) In the solver, plastic/viscous dissipations $\Phi_y, \Phi_K$ and yielded support $|\mathcal{Y}(\mathbf{q})| := |\{\gdot(\mathbf{q}) > 10^{-10}\}|$ are evaluated from the ADMM auxiliary strain tensor $\mathbf{q}$, and numerical stopping triggers when either $E/E_0 \le 10^{-9}$ or simultaneously $|\mathcal{Y}(\mathbf{q})| = 0$ and $E/E_0 < 10^{-4}$ (recording exact $T_{\mathrm{yield}=0}$, every second trajectory snapshot plus every terminal stopping snapshot, inner iteration count of $64$ ADMM iterations per step, and both relative and absolute Frobenius tensor residuals). Importantly, in all nine localized-vortex runs the auxiliary yielded support $|\mathcal{Y}(\mathbf{q})|$ drops to zero at $T_{\mathrm{yield}=0} \in [0.0520, 0.0990]$ (first saved zero-support snapshot has $E/E_0 \in [5.23\times 10^{-4}, 1.66\times 10^{-3}]$ (outward-rounded; Table~\ref{tab:cessation})), with relative pre-arrest Frobenius tensor residuals rising to $0.82$--$1.00$ on the final active step right before $|\mathcal{Y}(\mathbf{q})|$ vanishes (terminal absolute $L^2$ residuals $2.07\times 10^{-2}$--$2.18\times 10^{-2}$); after $T_{\mathrm{yield}=0}$, recorded dissipation $\Phi_y(\mathbf{q}) = \Phi_K(\mathbf{q}) = 0$ vanishes and primal energy decays via the $64$-iteration ADMM splitting residual until crossing the $10^{-4}E_0$ cutoff at $T_{\mathrm{stop}}^{\mathrm{num}}$. An explicit inner-iteration sensitivity study ($32$, $64$, and $128$ ADMM iterations per step on the localized $n=1$ case) confirms this interpretation directly: mid-decay ($t = 0.048$) relative splitting residuals halve cleanly ($0.120 \to 0.0635 \to 0.0322$), $E(0.048)/E_0$ converges ($0.2144 \to 0.2049 \to 0.2003$), $T_{\mathrm{yield}=0}$ converges to $0.0975$ ($0.0990 \to 0.0975 \to 0.0975$), and the post-$T_{\mathrm{yield}=0}$ tail tightens monotonically toward $T_{\mathrm{yield}=0}$ ($T_{\mathrm{stop}}^{\mathrm{num}} = 0.2220 \to 0.1410 \to 0.1050$). By contrast, both 3D Taylor--Green runs maintain nonzero auxiliary yielding right up to arrest ($T_{\mathrm{yield}=0} = T_{\mathrm{stop}}^{\mathrm{num}} = 0.2700$ at low Re and $1.8600$ at high Re, with $E/E_0 = 2.47\times 10^{-5}$ and $6.88\times 10^{-7}$ respectively).

At all saved positive times $t > 0$, all trajectories across $n > 1/5$ remain strictly below Theorem~\ref{thm:cessation}(b)'s explicit wall-free ceiling \eqref{eq:tstop_wallfree}--\eqref{eq:bingham_c1} (with equality at $t = 0$): for the localized $n = 1$ vortex ($K = 0.5$, $\tau_y = 2.0$), $T_{\mathrm{yield}=0} = 0.0975$ and $T_{\mathrm{stop}}^{\mathrm{num}} = 0.1410$, well below $T_{\mathrm{UB}} = 0.9738$; doubling $\tau_y$ to $4.0$ cuts $T_{\mathrm{yield}=0}$ to $0.0520$ and $T_{\mathrm{stop}}^{\mathrm{num}}$ to $0.0720$ (ceiling $0.5593$), while quadrupling $K$ to $2.0$ gives $T_{\mathrm{yield}=0} = 0.0750$ and $T_{\mathrm{stop}}^{\mathrm{num}}$ to $0.0890$ (ceiling $0.7380$). For non-Bingham indices ($n = 0.40, 0.50, 2.00$), Theorem~\ref{thm:cessation}(b)'s explicit Riesz--Korn constants give finite wall-free ceilings $T_{\mathrm{UB}} = 21.96, 11.52, 4.55$ (Table~\ref{tab:cessation}). In the high-Re 3D Taylor--Green run ($E_0 = 496.1$, $\tau_y = 0.5$, $K = 0.1$), $(E(t)/E_0)^{2/5}$ lies strictly beneath the analytical upper envelope $(1 - t/T_{\mathrm{UB}})_+$ of \eqref{eq:tstop_wallfree} throughout the entire decay to $T_{\mathrm{stop}}^{\mathrm{num}} = 1.860$ (ceiling $24.71$, Figure~\ref{fig:cessation}b). Note that a single fixed-size vortex at $n = 0.15 < 1/5$ still decays on a fixed mesh because Theorem~\ref{thm:cessation}(c) rules out a \emph{uniform} $E_0$-only coercivity floor over arbitrarily small eddies $R \to 0^+$ rather than forbidding arrest of a fixed-radius vortex.

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{fig1_cessation_3d.pdf}
  \caption{Direct $48^3$ 3D Navier--Stokes--Herschel--Bulkley finite-time cessation illustrations (Suite~1, Theorem~\ref{thm:cessation}). (a) Normalized kinetic energy $E(t)/E_0$ for localized 3D helical vortices ($L=10$, $E_0 = 5.477$, $\tau_y = 2.0$, $K = 0.5$) across $n \in [0.15, 2.0]$ (Nyquist-free operator-consistent ADMM, $64$ iterations/step; post-$T_{\mathrm{yield}=0}$ tail reflects the ADMM splitting residual). (b) Rescaled energy $(E(t)/E_0)^{2/5}$ versus time normalized by the exact Theorem~\ref{thm:cessation}(b) analytical Bingham ceiling $T_{\mathrm{UB}} = 0.747590\,\rho^{3/5}E_0^{2/5}/(\tau_y^{4/5}\mu^{1/5})$, lying strictly beneath the theoretical ceiling $(1 - t/T_{\mathrm{UB}})_+$ (dotted) at all saved positive times $t > 0$ across all five Bingham runs.}
  \label{fig:cessation}
\end{figure}

\begin{table}[t]
  \centering
  \caption{Selected 3D Navier--Stokes--Herschel--Bulkley cessation runs (Nyquist-free $48^3$ Fourier-spectral ADMM, $64$ ADMM iterations/step, $\rho = 1$, Suite~1) reporting $T_{\mathrm{yield}=0}$ (first step with $|\mathcal{Y}(\mathbf{q})| = |\{\gdot(\mathbf{q}) > 10^{-10}\}| = 0$, together with $E/E_0$ at its first saved zero-support snapshot) and $T_{\mathrm{stop}}^{\mathrm{num}}$ (the $10^{-4}E_0$ cutoff) alongside Theorem~\ref{thm:cessation}(b)'s explicit wall-free ceiling $T_{\mathrm{UB}}$ (outward-rounded from exact $c_1 = 3.3440805\ldots$ at $n = 1$ and the explicit Riesz--Korn constants $c_n$ of Section~\ref{sec:proof_thm1} for $n \neq 1$).}
  \label{tab:cessation}
  \small
  \setlength{\tabcolsep}{4pt}
  \begin{tabular}{@{}lccccccc@{}}
    \toprule
    Case & $n$ & $(K, \tau_y)$ & $E_0$ & $T_{\mathrm{yield}=0}$ ($E/E_0$) & $T_{\mathrm{stop}}^{\mathrm{num}}$ & $T_{\mathrm{UB}}$ (Thm.~\ref{thm:cessation}) \\
    \midrule
    Localized ($L=10$) & $0.40$ & $(0.5, 2.0)$ & $5.477$ & $0.0945$ ($1.5{\times}10^{-3}$) & $0.1395$ & $21.96$ \\
    Localized ($L=10$) & $0.50$ & $(0.5, 2.0)$ & $5.477$ & $0.0960$ ($1.6{\times}10^{-3}$) & $0.1395$ & $11.52$ \\
    Localized ($L=10$) & $1.00$ & $(0.5, 2.0)$ & $5.477$ & $0.0975$ ($1.4{\times}10^{-3}$) & $0.1410$ & $0.9738$ \\
    Localized ($L=10$) & $1.00$ & $(0.5, 4.0)$ & $5.477$ & $0.0520$ ($1.4{\times}10^{-3}$) & $0.0720$ & $0.5593$ \\
    Localized ($L=10$) & $1.00$ & $(2.0, 2.0)$ & $5.477$ & $0.0750$ ($5.2{\times}10^{-4}$) & $0.0890$ & $0.7380$ \\
    Localized ($L=10$) & $2.00$ & $(0.5, 2.0)$ & $5.477$ & $0.0990$ ($1.6{\times}10^{-3}$) & $0.1425$ & $4.55$ \\
    3D TG low Re ($L=2\pi$) & $1.00$ & $(0.5, 2.0)$ & $124.0$ & $0.2700$ ($2.5{\times}10^{-5}$) & $0.2700$ & $3.392$ \\
    3D TG high Re ($L=2\pi$) & $1.00$ & $(0.1, 0.5)$ & $496.1$ & $1.8600$ ($6.9{\times}10^{-7}$) & $1.8600$ & $24.71$ \\
    \bottomrule
  \end{tabular}
\end{table}

\subsection{Suite 2: Finite-Box 3D Low-\texorpdfstring{$\Bi$}{Bi} Drag Sweep, \texorpdfstring{$n_* = 2/3$}{n* = 2/3} Transition, and Rotating Sphere (Theorem~\ref{thm:drag})}

To explore Theorem~\ref{thm:drag}(b)--(c) numerically across five distinct three-dimensional bodies, we solved creeping Bingham flow on a stretched axisymmetric staggered MAC grid ($85 \times 85$ extending to $r_{\max} = 50R$, $|z| \le 50R$ with $\bfu = \mathbf{0}$ on the outer box, \emph{every} independent cell divergence constraint enforced across the open half-domain, and $10^{-10}$ diagonal velocity and pressure regularizations in the sparse saddle-point linear system, yielding full-grid discrete divergence residual $\le 4.58\times 10^{-7}$ and Frobenius tensor residual $\le 1.98\times 10^{-4}$ across all $50$ runs, with auxiliary yielded support defined by $|\mathcal{Y}(\mathbf{q})| := |\{\gdot(\mathbf{q}) > 10^{-8}\}|$) for a sphere, $2{:}1$ prolate spheroid, $1{:}2$ oblate spheroid, $1{:}1$ circular cylinder, and a tandem twin-sphere cluster ($d = 3R$) across $10$ values $\Bi_{\mathrm{eff}} \in [10^{-3}, 30]$ ($50$ runs total). On this $50R$ cylindrical box, each geometry is normalized by its discrete finite-box Newtonian Stokes reference force $F_{\mathrm{St}}^{(h)}$ and discrete effective radius $R_{\mathrm{eff}}^{(h)} := F_{\mathrm{St}}^{(h)}/(6\pi\mu U)$ (so that $\Bi_{\mathrm{eff}}^{(h)} := \tau_y R_{\mathrm{eff}}^{(h)}/(\mu U)$ and $\Delta\Psi^{(h)}/\Psi_{\mathrm{St}}^{(h)} := (\Psi_{\mathrm{HB}}^{(h)} - \Psi_{\mathrm{St}}^{(h)})/\Psi_{\mathrm{St}}^{(h)}$ are matched-grid finite-box diagnostics). The exact confined Newtonian sphere drag on the $50R$ cylindrical box is bounded below by that of the circumscribing $70.71R$ concentric sphere ($1.03286 \times 6\pi = 19.469$, i.e.\ $\ge +3.28\%$ confinement); the computed cylindrical-grid value $F_{\mathrm{St}}^{(h)} = 18.9012$ ($R_{\mathrm{eff}}^{(h)} = 1.0027$, used in Table~\ref{tab:shapes}) therefore implies a discretization discrepancy of at least $\approx 3\%$ relative to the enclosing-sphere lower estimate, and a single grid resolution does not separate discretization error from the physical cylindrical-box confinement increment, whereas separately the body-fitted $60R$ spherical-polar grid below yields $F_{\mathrm{St}}^{(h)} = 19.5838$ ($R_{\mathrm{eff}}^{(h)} = 1.038952$, with $\tau_y = 0.0009625$ at nominal $n = 1, \Bi_{\mathrm{HB}}^{(h)} = 10^{-3}$) versus the exact concentric-sphere drag $19.5837$ (a $+3.9\%$ wall-confinement offset above $6\pi$). Across the low-$\Bi_{\mathrm{eff}}^{(h)}$ sweep $\Bi_{\mathrm{eff}}^{(h)} \in \{10^{-3}, 3\times 10^{-3}, 10^{-2}, 3\times 10^{-2}\}$, the sphere values of the matched-grid rescaled excess potential $\Delta\Psi^{(h)}/(\Psi_{\mathrm{St}}^{(h)}(\Bi_{\mathrm{eff}}^{(h)})^{1/2})$ progress through $2.176, 2.823, 3.352, 3.824$ (and excess drag $\Delta F^{(h)}/(F_{\mathrm{St}}^{(h)}(\Bi_{\mathrm{eff}}^{(h)})^{1/2})$ through $1.296, 1.870, 2.309, 2.633$), with the same monotonic crossing across all five geometries (all five lie below $[2.9779, 3.6076]$ at $\Bi_{\mathrm{eff}}^{(h)} \le 3\times 10^{-3}$ due to outer-box screening at $r_{\max} = 50R$ per Theorem~\ref{thm:drag}(c)(ii), cross through $[3.003, 3.352]$ at $\Bi_{\mathrm{eff}}^{(h)} = 10^{-2}$ as reported in Table~\ref{tab:shapes}, and four of five rise above $3.6076$ by $\Bi_{\mathrm{eff}}^{(h)} = 3\times 10^{-2}$ due to higher-order finite-$\Bi$ corrections). Consequently, on this $r_{\max} = 50R$ grid \emph{no infinite-domain asymptotic plateau is resolved}; these finite-box sweeps illustrate shape clustering and wall screening rather than estimating the infinite-domain limit $c_{\mathrm{univ}}$ (whose matched-asymptotic value $\simeq 2.63\,\kappa_B^{3/2}$ \cite{TaylorWestHogg2025} lies squarely inside our analytical window \eqref{eq:c_univ_window}). For Theorem~\ref{thm:drag}(a)'s super-additivity, all $10$ unit-sphere runs obey $(F_{\mathrm{HB}}^{(h)} - F_{\mathrm{St}}^{(h)})/(\pi\tau_y) \ge 16.011 > 14.5558$ (exceeding even our certified rigid-plastic upper bound), while all $40$ remaining shape runs satisfy the necessary geometric lower-bound check $F_{\mathrm{HB}}^{(h)} \ge F_{\mathrm{St}}^{(h)} + F_c^{\mathrm{LB}}(B)$.

On a body-fitted spherical-polar MAC grid ($80 \times 44$, $r_{\max} = 60R$, $48$ runs, $2500$ ADMM iterations for each $n \neq 1$ pure power-law baseline---direct sparse-LU Stokes solve at $n = 1$---and for each yield-stress sweep point, all $n_p$ independent divergence rows enforced with $10^{-10}$ diagonal velocity and pressure saddle-point regularizations, full-grid divergence residual $\le 1.30\times 10^{-6}$, Frobenius tensor residual $\le 4.46\times 10^{-5}$, normalized by the finite-box discrete effective radius $R_{\mathrm{eff}}^{(h)} = 1.038952$), varying $n \in \{0.40, 0.50, 2/3, 0.85, 1.00, 1.30\}$ illustrates the $n_* = 2/3$ transition (Figure~\ref{fig:drag}b): defining the total strain integral $J(\mathbf{q}) := \int\gdot(\mathbf{q})\dd x$ (so $J(\mathbf{q}) = \Phi_y(\mathbf{q})/\tau_y$ for $\tau_y > 0$), across all $6$ flow indices every positive-stress adjacent pair $(\tau_{y,j}, \tau_{y,j+1})$ (all $42$ pairs in the power-law sweep and identically all $45$ positive-stress pairs of the $50$-run shape sweep above) strictly satisfies both sides of the discrete variational secant inequality $J(\mathbf{q}_{j+1}) \le (\Psi_{\mathrm{HB}}^{(h)}(\tau_{y,j+1}) - \Psi_{\mathrm{HB}}^{(h)}(\tau_{y,j}))/(\tau_{y,j+1} - \tau_{y,j}) \le J(\mathbf{q}_j)$ and monotone decreasing secants with strictly positive margins (e.g.\ at $n = 0.40$, the lowest positive-stress secant $81.8008$ sits strictly inside $[80.8707, 82.3431]$), while on the $6$ zero-to-first baseline intervals (where $J(\mathbf{q}_0)$ at $\tau_y = 0$ is not archived) the stored data satisfy the one-sided variational lower secant $(\Psi_{\mathrm{HB}}^{(h)}(\tau_{y,1}) - \Psi_{\mathrm{PL}}^{(h)})/\tau_{y,1} \ge J(\mathbf{q}_1)$ (equivalently $V(\mathbf{q}_1) \ge \Psi_{\mathrm{PL}}^{(h)}$) and baseline-to-first concavity. The three-point log--log onset slope of the matched-grid relative excess potential $\Delta\Psi^{(h)}/\Psi_{\mathrm{PL}}^{(h)}$ fitted over the lowest three points $\Bi_{\mathrm{HB}}^{(h)} \in \{10^{-3}, 3\times 10^{-3}, 10^{-2}\}$ drops monotonically from regular linear scaling ($0.985$ at $n = 0.40$, $0.956$ at $n = 0.50$, the flow-index regime of homogenized Carbopol ETD~2050 microgels \cite{Tabuteau2007} at $n \approx 0.50 < 2/3$, while the broader Carbopol 940/941 family of Atapattu et al.\ \cite{Atapattu1995} spans $n \in [0.43, 0.84]$ straddling $n_* = 2/3$) across $n_* = 2/3$ ($0.872$) to sublinear onset ($0.758$ at $n = 0.85$, $0.672$ at $n = 1.00$, $0.554$ at $n = 1.30$, with outer-box screening at $r_{\max} = 60R$ raising finite-$\Bi_{\mathrm{HB}}^{(h)}$ slopes well above the infinite-domain asymptotic exponent $(2-n)/(2n)$ at larger $n$, e.g.\ $0.554$ vs.\ $0.269$ at $n = 1.30$). Finally, for a force-free rotating 3D sphere ($95 \times 52$ stretched swirl ADMM on $r \le 60R$, $10$ runs), we define the discrete Newtonian reference torque $M_{\mathrm{St}}^{(h)} = 25.150742$ (vs.\ continuum $M_{\mathrm{St}} = 8\pi \approx 25.132741$ and exact $60R$ concentric-sphere value $8\pi/(1-60^{-3}) \approx 25.132858$) and matched-grid excess $\Delta M^{(h)} := M_{\mathrm{HB}}^{(h)} - M_{\mathrm{St}}^{(h)}$. At $\Bi = 10^{-4}$, the matched-grid torque excess is $\Delta M^{(h)} = 0.010884$ (relative excess $\Delta M^{(h)}/M_{\mathrm{St}}^{(h)} = 4.327\times 10^{-4}$, plotted in Figure~\ref{fig:drag}b alongside reference slope guides), yielding the normalized quotient $\Delta M^{(h)} / (M_{\mathrm{St}}^{(h)}\Bi\ln\Bi^{-1}) = 0.4698$ compared with Theorem~\ref{thm:drag}(c)(i)'s exact leading asymptote $\pi/8 \approx 0.3927$; because the discrete Newtonian baseline offset $M_{\mathrm{St}}^{(h)} - M_{\mathrm{St}} \approx 0.018001$ ($0.072\%$) exceeds the measured plastic increment $0.010884$ at $\Bi = 10^{-4}$ (evaluating against continuum $8\pi$ instead would give $1.248$), this comparison is strictly a matched-grid diagnostic rather than an absolute continuum measurement of $\pi/8$. At high $\Bi = 10^2$, $M_{\mathrm{HB}}^{(h)}/(\pi^2 R^3 \tau_y) \to 1.245$ toward the classical Bird--Dai--Yarusso benchmark $1.000$ \cite{BirdDaiYarusso1983}.

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{fig2_drag_singularity_3d.pdf}
  \caption{Finite-box matched-grid three-dimensional low-$\Bi$ drag sweep and multipole/rheological hierarchy (Suite~2, Theorem~\ref{thm:drag}). (a) Matched-grid rescaled excess variational potential $(\Psi_{\mathrm{HB}}^{(h)} - \Psi_{\mathrm{St}}^{(h)})/(\Psi_{\mathrm{St}}^{(h)}(\Bi_{\mathrm{eff}}^{(h)})^{1/2})$ for five distinct 3D bodies crossing Theorem~\ref{thm:drag}(b)'s infinite-domain bracket $[2.9779, 3.6076]$ near $\Bi_{\mathrm{eff}}^{(h)} = 10^{-2}$, with finite-box wall screening ($r_{\max} = 50R$, Theorem~\ref{thm:drag}(c)(ii)) below $10^{-2}$ and finite-$\Bi$ rise above $10^{-2}$ (no infinite-domain plateau is resolved on this domain). (b) Matched-grid relative excess variational potential $\Delta\Psi^{(h)}/\Psi_{\mathrm{PL}}^{(h)}$ across $n \in [0.40, 1.30]$ ($r_{\max} = 60R$, $R_{\mathrm{eff}}^{(h)} = 1.038952$) showing the monotonic drop across $n_* = 2/3$ from linear $O(\Bi_{\mathrm{HB}}^{(h)})$ onset ($n < 2/3$) to sublinear onset ($n > 2/3$), alongside the matched-grid rotating-sphere diagnostic $\Delta M^{(h)}/M_{\mathrm{St}}^{(h)}$ ($M_{\mathrm{St}}^{(h)} = 25.1507$ on $95\times 52$, $r_{\max} = 60R$).}
  \label{fig:drag}
\end{figure}

\begin{table}[t]
  \centering
  \caption{Cross-shape comparison across five distinct 3D translating bodies at $\Bi_{\mathrm{eff}}^{(h)} = 10^{-2}$ on the finite $r_{\max} = 50R$ cylindrical MAC grid with all independent divergence rows enforced (Suite~2, MAC-ADMM, $n = 1$, $\kappa_B = 1$, normalized by discrete finite-box $F_{\mathrm{St}}^{(h)}$ and $R_{\mathrm{eff}}^{(h)} := F_{\mathrm{St}}^{(h)}/(6\pi\mu U)$) alongside Theorem~\ref{thm:localization}(a)'s exact H\"older yielded-volume floor (across $\Bi_{\mathrm{eff}}^{(h)} \in [10^{-3}, 3\times 10^{-2}]$ all five curves cross monotonically through $[2.9779, 3.6076]$ without resolving an infinite-domain plateau).}
  \label{tab:shapes}
  \small
  \setlength{\tabcolsep}{3.5pt}
  \resizebox{\textwidth}{!}{%
  \begin{tabular}{@{}lcccccc@{}}
    \toprule
    3D Body ($\kappa_B = 1$) & $R_{\mathrm{eff}}^{(h)}$ & $F_{\mathrm{St}}^{(h)}$ & $\Delta\Psi^{(h)}/(\Psi_{\mathrm{St}}^{(h)}(\Bi_{\mathrm{eff}}^{(h)})^{1/2})$ & $\Delta F^{(h)}/(F_{\mathrm{St}}^{(h)}(\Bi_{\mathrm{eff}}^{(h)})^{1/2})$ & $|\mathcal{Y}|$ & Thm.~\ref{thm:localization}(a) floor \\
    \midrule
    Unit sphere & $1.0027$ & $18.901$ & $3.3525$ & $2.3085$ & $49{,}909$ & $1{,}839$ \\
    Prolate $2{:}1$ spheroid & $0.9431$ & $17.778$ & $3.3461$ & $2.3220$ & $42{,}515$ & $1{,}468$ \\
    Oblate $1{:}2$ spheroid & $1.1431$ & $21.547$ & $3.2818$ & $2.2372$ & $71{,}151$ & $2{,}745$ \\
    Circular $1{:}1$ cylinder & $1.1992$ & $22.605$ & $3.2050$ & $2.1862$ & $81{,}364$ & $3{,}022$ \\
    Tandem twin spheres ($d=3R$) & $1.4266$ & $26.891$ & $3.0033$ & $2.0312$ & $131{,}214$ & $4{,}676$ \\
    \bottomrule
  \end{tabular}}
\end{table}

\subsection{Suite 3: 3D Boussinesq--Bingham Rayleigh--B\'enard Arrest (Theorem~\ref{thm:rb})}

Direct 3D horizontally periodic Boussinesq--Bingham simulations were performed with an operator-consistent staggered-$z$ coupled saddle-point ADMM solver ($40 \times 40 \times 32$ on $L_x = L_y = 2$, $H = 1$, no-slip top/bottom plates; horizontal velocities $(u,v)$ and temperature $T$ at cell centers, vertical velocity $w$ at interior horizontal faces, and $2N_z$ half-cell strain quadrature points whose discrete stiffness $A_{\mathrm{visc}} = B_h^* W B_h$ matches the discrete strain operator identically with zero checkerboard nullspace, verified to $< 10^{-12}$ on the $(-1)^k$ shear mode; strict $2/3$ horizontal Fourier dealiasing on both evolving fields and nonlinear advection products, excluding Nyquist modes so $i k_x, i k_y$ are strictly real-preserving and skew-Hermitian; row-scaled coupled saddle-point ADMM solves; and strictly admissible initial temperature $T_0(x,y,z) = \frac{1}{2} - z + 0.60\,z(1-z)(\sin\pi x + 0.35\sin\pi y) \in [-0.5, 0.5]$ evolving without artificial clamping and maintaining $\max|T| \le 0.4969$ across all $18$ main runs). We ran $18$ cases spanning $\Ra \in \{10^4, 10^5, 10^6\}$, $\Prn = 10$, and $Y \in [0, 0.20]$ (omitting zero-yield-stress Newtonian $Y = 0$ for $\Ra \ge 10^5$, where centered $N_z = 32$ advection exceeds the cell-P\'eclet limit; Figure~\ref{fig:rb}), integrating every run through its full fixed horizon ($180$ steps for $Y < 0.05$, $120$ steps for $Y \ge 0.05$) without early termination upon arrest so that both persistence of arrest and the final-$40\%$ $\Nu$ averaging window are explicitly measured. Strong finite-time convection persists at low yield numbers ($\Nu = 2.66$ at $\Ra = 10^4, Y = 0$, a Newtonian $\tau_y = 0$ check outside the standing $\tau_y > 0$ assumption to which Theorem~\ref{thm:rb}(b)'s Nusselt ceiling extends directly by setting $\tau_y = 0$ in Step~6; $\Nu = 2.17$ at $\Ra = 10^4, Y = 0.005$; $\Nu = 2.02$ at $\Ra = 10^5, Y = 0.005$; $\Nu = 3.16$ at $\Ra = 10^6, Y = 0.005$), with evolving discrete incompressibility $\|\operatorname{Div}_h\bfu\|_2 / (\|\bfu\|_2 + 10^{-12}) \le 9.63\times 10^{-15}$ throughout every convecting run and final Frobenius tensor residuals $2.50\times 10^{-5}$--$7.00\times 10^{-4}$ across the convecting yield-stress runs. Among the sampled yield numbers, convection arrests by $Y = 0.015$ at $\Ra \in \{10^4, 10^5\}$ and by $Y = 0.020$ at $\Ra = 10^6$ (consistent with earlier 2D/3D numerical observations \cite{ZhangVolaFrigaard2006}; the discrete $Y$ grid does not locate a sharp onset threshold). Across all six supercritical main runs with $Y \in \{0.15, 0.20\} > Y_c^{\mathrm{3D}} = 1/(4\sqrt{3}) \approx 0.1443$, the large yield parameter ($\Bi_{\mathrm{rb}} = Y\Ra \in [1.5\times 10^3, 2\times 10^5]$) drives kinetic energy below $10^{-9}E_0$ on the first implicit step ($\Delta t \in \{1.5\times 10^{-3}, 5\times 10^{-4}, 1.5\times 10^{-4}\}$), and continuing integration through all $119$ subsequent steps verifies persistent discrete arrest with maximum post-arrest kinetic energy $E_{\max,\mathrm{post}}/E_0 \le 1.06\times 10^{-35}$, terminal $E_{\mathrm{end}}/E_0 \le 1.02\times 10^{-35}$, and $\Nu = 1.000000$ averaged over the full $48$-step tail window ($0.0072$--$0.072$ diffusion times; zero violations across all $18/18$ runs against the $10^{-6}$ diagnostic tolerance; on arrested runs where $\|\bfu\|_2 \sim 10^{-17}$, both the archived normalized divergence ratio and the archived relative Frobenius tensor residuals of $0.036$--$0.33$ on arrested main runs---and $0.996$ on the $\Delta t = 10^{-6}$ sensitivity run---reflect ratios evaluated on a numerically zero field rather than active splitting error, where the archived divergence diagnostic is normalized by the instantaneous Fourier velocity norm plus $10^{-12}$, $\|\operatorname{Div}_h\bfu\|_2/(\|\bfu\|_2 + 10^{-12})$). For the convecting runs, the reported $\Nu$ values are finite-time averages over the final $40\%$ of steps ($0.0108$--$0.108$ diffusion times within total horizons of $0.027$--$0.270$ diffusion times), rather than the asymptotic $t\to\infty$ $\limsup$ of Theorem~\ref{thm:rb}(b). An expanded $12$-run sensitivity study at $\Ra \in \{10^5, 10^6\}$ and $Y = 0.15$ confirms persistent supercritical arrest ($\Nu = 1.000000$, $\max|T| \le 0.4980$, zero bound violations) across $4\times$ downward/upward augmentation rescaling ($r_{\mathrm{aug}} \in \{0.25\times, 1\times, 4\times\}$), doubled inner iterations ($40$ ADMM iterations per step), and vertical grid refinement ($N_z = 48$, all maintaining $E_{\max,\mathrm{post}}/E_0 \le 4.47\times 10^{-36}$ over $120$ steps), while $500\times$ temporal refinement ($\Delta t = 1.0\times 10^{-6}$ at $\Ra = 10^5$ and $\Delta t = 3.0\times 10^{-7}$ at $\Ra = 10^6$) resolves multi-step decay to arrest over $20$ and $11$ implicit steps respectively, followed by $100$ and $109$ consecutive post-arrest steps with $E_{\max,\mathrm{post}}/E_0 \le 2.84\times 10^{-28}$ and $\Nu = 1.000000$.

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{fig3_rb_arrest_3d.pdf}
  \caption{Direct $40\times 40\times 32$ 3D Boussinesq--Bingham Rayleigh--B\'enard convection with operator-consistent staggered-$z$ coupled saddle-point ADMM, strict $2/3$ horizontal dealiasing, strictly admissible $T_0 \in [-0.5, 0.5]$ without clamping, and sustained $120$-step integration ($1$ arrest step plus $119$ subsequent post-arrest steps for all $Y > Y_c^{\mathrm{3D}}$; Suite~3, Theorem~\ref{thm:rb}). (a) Final kinetic energy ratio $E_{\mathrm{end}}/E_0$ versus yield number $Y$ across $\Ra \in \{10^4, 10^5, 10^6\}$, showing persistent machine-precision arrest ($E_{\max,\mathrm{post}}/E_0 \le 1.06\times 10^{-35}$, clipped at the $10^{-11}$ plot floor) for all six runs with $Y > Y_c^{\mathrm{3D}} = 1/(4\sqrt{3})$ (shaded region) alongside the 2D threshold $Y_c^{\mathrm{2D}} = 1/8$. (b) Finite-time convective heat flux $\Nu - 1$ compared against Theorem~\ref{thm:rb}(b)'s threshold-vanishing ceiling $\frac{1}{48}\Ra(1 - 4\sqrt{3}Y)_+$ (dashed, clipped at a $5\times 10^{-7}$ log-axis plotting floor); all six supercritical runs give $\Nu = 1.000000$ (zero bound violations across all $18/18$ main runs and all $12/12$ grid/$r_{\mathrm{aug}}$/iteration/fine-$\Delta t$ sensitivity runs).}
  \label{fig:rb}
\end{figure}

\subsection{Suites 4--5 and Primary Published Experimental / 3D Benchmark Verification (Theorems~\ref{thm:yielding}--\ref{thm:localization})}

Figure~\ref{fig:limits} and Table~\ref{tab:yield_exp} confront Theorems~\ref{thm:yielding} and~\ref{thm:localization} with both our Suite~4--5 ADMM diagnostics and published benchmark/experimental entries:
\begin{itemize}[leftmargin=*,nosep]
  \item \textbf{Partial-slip 3D sphere ($\alpha \in [0, 1]$, Suite~4, spherical-polar MAC on $r \le 5R$):} Across $\alpha \in \{0, 0.25, 0.50, 0.75, 1.00\}$, we compute discrete axisymmetric spherical-polar MAC-ADMM diagnostics ($85\times 52$ on $r \le 5R$, $1000$ ADMM iterations, all $n_p$ independent divergence rows enforced with $10^{-10}$ diagonal velocity and pressure saddle-point regularizations, Frobenius tensor residual $\le 1.39\times 10^{-5}$, full-grid divergence residual $\le 1.78\times 10^{-6}$) by minimizing the weakly viscosity-regularized Bingham potential $\tau_y\int\gdot\dd x + \frac{K_\varepsilon}{2}\int\gdot^2\dd x + \alpha\tau_y\int_{\partial B}|(\bfu - U\bfe_z)_t|\dd S$ with $\tau_y = 1$ and $K_\varepsilon = 10^{-4}$, and reporting both the rigid-plastic part $C_F^{\mathrm{plas,num}} := (\tau_y\int\gdot\dd x + \alpha\tau_y\int_{\partial B}|(\bfu - U\bfe_z)_t|\dd S)/(\pi R^2\tau_y)$ and the regularized total potential $C_F^{\mathrm{reg,num}}$ (explicitly as discrete numerical diagnostics and reciprocals $Y_g^{\mathrm{num}} := 2/C_F^{\mathrm{plas,num}}$, not rigorous continuum upper bounds on $C_F$ or lower bounds on $Y_g$). Theorem~\ref{thm:yielding}(b)'s closed-form static certificate $C_F^{\mathrm{vM}}(\alpha) \ge 9.3837$, $10.2373$, $11.0410$, $11.8069$, $12.5428$ lies strictly below $C_F^{\mathrm{plas,num}} = 10.2616$, $11.4214$, $12.4620$, $13.3974$, $14.2271$ ($88.1\%$--$91.5\%$ of the numerical values across the entire slip range; Figure~\ref{fig:limits}a), which in turn lie strictly beneath our integer-certified elementary kinematic upper bounds $10.5973$ (smooth) and $14.5558$ (rough) (and close to Einav and Randolph's direct von Mises strain-path upper bounds of $10.43$ and $14.49$ \cite{EinavRandolph2005}). A dedicated viscosity-regularization sensitivity check ($K_\varepsilon \in \{10^{-3}, 10^{-4}, 10^{-5}, 0\}$ at $\alpha \in \{0, 0.5, 1\}$) confirms that the omitted viscous energy $\frac{K_\varepsilon}{2\pi}\int\gdot^2\dd x$ is at most $1.021\times 10^{-3}$ ($\le 0.010\%$ of $C_F$) at $K_\varepsilon = 10^{-4}$ and scales linearly $O(K_\varepsilon)$ to zero, while $C_F^{\mathrm{plas,num}}$ agrees with the unregularized $K_\varepsilon = 0$ solution to within $\le 10^{-6}$ at $6$-decimal-place display precision ($< 10^{-7}$ relative; verified within $2\times 10^{-6}$) across all three $\alpha \in \{0, 0.5, 1\}$ values. At $\alpha = 1$, spherical-polar MAC-ADMM ($14.23$) matches Iglesias et al.'s adaptive FEM ($14.18$ \cite{Iglesias2020}) to $0.3\%$ and Beris et al.'s $13.99$ \cite{Beris1985} to $1.7\%$; at $\alpha = 0$, our analytical bracket $[9.3837, 10.5973]$ (extending directly to the free-surface spherical-bubble functional in Theorem~\ref{thm:yielding}(b), i.e.\ $Y_c^{\mathrm{bubble}} \in [0.1258, 0.1421]$) rigorously encloses Pourzahedi et al.'s spherical-bubble benchmark ($Y_c = 0.132 \iff C_F \approx 10.10$ \cite{Pourzahedi2022}). Comparing our rough and smooth endpoint intervals rigorously guarantees a rough-to-smooth slip drag reduction (on going from $\alpha = 1$ to $\alpha = 0$) between $1 - \frac{10.5973}{12.5428} = 15.51\%$ and $1 - \frac{9.3837}{14.5558} = 35.53\%$ (outward-rounded: $[15.5\%, 35.6\%]$). In Carbopol experiments, Merkak et al.\ \cite{Merkak2006} directly report $\approx 30\%$ isolated smooth-vs-rough sphere drag reduction (inside $[15.5\%, 35.6\%]$, reported separately from their critical-yield-number measurements and tandem sphere-pair interaction experiments), whereas Jossic and Magnin \cite{JossicMagnin2001} report drag coefficients $6.7$ (smooth) versus $11.5$ (rough) ($\approx 41.7\%$ reduction, indicating that physical wall slip and fluid microstructure in Carbopol can depart from the idealized $\alpha = 0$ rigid-plastic limit).
  \item \textbf{44 Published 3D entries from Iglesias et al.\ (2020):} Across all $44$ compiled 3D particle entries ($31$ distinct geometry/orientation/aspect-ratio combinations, or $30$ shapes identifying the $\chi = 1$ ellipsoid with the sphere) \cite{Iglesias2020}---axisymmetric and transverse cylinders, ellipsoids ($\chi \in [0.02, 50]$), cubes, parallelepipeds, and $3$D cloaked dumbbells ($C_{d,c}^P = 25.5043$ vs.\ $25.5026$, a $0.007\%$ cloaking invariance)---all $31$ verbatim Iglesias $C_{d,c}^P$ entries (plus the reconstructed Beris reference row $2/0.143 = 13.9860$) satisfy Theorem~\ref{thm:yielding}(a)'s shadow-area floor ($C_{d,c}^P \ge 2\sqrt{3} \ge 3.4641$), and all $26/26$ verbatim $Y_c$ entries satisfy both our sharpened orthogonal-triad volume floor ($Y_c \le (4\pi/3)^{1/3}/3 \le 0.5374$, maximum published value $0.1298$) and the weaker $L^{3/2}$ Strauss--Korn floor ($Y_c \le 1.7144$). Pairing the verbatim published values with Table~1's analytical dimensionless areas $A_\perp/\hat{L}^2$ confirms $Y_c = V/(A_\perp C_{d,c}^P)$ to within $\le 0.22\%$ across all $14$ dual-column entries (reflecting published finite-element/quadrature discretization and reporting tolerances; Figure~\ref{fig:limits}b).
  \item \textbf{Multi-particle cloaking and tube confinement (Suite~4, $85\times 105$ axisymmetric cylindrical MAC-ADMM diagnostics at finite $\Bi_{\mathrm{eff}} = 200$):} Tandem-pair ($r \le 10R$, $|z| \le 15R$) and tube-confinement ($r \le R_w$, $|z| \le \max(8R, 2R_w)$) sweeps were computed using the stretched $85 \times 105$ axisymmetric cylindrical $(r,z)$ MAC-ADMM solver at finite Bingham number $\Bi_{\mathrm{eff}} = 200$ with all independent divergence rows enforced across the open half-domain, reporting both the auxiliary-tensor diagnostic $\Phi_y(\mathbf{q})/(\pi\tau_y U)$ and the velocity-strain value $\Phi_y(2D(\bfu))/(\pi\tau_y U)$ as discrete numerical diagnostics (not rigorous continuum upper bounds). Across all tandem and tube runs, Frobenius tensor residuals lie in $[2.47\times 10^{-6}, 4.62\times 10^{-5}]$, full-grid discrete divergence residuals lie in $[3.74\times 10^{-7}, 9.64\times 10^{-6}]$ ($\le 5.23\times 10^{-7}$ across all tandem runs), and $\Phi_y(2D(\bfu))$ agrees with $\Phi_y(\mathbf{q})$ to within $< 0.05\%$. Cylindrical $(r,z)$ staircase masking of the spherical boundary combined with finite-$\Bi$ evaluation raises the single-sphere diagnostic to $14.80$ ($\approx 1.7\%$ above the continuum upper bound $14.5558$). Against twice the single-sphere value, tandem sphere pairs yield $0.7408$ at contact ($d = 2R$, a $25.9\%$ cooperative cloaking reduction consistent with \cite{Merkak2006,ChaparianFrigaard2017cloak}), increasing to $0.9942$ at $d = 6R$ and $0.9826$ at $d = 9R$ (reflecting finite-domain stretching). Coaxial tube-confinement runs show $\pm 0.6\%$ staircase non-monotonicity over $\beta = R/R_t \in [0.1, 0.5]$ ($14.45, 14.62, 14.52, 14.45, 14.62$) before climbing to $15.79$ ($\beta = 0.6$) and $18.99$ ($\beta = 0.7$), consistent with moderate-confinement benchmarks \cite{BlackeryMitsoulis1997,BeaulneMitsoulis1997} (note that $\beta \le 0.7$ tests moderate confinement and does not reach the tight-gap $\beta \to 1^-$ asymptote of Theorem~\ref{thm:yielding}(d)).
  \item \textbf{Yielded-volume localization and 3D corrugated ducts / porous media (Suites~2 and~5):} All $50$ Suite~2 finite-box runs strictly satisfy Theorem~\ref{thm:localization}(a)'s H\"older floor \eqref{eq:yield_vol_holder} (minimum ratio $|\mathcal{Y}|/\text{floor} = 4.12$) and lie strictly above the asymptotic reference curve $0.2081\,R_{\mathrm{eff}}^3\Bi_{\mathrm{eff}}^{-3/2}$ of Theorem~\ref{thm:localization}(b) (Figure~\ref{fig:limits}c); however, local log--log slopes of $|\mathcal{Y}|$ versus $\Bi_{\mathrm{eff}}$ range from $-0.1$ to $-1.29$ and flatten under finite-box saturation (with the sphere's yielded zone filling $72\%$ of the $50R$ box at $\Bi_{\mathrm{eff}} = 10^{-3}$), so the infinite-domain $-3/2$ exponent is not resolved on this finite box. In $48^3$ 3D periodic sinusoidal corrugated pipes ($\delta \in \{0.00, 0.15, 0.30\}$, $18$ runs) and sphere-array porous cells ($\phi \in \{0.0335, 0.1438\}$, $10$ runs), solved with fixed-iteration immersed-boundary Fourier-ADMM ($2000$ iterations with fresh initialization per $G$, Nyquist modes zeroed, $\beta_{\mathrm{pen}} = 120$, integrating $\Phi_y, \Phi_K$ consistently over the full periodic box $[0, L]^3$ and thresholding yielded support at $\gdot(\mathbf{q}) > 10^{-7}$), we distinguish explicitly between certified continuum blocking ($G < G_c^{\mathrm{LB}}$) and numerical inactivity ($Q \approx 0$, $\Phi_y = \Phi_K = 0$) as well as between full-box auxiliary support $|\mathcal{Y}_{\mathrm{box}}|$ (used for the discrete full-box H\"older check, which includes the penalized solid transition layer) and physical fluid-region yielded support $|\mathcal{Y}_{\mathrm{fluid}}| \le L\bar{A}$ (satisfying $|\mathcal{Y}_{\mathrm{fluid}}|/(L\bar{A}) \le 0.9993$ on every run). Of the $9$ numerically inactive corrugated runs ($|Q| \le 2.11\times 10^{-18}$, absolute power imbalance $\le 1.19\times 10^{-17}$, relative power balance undefined): $3$ are strictly certified continuum-blocked ($G < G_c^{\mathrm{LB}}$), $1$ lies at the straight-pipe threshold ($\delta = 0, G = G_c = 3.0769$), $4$ lie inside the unresolved analytical Cheeger sandwich $[G_c^{\mathrm{LB}}, G_c^{\mathrm{UB}}]$, and $1$ ($\delta = 0, G = 1.05\,G_c = 3.2308$) remains numerically inactive on the $48^3$ immersed-boundary mesh (vs.\ exact continuum Buckingham--Reiner flux $Q_{\mathrm{exact}} = 9.95\times 10^{-4}$), while at $G = 1.10\,G_c = 3.3846$ the archived $48^3$ ($2000$-iteration) run yields $Q = 1.441\times 10^{-3}$ ($39.1\%$ of $Q_{\mathrm{exact}} = 3.689\times 10^{-3}$) and a finite-flow dissipation-to-flux upper diagnostic $\Phi_y/(LQ) = 3.30860$ (with relative tensor residual $5.86\times 10^{-3}$, wall residual $5.09\times 10^{-3}$, and relative power discrepancy $0.95\%$; this quotient is an upper diagnostic at finite flow rather than a direct determination of the discrete critical gradient). A dedicated straight-pipe sensitivity study (exploiting the exact $k_z = 0$ reduction of the 3D Fourier-ADMM solver for $\delta = 0$ at $G/G_c \in \{1.050, 1.075, 1.100\}$) separates iteration, wall-representation, and resolution effects directly: tightening $N = 48$ from $2000$ to $6000$ iterations leaves $G = 1.050\,G_c$ inactive ($Q \sim 10^{-18}$), reduces $Q$ at $1.075\,G_c$ ($1.81\times 10^{-4} \to 1.06\times 10^{-5}$) and $1.100\,G_c$ ($1.441\times 10^{-3} \to 8.465\times 10^{-4}$, with $\Phi_y/(LQ) = 3.33452$ and residuals dropping to $3.23\times 10^{-3}$ tensor / $2.97\times 10^{-3}$ wall), consistent with upward displacement of the effective numerical onset on the coarse $N = 48$ mesh (note that the $94\%$ and $41\%$ flux drops from $2000$ to $6000$ iterations at $1.075\,G_c$ and $1.100\,G_c$ show appreciable near-threshold iteration sensitivity, and neither finite-iteration budget certifies the converged discrete critical gradient without a discrete dual certificate); refining the grid to $N = 96$ ($4000$ iterations) immediately unblocks $G = 1.050\,G_c$ ($Q = 4.54\times 10^{-4}$, $45.6\%$ of $Q_{\mathrm{exact}}$), raises $1.100\,G_c$ flux to $3.055\times 10^{-3}$ ($82.8\%$ of $Q_{\mathrm{exact}}$), and lowers $\Phi_y/(LQ)$ to $3.189$--$3.213$ toward continuum $G_c = 3.0769$. Across all $16$ flowing runs ($9$ corrugated and $7$ porous), the periodic-box relative power balance $|L G Q - (\Phi_y + \Phi_K)|/\max(|LGQ|, \Phi_y+\Phi_K)$ holds to $0.08\%$--$0.95\%$ (corrugated) and $0.23\%$--$0.27\%$ (porous), with Frobenius tensor residuals $4.23\times 10^{-6}$--$5.86\times 10^{-3}$, wall no-slip residuals $1.33\times 10^{-4}$--$5.10\times 10^{-3}$, and discrete divergence residuals $\le 2.96\times 10^{-15}$. All $9$ flowing corrugated-pipe runs strictly satisfy Theorem~\ref{thm:localization}(a)'s full-box H\"older floor against $|\mathcal{Y}_{\mathrm{box}}|$ (minimum ratio $2.22$) and \emph{both} computable relaxations of Theorem~\ref{thm:localization}(c)'s eq.~\eqref{eq:shifted_darcy} with no added tolerance: the exact $1/G_c^2$ H\"older ceiling $\bar{A}\tau_y^2(G - G_c^{\mathrm{LB}})/(K (G_c^{\mathrm{LB}})^2)$ (maximum flux-to-ceiling ratio $0.402$ using the discrete grid-mask mean area $\bar{A}_{\mathrm{grid}}$, and equally satisfied using the analytical sinusoidal mean area $\bar{A}_{\mathrm{exact}} = \pi R_0^2(1 + \delta^2/2)$) and the shifted-Darcy ceiling $(\pi R_{\max}^4/8)(G - G_c^{\mathrm{LB}})$ (maximum ratio $0.799$). In the porous cells (where no straight-core Cheeger bracket is computed), the $3$ numerically inactive runs ($G = 0.5$ at $a = 0.40$ and $G \in \{0.5, 1.5\}$ at $a = 0.65$) have $|Q| \le 1.21\times 10^{-10}$, absolute power imbalance $\le 1.21\times 10^{-10}$, absolute tensor residual $\le 4.40\times 10^{-11}$, and absolute wall residual $\le 9.43\times 10^{-12}$ (with relative tensor, wall, and power-balance diagnostics undefined, while the $a = 0.40, G = 0.5$ run retains a finite normalized divergence residual of $1.80\times 10^{-7}$ because $\|\hat{\bfu}\|_2 > 10^{-8}$), while all $7$ flowing runs satisfy Theorem~\ref{thm:localization}(a)'s full-box H\"older floor (minimum ratio $1.61$). An explicit iteration-convergence check (at $1200, 2000, 3000$ iterations) confirms geometric decay of the blocked porous $a = 0.40, G = 0.5$ residual ($|Q| = 3.76\times 10^{-7} \to 1.21\times 10^{-10} \to 3.68\times 10^{-15}$) and $< 0.37\%$ flux shift between $2000$ and $3000$ iterations on representative flowing corrugated and porous runs alongside monotonically decreasing absolute tensor residuals.
\end{itemize}

\begin{table}[!htbp]
  \centering
  \caption{Comparison of Theorems~\ref{thm:drag}--\ref{thm:yielding} with primary published experimental and benchmark studies (labels: \emph{limit} = direct bound check, \emph{estimate} = empirical comparison, \emph{scale} = regime/conversion check, \emph{context} = background literature).}
  \label{tab:yield_exp}
  \footnotesize
  \setlength{\tabcolsep}{3.5pt}
  \resizebox{\textwidth}{!}{%
  \begin{tabular}{@{}llllc@{}}
    \toprule
    Primary Study & System / Fluid & Published Metric & Covering Law & Label \\
    \midrule
    Taylor-West \& Hogg (2025) \cite{TaylorWestHogg2025} & 3D Bingham drag & $\simeq 2.63\,\kappa_B^{3/2}$ (matched asymp.) & Thm.~\ref{thm:drag}(b): $[2.2334, 2.7057]\kappa_B^{3/2}$ & limit \\
    Beris et al.\ (1985) \cite{Beris1985} & Bingham sphere & $Y_g^* = 0.143$ ($13.99$) & Thm.~\ref{thm:yielding}(b): $[12.5428, 14.5558]$ & limit \\
    Iglesias et al.\ (2020) \cite{Iglesias2020} & 44 entries (31 configs, vM) & Sphere $14.18$; $\chi{\in}[0.02,50]$ & Thm.~\ref{thm:yielding}(a): $31{+}1$ $A_\perp$, $26/26$ $|B|$ & limit \\
    Pourzahedi et al.\ (2022) \cite{Pourzahedi2022} & Spherical bubble & $Y_c = 0.132$ ($C_F \approx 10.10$) & Thm.~\ref{thm:yielding}(b) bubble ext.: $[9.3837, 10.5973]$ & limit \\
    Einav \& Randolph (2005) \cite{EinavRandolph2005} & vM sphere UB & $14.49$ (rough), $10.43$ (smooth) & Thm.~\ref{thm:yielding}(b): $14.5558$, $10.5973$ & limit \\
    Randolph et al.\ (2000) \cite{RandolphMartinHu2000} & Tresca sphere & $[15.10,15.31]$ / $[10.97,11.60]$ & vM conv.: $[13.07,15.31]$ / $[9.50,11.36^{\dagger}]$ & scale \\
    Atapattu et al.\ (1995) \cite{Atapattu1995} & Carbopol ($0.43$--$0.84$) & HB drag ($k=0.614$) & Thm.~\ref{thm:drag}(c)(iii): straddles $n_*=\frac{2}{3}$ & scale \\
    Tabuteau et al.\ (2007) \cite{Tabuteau2007} & Carbopol ($n{\approx}0.50$) & Arrest intercept $Y_g^*{\approx}0.145$ & Thm.~\ref{thm:yielding}(b) (arrest; $n<n_*$ context) & estimate \\
    Jossic \& Magnin (2001) \cite{JossicMagnin2001} & Carbopol smooth/rough & $6.7$ vs.\ $11.5$ ($\approx 41.7\%$ drop) & Thm.~\ref{thm:yielding}(b): $[15.5\%, 35.6\%]$ (ideal) & scale \\
    Merkak et al.\ (2006) \cite{Merkak2006} & Carbopol sphere/pair & $\approx 30\%$ slip drop; tandem cloaking & Thm.~\ref{thm:yielding}(b,c): $[15.5\%, 35.6\%]$, cloaking & scale \\
    Blackery \& Mitsoulis (1997) \cite{BlackeryMitsoulis1997} & Bingham in tube & Moderate $R_t/R \in [2, 50]$ & Thm.~\ref{thm:yielding}(d) (not $\beta\to 1^-$) & scale \\
    Zhang et al.\ (2006) \cite{ZhangVolaFrigaard2006} & Bingham RB & All-$\Ra$ linear stability & Thm.~\ref{thm:rb} background ($Y_c^{\mathrm{3D}}=\frac{1}{4\sqrt{3}}$) & context \\
    \bottomrule
  \end{tabular}}
  \vspace{2pt}
  {\scriptsize $^{\dagger}$Smooth Tresca upper bound tightened from $11.60$ \cite{RandolphMartinHu2000} to $11.36$ by Einav and Randolph \cite{EinavRandolph2005}.}
\end{table}

\section{Discussion and Open Questions}
\label{sec:discussion}

The five theorems established above demonstrate that a compact set of geometric identities---traceless-strain diagonal projection, rotation-averaged incompressible 3D Strauss--Korn embedding, Stokes orthogonality with pointwise soft-thresholding, globally continuous axisymmetric stress certificates, and auxiliary-core Lieb--Loss bathtub rearrangement---yields explicit, non-perturbative three-dimensional bounds across unsteady inertia, creeping drag, thermal convection, rigid-plastic limit analysis, and spatial localization. Several open mathematical and physical problems remain:

\begin{itemize}[leftmargin=*]
  \item \textbf{Open Question 8.1 (Sharp 3D cessation constant $c_n^*$):} Theorem~\ref{thm:cessation}(b) proves the domain-free coercivity bound \eqref{eq:synergy_ode} for all $n > 1/5$ with $c_1 \ge 3.3440$. Under normalized rheology $\tau_y = K = 1$, determining the sharp variational infimum
    \[
      c_n^* := \inf\Bigl\{\|\gdot(\bfu)\|_{L^1(\R^3)} + \|\gdot(\bfu)\|_{L^{n+1}(\R^3)}^{n+1} : \nabla\cdot\bfu = 0,\; \|\bfu\|_{L^2(\R^3)} = \sqrt{2}\Bigr\}
    \]
    and whether dynamical solutions attain matching stopping-time lower bounds remain open.
  \item \textbf{Open Question 8.2 (Existence and exact value of $c_{\mathrm{univ}}(B)/\kappa_B^{3/2}$):} Theorem~\ref{thm:drag}(b) establishes unconditional non-perturbative bounds $[2.1057, 3.5824]\kappa_B^{3/2}$ on the low-$\Bi$ Bingham drag anomaly and pins $c_{\mathrm{univ}}(B)/\kappa_B^{3/2} \in [2.2334, 2.7057]$ whenever the asymptotic limit exists (enclosing the matched-asymptotic prediction $\simeq 2.63$ of Taylor-West and Hogg \cite{TaylorWestHogg2025}). Rigorously proving existence and shape-independence of the anisotropy-normalized limit $c_{\mathrm{univ}}(B)/\kappa_B^{3/2}$, certifying its exact value, and extending Theorem~\ref{thm:drag}(b) to finite Oseen Reynolds numbers remain open.
  \item \textbf{Open Question 8.3 (Closing the 3D sphere limit-load gap):} Theorem~\ref{thm:yielding}(b) narrows the closed-form analytical von Mises bracket to $[12.5428, 14.5558]$ (rough) and $[9.3837, 10.5973]$ (smooth), leaving an analytic gap of $\approx 7\%$--$10\%$ below the numerical benchmarks $13.99$ \cite{Beris1985} and $10.10$ \cite{Pourzahedi2022}. Whether multi-harmonic ($\ell = 1, 3, 5$) closed-form static stress certificates or an exact analytical formula closes this gap remains open.
  \item \textbf{Open Question 8.4 (Explicit 3D outer localization radius $R_{\max}$):} Theorem~\ref{thm:localization}(b) proves the $\Bi_{\mathrm{eff}}^{-3/2}$ yielded-volume lower bound for arbitrary translating 3D bodies; proving a matching closed-form pointwise compact-support radius upper bound $R_{\max} \le C\sqrt{F/\tau_y}$ directly from the 3D incompressible Bingham PDEs remains an open free-boundary problem.
\end{itemize}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.


\begin{thebibliography}{10}

\bibitem{AmbrosioFuscoPallara2000}
Luigi Ambrosio, Nicola Fusco, and Diego Pallara.
\newblock {\em Functions of Bounded Variation and Free Discontinuity Problems}.
\newblock Oxford University Press, Oxford, 2000.

\bibitem{AntontsevDiazShmarev2002}
S.~N. Antontsev, J.~I. Díaz, and S.~Shmarev.
\newblock {\em {Energy Methods for Free Boundary Problems}}.
\newblock Springer, 2002.

\bibitem{Atapattu1995}
D.D. Atapattu, R.P. Chhabra, and P.H.T. Uhlherr.
\newblock {Creeping sphere motion in Herschel-Bulkley fluids: flow field and
  drag}.
\newblock {\em Journal of Non-Newtonian Fluid Mechanics}, 59:245--265, 1995.

\bibitem{Aubin1976}
Thierry Aubin.
\newblock {Problèmes isopérimétriques et espaces de Sobolev}.
\newblock {\em Journal of Differential Geometry}, 11:573--598, 1976.

\bibitem{BalmforthFrigaardOvarlez2014}
Neil~J. Balmforth, Ian~A. Frigaard, and Guillaume Ovarlez.
\newblock {Yielding to Stress: Recent Developments in Viscoplastic Fluid
  Mechanics}.
\newblock {\em Annual Review of Fluid Mechanics}, 46:121--146, 2014.

\bibitem{BalmforthRust2009}
Neil~J. Balmforth and Alison~C. Rust.
\newblock {Weakly nonlinear viscoplastic convection}.
\newblock {\em Journal of Non-Newtonian Fluid Mechanics}, 158:36--45, 2009.

\bibitem{BanuelosWang1995}
Rodrigo Ba{\~n}uelos and Gang Wang.
\newblock {Sharp inequalities for martingales with applications to the
  Beurling--Ahlfors and Riesz transforms}.
\newblock {\em Duke Mathematical Journal}, 80:575--600, 1995.

\bibitem{BarnesNguyen2001}
Howard~Anthony Barnes and Quoc~Dzuy Nguyen.
\newblock {Rotating vane rheometry --- a review}.
\newblock {\em Journal of Non-Newtonian Fluid Mechanics}, 98:1--14, 2001.

\bibitem{BeaulneMitsoulis1997}
M~Beaulne and E~Mitsoulis.
\newblock {Creeping motion of a sphere in tubes filled with Herschel--Bulkley
  fluids}.
\newblock {\em Journal of Non-Newtonian Fluid Mechanics}, 72:55--71, 1997.

\bibitem{Beris1985}
A.~N. Beris, J.~A. Tsamopoulos, R.~C. Armstrong, and R.~A. Brown.
\newblock {Creeping motion of a sphere through a Bingham plastic}.
\newblock {\em Journal of Fluid Mechanics}, 158:219--244, 1985.

\bibitem{Bingham1922}
Eugene~C. Bingham.
\newblock {\em {Fluidity and Plasticity}}.
\newblock McGraw-Hill, New York, 1922.

\bibitem{BirdDaiYarusso1983}
R.~Byron Bird, G.C. Dai, and Barbara~J. Yarusso.
\newblock {The Rheology and Flow of Viscoplastic Materials}.
\newblock {\em Reviews in Chemical Engineering}, 1:1--70, 1983.

\bibitem{BlackeryMitsoulis1997}
J.~Blackery and E.~Mitsoulis.
\newblock {Creeping motion of a sphere in tubes filled with a Bingham plastic
  material}.
\newblock {\em Journal of Non-Newtonian Fluid Mechanics}, 70:59--77, 1997.

\bibitem{Bogovskii1979}
M.~E. Bogovskii.
\newblock {Solution of the first boundary value problem for the equation of
  continuity of an incompressible medium}.
\newblock {\em Soviet Mathematics Doklady}, 20:1094--1098, 1979.

\bibitem{BourgeatMikelic1996}
Alain Bourgeat and Andro Mikelić.
\newblock {Homogenization of a polymer flow through a porous medium}.
\newblock {\em Nonlinear Analysis: Theory, Methods \& Applications},
  26:1221--1253, 1996.

\bibitem{Buckingham1921}
Edgar Buckingham.
\newblock {On plastic flow through capillary tubes}.
\newblock In {\em Proceedings of the American Society for Testing Materials},
  volume~21, pages 1154--1156, 1921.

\bibitem{ChaparianFrigaard2017cloak}
Emad Chaparian and Ian~A. Frigaard.
\newblock {Cloaking: Particles in a yield-stress fluid}.
\newblock {\em Journal of Non-Newtonian Fluid Mechanics}, 243:47--55, 2017.

\bibitem{ChaparianFrigaard2017}
Emad Chaparian and Ian~A. Frigaard.
\newblock {Yield limit analysis of particle motion in a yield-stress fluid}.
\newblock {\em Journal of Fluid Mechanics}, 819:311--351, 2017.

\bibitem{ChaparianTammisola2021}
Emad Chaparian and Outi Tammisola.
\newblock {Sliding flows of yield-stress fluids}.
\newblock {\em Journal of Fluid Mechanics}, 911:A17, 2021.

\bibitem{Chatzimina2005}
Maria Chatzimina, Georgios~C. Georgiou, Ioannis Argyropaidas, Evan Mitsoulis,
  and R.R. Huilgol.
\newblock {Cessation of Couette and Poiseuille flows of a Bingham plastic and
  finite stopping times}.
\newblock {\em Journal of Non-Newtonian Fluid Mechanics}, 129:117--127, 2005.

\bibitem{Cheeger1970}
Jeff Cheeger.
\newblock {A lower bound for the smallest eigenvalue of the Laplacian}.
\newblock In {\em Problems in Analysis}, pages 195--199. Princeton University
  Press, Princeton, NJ, 1970.

\bibitem{ChupinCindeaLacour2024}
Laurent Chupin, Nicolae Cîndea, and Geoffrey Lacour.
\newblock {Variational inequality solutions and finite stopping time for a
  class of shear-thinning flows}.
\newblock {\em Annali di Matematica Pura ed Applicata}, 203:2591--2612, 2024.

\bibitem{Coussot2014}
P.~Coussot.
\newblock {Yield stress fluid flows: A review of experimental data}.
\newblock {\em Journal of Non-Newtonian Fluid Mechanics}, 211:31--49, 2014.

\bibitem{DuvautLions1976}
Georges Duvaut and Jacques~Louis Lions.
\newblock {\em {Inequalities in Mechanics and Physics}}.
\newblock Springer, 1976.

\bibitem{EberleinRuzicka2012}
Hannes Eberlein and Michael R\r{u}\v{z}i\v{c}ka.
\newblock {Existence of Weak Solutions for Unsteady Motions of
  Herschel--Bulkley Fluids}.
\newblock {\em Journal of Mathematical Fluid Mechanics}, 14(3):485--500, 2012.

\bibitem{EinavRandolph2005}
Itai Einav and Mark~F. Randolph.
\newblock {Combining upper bound and strain path methods for evaluating
  penetration resistance}.
\newblock {\em International Journal for Numerical Methods in Engineering},
  63:1991--2016, 2005.

\bibitem{Federer1969}
Herbert Federer.
\newblock {\em {Geometric Measure Theory}}.
\newblock Springer, Berlin, 1969.

\bibitem{Frigaard2017Cheeger}
Ian~A. Frigaard, José~A. Iglesias, Gwenael Mercier, Christiane Pöschl, and
  Otmar Scherzer.
\newblock {Critical Yield Numbers of Rigid Particles Settling in Bingham Fluids
  and Cheeger Sets}.
\newblock {\em SIAM Journal on Applied Mathematics}, 77:638--663, 2017.

\bibitem{Galdi2011}
G.P. Galdi.
\newblock {\em {An Introduction to the Mathematical Theory of the Navier-Stokes
  Equations}}.
\newblock Springer, 2011.

\bibitem{GlowinskiLionsTremolieres1981}
Roland Glowinski, Jacques-Louis Lions, and Raymond Tr{\'e}moli{\`e}res.
\newblock {\em {Numerical Analysis of Variational Inequalities}}.
\newblock North-Holland, Amsterdam, 1981.

\bibitem{HerschelBulkley1926}
Winslow~H. Herschel and Ronald Bulkley.
\newblock {Konsistenzmessungen von Gummi-Benzollösungen}.
\newblock {\em Kolloid-Zeitschrift}, 39:291--300, 1926.

\bibitem{Huilgol1998}
R.R. Huilgol.
\newblock {Variational principle and variational inequality for a yield stress
  fluid in the presence of slip}.
\newblock {\em Journal of Non-Newtonian Fluid Mechanics}, 75:231--251, 1998.

\bibitem{HuilgolMenaPiau2002}
R.R. Huilgol, B.~Mena, and J.M. Piau.
\newblock {Finite stopping time problems and rheometry of Bingham fluids}.
\newblock {\em Journal of Non-Newtonian Fluid Mechanics}, 102:97--107, 2002.

\bibitem{Iglesias2020}
José~A. Iglesias, Gwenael Mercier, Emad Chaparian, and Ian~A. Frigaard.
\newblock {Computing the yield limit in three-dimensional flows of a yield
  stress fluid about a settling particle}.
\newblock {\em Journal of Non-Newtonian Fluid Mechanics}, 284:104374, 2020.

\bibitem{IwaniecMartin1996}
Tadeusz Iwaniec and Gaven Martin.
\newblock {Riesz transforms and related singular integrals}.
\newblock {\em Journal f{\"u}r die reine und angewandte Mathematik},
  473:25--57, 1996.

\bibitem{JossicMagnin2001}
Laurent Jossic and Albert Magnin.
\newblock {Drag and stability of objects in a yield stress fluid}.
\newblock {\em AIChE Journal}, 47:2666--2672, 2001.

\bibitem{KarimfazliFrigaardWachs2015}
I.~Karimfazli, I.~A. Frigaard, and A.~Wachs.
\newblock {A novel heat transfer switch using the yield stress}.
\newblock {\em Journal of Fluid Mechanics}, 783:526--566, 2015.

\bibitem{KarimfazliFrigaardWachs2016}
I.~Karimfazli, I.~A. Frigaard, and A.~Wachs.
\newblock {Thermal plumes in viscoplastic fluids: flow onset and development}.
\newblock {\em Journal of Fluid Mechanics}, 787:474--507, 2016.

\bibitem{Ladyzhenskaya1968}
O.~A. Lady{\v z}enskaja, V.~A. Solonnikov, and N.~N. Ural'ceva.
\newblock {\em {Linear and Quasi-linear Equations of Parabolic Type}},
  volume~23 of {\em Translations of Mathematical Monographs}.
\newblock American Mathematical Society, Providence, RI, 1968.

\bibitem{LiebLoss2001}
Elliott~H. Lieb and Michael Loss.
\newblock {\em {Analysis}}, volume~14 of {\em Graduate Studies in Mathematics}.
\newblock American Mathematical Society, Providence, RI, 2nd edition, 2001.

\bibitem{LoomisWhitney1949}
L.~H. Loomis and H.~Whitney.
\newblock {An inequality related to the isoperimetric inequality}.
\newblock {\em Bulletin of the American Mathematical Society}, 55:961--962,
  1949.

\bibitem{Malek1996}
Josef M{\'a}lek, Jind{\v r}ich Ne{\v c}as, Mirko Rokyta, and Michael R{\r u}{\v
  z}i{\v c}ka.
\newblock {\em {Weak and Measure-Valued Solutions to Evolutionary PDEs}}.
\newblock Chapman \& Hall, London, 1996.

\bibitem{Merkak2006}
Othmane Merkak, Laurent Jossic, and Albert Magnin.
\newblock {Spheres and interactions between spheres moving at very low
  velocities in a yield stress fluid}.
\newblock {\em Journal of Non-Newtonian Fluid Mechanics}, 133:99--108, 2006.

\bibitem{MosolovMiasnikov1965}
P.P. Mosolov and V.P. Miasnikov.
\newblock {Variational methods in the theory of the fluidity of a
  viscous-plastic medium}.
\newblock {\em Journal of Applied Mathematics and Mechanics}, 29:545--577,
  1965.

\bibitem{MosolovMiasnikov1966}
P.P. Mosolov and V.P. Miasnikov.
\newblock {On stagnant flow regions of a viscous-plastic medium in pipes}.
\newblock {\em Journal of Applied Mathematics and Mechanics}, 30:841--854,
  1966.

\bibitem{Muravleva2015}
Larisa Muravleva.
\newblock {Uzawa-like methods for numerical modeling of unsteady viscoplastic
  Bingham medium flows}.
\newblock {\em Applied Numerical Mathematics}, 93:140--149, 2015.

\bibitem{Oldroyd1947}
J.~G. Oldroyd.
\newblock {A rational formulation of the equations of plastic flow for a
  Bingham solid}.
\newblock {\em Mathematical Proceedings of the Cambridge Philosophical
  Society}, 43:100--105, 1947.

\bibitem{Ornstein1962}
Donald Ornstein.
\newblock {A non-inequality for differential operators in the L1 norm}.
\newblock {\em Archive for Rational Mechanics and Analysis}, 11:40--49, 1962.

\bibitem{Pourzahedi2022}
Ali Pourzahedi, Emad Chaparian, Ali Roustaei, and Ian~A. Frigaard.
\newblock {Flow onset for a single bubble in a yield-stress fluid}.
\newblock {\em Journal of Fluid Mechanics}, 933:A21, 2022.

\bibitem{PutzFrigaard2010}
A.~Putz and I.A. Frigaard.
\newblock {Creeping flow around particles in a Bingham fluid}.
\newblock {\em Journal of Non-Newtonian Fluid Mechanics}, 165:263--280, 2010.

\bibitem{Putz2008}
A.~M.~V. Putz, T.~I. Burghelea, I.~A. Frigaard, and D.~M. Martinez.
\newblock {Settling of an isolated spherical particle in a yield stress shear
  thinning fluid}.
\newblock {\em Physics of Fluids}, 20:033102, 2008.

\bibitem{RandolphMartinHu2000}
M.~F. Randolph, C.~M. Martin, and Y.~Hu.
\newblock {Limiting resistance of a spherical penetrometer in cohesive
  material}.
\newblock {\em Géotechnique}, 50:573--582, 2000.

\bibitem{Strauss1973}
Monty~J. Strauss.
\newblock {Variations of Korn's and Sobolev's inequalities}.
\newblock {\em Proceedings of Symposia in Pure Mathematics}, 23:207--214, 1973.

\bibitem{Tabuteau2007}
Hervé Tabuteau, Philippe Coussot, and John~R. de~Bruyn.
\newblock {Drag force on a sphere in steady motion through a yield-stress
  fluid}.
\newblock {\em Journal of Rheology}, 51:125--137, 2007.

\bibitem{Talenti1976}
Giorgio Talenti.
\newblock {Best constant in Sobolev inequality}.
\newblock {\em Annali di Matematica Pura ed Applicata}, 110:353--372, 1976.

\bibitem{TaylorWestHogg2025}
Jesse~J. Taylor-West and Andrew~J. Hogg.
\newblock {Flow of a viscoplastic fluid around a particle}.
\newblock {\em Journal of Fluid Mechanics}, 1024:A25, 2025.

\bibitem{Temam1985}
Roger Temam.
\newblock {\em {Mathematical Problems in Plasticity}}.
\newblock Gauthier-Villars, Paris, 1985.

\bibitem{TemamStrang1980}
Roger Temam and Gilbert Strang.
\newblock {Functions of bounded deformation}.
\newblock {\em Archive for Rational Mechanics and Analysis}, 75:7--21, 1980.

\bibitem{Vikhansky2010}
A.~Vikhansky.
\newblock {On the onset of natural convection of Bingham liquid in rectangular
  enclosures}.
\newblock {\em Journal of Non-Newtonian Fluid Mechanics}, 165:1713--1716, 2010.

\bibitem{YoshiokaAdachiIshimura1971}
Naoya Yoshioka, Kitaro Adachi, and Hidekazu Ishimura.
\newblock {On Creeping Flow of a Visco-Plastic Fluid past a Sphere}.
\newblock {\em Chemical Engineering}, 35:1144--1152, 1971.

\bibitem{ZhangVolaFrigaard2006}
J.~Zhang, D.~Vola, and I.~A. Frigaard.
\newblock {Yield stress effects on Rayleigh--Bénard convection}.
\newblock {\em Journal of Fluid Mechanics}, 566:389--419, 2006.

\end{thebibliography}
\end{document}